\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[british]{babel}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,mathtools,bm}
\usepackage[a4paper,textwidth=155mm,textheight=243mm,centering,headsep=6mm]{geometry}
\usepackage{xcolor,booktabs,tabularx,array,enumitem,needspace,etoolbox}
\usepackage[noautomatic]{imakeidx}
\usepackage{amsrefs}
\definecolor{ink}{HTML}{153858}
\definecolor{sea}{HTML}{005F5D}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,
   bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\usepackage{bookmark}
\indexsetup{othercode={\fontsize{9.5}{11}\selectfont\renewcommand{\indexspace}{\par\vspace{.36\baselineskip}}}}
\makeindex[title=Subject index]
\makeindex[name=\jobname-symbols,title=Index of notation,columns=2]
\newcommand{\notation}[3]{\index[\jobname-symbols]{#1@\ensuremath{#2}\enspace #3}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\g}{\mathfrak g}
\newcommand{\h}{\mathfrak h}

\newcommand{\dd}{\mathfrak d}
\newcommand{\E}{\mathbb E}
\newcommand{\K}{\mathcal K}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\spanlin}{\operatorname{span}}
\newcommand{\sym}{\operatorname{Sym}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\coc}{\mathcal U}
\newcommand{\wt}{\widetilde}

\newcommand{\eqh}{\simeq}
\newcommand{\eqs}{\doteq}
\setlist{leftmargin=1.8em,topsep=.3em,itemsep=.25em,parsep=.1em}
\newcolumntype{L}{>{\raggedright\arraybackslash}X}

\allowdisplaybreaks[2]
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\newcommand{\route}[1]{%
  \par\Needspace{10\baselineskip}\bigskip
  \phantomsection\addcontentsline{toc}{part}{#1}%
  \noindent\textsc{#1}\par\nobreak\smallskip}
\theoremstyle{plain}
\newtheorem{mainresult}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{inputth}[thm]{Input}
\theoremstyle{definition}

\numberwithin{equation}{section}

\title[Quasi-isometric rigidity]{Quasi-isometric rigidity of nilpotent groups}
\author[Roman Sauer]{Roman Sauer\textsuperscript{*}}
\address{Institute of Algebra and Geometry, Karlsruhe Institute of Technology,\newline
  \indent Englerstr.~2, 76131~Karlsruhe, Germany}
\email{\href{mailto:roman.sauer@kit.edu}{roman.sauer@kit.edu}}
\thanks{\textsuperscript{*}Understood as a provider of experimental data,
not as an author in the traditional sense. See Section~\ref{intro:ai-statement}.}
\date{29 December 2026}
\hypersetup{pdftitle={Quasi-isometric rigidity of nilpotent groups},
  pdfauthor={Roman Sauer},pdfsubject={Research draft}}
\begin{document}
\begin{abstract}
We prove that two simply connected nilpotent Lie groups are
quasi-isometric if and only if they are isomorphic. By a theorem
of Pansu, quasi-isometric groups in this class have isomorphic
associated graded Lie algebras. The main difficulty is that a graded
isomorphism need not lift to an isomorphism of the original Lie
algebras. We use ergodic averaging to select a graded isomorphism
and reduce the problem of lifting it to a linear equation. A key
ingredient is provided by the rigidity results for bilipschitz maps
of Carnot groups established in the companion paper.
\end{abstract}
\maketitle
\vspace{-\baselineskip}
{\linespread{0.94}\small\tableofcontents}
\clearpage
\section{Introduction}\label{sec:main}

A large ball in a nilpotent Lie group remembers the leading term of
every commutator. What becomes of the other terms? We shall see the
difficulty already in dimension six. We then state our answer,
first for the group and then for a map on its first two layers, and
describe the part of the proof where the lower order terms reappear.

\subsection{The question}

Let $G$ and $H$ be simply connected nilpotent Lie groups. We use
left invariant Riemannian distances. Their particular choice is
immaterial, since two norms on a finite dimensional vector space are
equivalent. A \emph{quasi-isometry}\index{quasi-isometry}
$F:G\longrightarrow H$ has coarsely dense image and satisfies
\[
  L^{-1}d(x,y)-c\ \leq\ d(Fx,Fy)\ \leq\ Ld(x,y)+c
\]
for some $L\geq1$ and $c\geq0$. The question is whether these
inequalities suffice to recover the Lie bracket.

\begin{mainresult}[Classification]\label{main:classification}
Two simply connected nilpotent Lie groups are quasi-isometric if
and only if they are isomorphic as Lie groups.
\end{mainresult}

A Lie isomorphism is already bilipschitz. The substance of the
assertion lies in the other implication. Its proof uses the two
conclusions collected in Input~\ref{in:affinity} from
the companion paper \emph{Global bilipschitz rigidity of Carnot
groups}. The argument below makes their precise role explicit.

One source of the question is Gromov's theorem on groups of polynomial
growth \cite{Gromov}*{Main theorem}. For finitely generated torsion-free nilpotent
groups the corresponding invariant is the real Mal'cev completion.
Indeed a uniform lattice is quasi-isometric to its ambient group.
We shall have no occasion to choose a lattice in the proof. Nor do we
seek to approximate the given quasi-isometry by a homomorphism at
bounded distance. Already on the line a piecewise linear
homeomorphism with different positive slopes on the two half-lines
precludes this.

\subsection{A bracket which disappears}

Write $\g,\h$ for the Lie algebras. Put
\[
 \gamma_1\g=\g,\qquad \gamma_{i+1}\g=[\g,\gamma_i\g],\qquad
 \gr_i\g=\gamma_i\g/\gamma_{i+1}\g,\qquad
 \gr\g=\bigoplus_{i\geq1}\gr_i\g .
\]
\index{lower central series}\index{associated graded Lie algebra}
\notation{gamma}{\gamma_i\g}{lower central series}
\notation{gr}{\gr_i\g}{ordinary graded layer}
Here brackets of subspaces denote linear spans. All Lie algebras
are real and finite dimensional unless a complexification is indicated.
The exponential map identifies each of our groups with its Lie algebra
as a manifold.

Give a complement of $\gamma_{i+1}\g$ in $\gamma_i\g$ weight $i$.
When the unit of length is multiplied by $r$, a coordinate of weight
$i$ is divided by $r^i$. A bracket of an element of weight $i$ with
one of weight $j$ contributes to weight $k$ with a factor $r^{i+j-k}$.
Only $k=i+j$ survives as $r\to\infty$. This explains the appearance
of $\gr\g$ in the asymptotic cone. For finitely generated nilpotent
groups this is Pansu's theorem \cite{Pansu83}*{(10)}. For a simply
connected nilpotent Lie group with a left invariant Riemannian
metric, Breuillard \cite{Breuillard}*{Theorem 1.4 and Corollary 1.9}
gives the same description without any lattice hypothesis.
A quasi-isometry induces a bilipschitz map between cones.
Differentiating it gives a graded isomorphism $\gr\g\to\gr\h$,
as in Pansu \cite{Pansu}*{Theorems 2 and 3 and \S5}.
\index{asymptotic cone}\index{Pansu differential}

Consider the six-dimensional algebra with basis $X,Y,A,B,W,Z$
and brackets
\begin{equation}\label{intro:engel}
             [X,Y]=W,\qquad [X,W]=Z,\qquad [A,B]=Z ,
\end{equation}
all others being zero up to skew symmetry. The last bracket
disappears on passing to the graded algebra. The centre has gained
two dimensions. There is a second, more pointed, difficulty.
On the graded algebra we may multiply $A,B$ by $\lambda\ne0$
and fix the other generators. A lift to an automorphism of the
original algebra would have to send $Z$ both to $Z$ and to
$\lambda^2Z$. Indeed corrections to $A,B$ in the derived algebra
make no contribution to their bracket. This rules out a lift for
$\lambda^2\ne1$. Thus even when the groups
are the same, the choice of a graded isomorphism matters.
\index{Engel algebra}\index{marking!non-liftable}

\subsection{Which isomorphism?}

A useful way of choosing a first-layer map is to average over changes
of origin. Normalise a map to take the identity to the identity.
On moving the origin to $g$, replace its value at $x$ by
$F(g)^{-1}F(gx)$. With a stationary distribution on maps we can now
ask what a unit step looks like on average. Ergodicity ensures that
this average describes a single statistical behaviour. In
\S\ref{sec:mix} the obstruction in \eqref{intro:engel} arises from
mixing two such behaviours.

Here is the precise setting. A \emph{regular ergodic hull} is an
ergodic probability space with a jointly measurable, measure preserving
right $G$-action and a jointly measurable family $\coc_\omega:G\to H$ of smooth based
quasi-isometries with common constants, including a common radius
of coarse density. The action rebases the maps pointwise.
Their left logarithmic velocities and all their derivatives in left
frames are uniformly bounded, order by order. We use $S_g$ for the
action on functions and write
\[
 \coc(gh)=\coc(g)\,S_g\coc(h),\qquad
 \Theta_X=\left.\frac{d}{dt}\right|_{t=0}\coc(\exp tX).
\]
The expectation of $\Theta$ modulo $[\h,\h]$ vanishes on
$[\g,\g]$. It defines the \emph{first marking}
\[
              a_0:\gr_1\g\longrightarrow\gr_1\h .
\]
A regular ergodic hull exists for every quasi-isometry
(\S\ref{sec:hull}). Its first marking extends uniquely to a graded
isomorphism by Lemma~\ref{le:scaling} and the argument following it.
The next assertion specifies one further component of a lift.
\index{hull!regular ergodic}\index{marking!first}
\notation{a0}{a_0}{first marking}
\notation{Theta}{\Theta}{logarithmic velocity}
\notation{U}{\coc}{based cocycle}

Choose a splitting of $\h/\gamma_3\h$ into its first two layers,
with projections $\pi_1,\pi_2$, and write $\beta_0$ for the bracket
of two first-layer vectors. Pull $a_0$ back to $\g$. The difference
$\eta^0=\pi_1\Theta-a_0$ is a centred closed one-form along the
action. It need not have a square integrable primitive. This is the
one point in the formulation where a little care pays off.

Use common \emph{cuts} $P_j$ as in Lemma~\ref{le:cuts}. These are
real orthogonal projections on scalar $L^2$, commuting with the
action, killing constants and tending strongly to the projection
off constants. Every centred closed square integrable one-form becomes
exact on each cut. The same projection acts on every coefficient.
There is then a unique $u_j^0$ in its range with $du_j^0=P_j\eta^0$.
Set
\[
 q_j(X)=\E\pi_2\Theta_X+
        \tfrac12\E\beta_0(u_j^0,\eta^0_X),\qquad
 q_*=\mathsf L\big((q_j)_j\big).
\]
\index{cut!common}\index{marking!second}
\notation{qstar}{q_*}{ordinary second marking}
\notation{Pj}{P_j}{common cut}
Here $\mathsf L$ is any \emph{one} real linear extension of the limit
on convergent sequences to the space obtained by adjoining the
finitely many coordinate sequences in question. Such an extension
exists by linear algebra. A convergent linear combination must retain
its limit. This explains why making a separate choice for each
coefficient would change the problem.

\begin{mainresult}[Marked rigidity]\label{th:main}
For every regular ergodic hull, every choice of common cuts and
every such extension, there is a Lie algebra isomorphism
$B:\g\to\h$ satisfying
\[
                         \pi_1 B=a_0,\qquad \pi_2 B=q_* .
\]
\end{mainresult}

The first equality determines the entire associated graded map,
since the first layer generates it. The second fixes, in particular,
the block from a horizontal section of the source to the ordinary
second layer of the target. There is no independent prescription
of that block. Reducing $B$ modulo the fifth lower central terms gives
the simultaneous lift through class four with these same data.
Exponentiating $B$ proves Theorem~\ref{main:classification}.

\subsection{Lifting as a deformation problem}\label{sec:deformation}

What goes wrong if we simply average the derivative? For a linear
map $A:\g\to\h$ write $\K(A)(X,Y)=[AX,AY]-A[X,Y]$. A correction
$K:\g\to\h$ changes this curvature by
\begin{equation}\label{intro:deform}
 \begin{aligned}
 \K(A+K)-\K(A)&=d_AK+Q(K),\\
 (d_AK)(X,Y)&=[AX,KY]-[AY,KX]-K[X,Y],\\
 Q(K)(X,Y)&=[KX,KY].
 \end{aligned}
\end{equation}
\index{deformation problem}\index{curvature}
On the hull the logarithmic velocity $\Theta$ is a flat form along
the action. Write $\Theta=A+\xi$, with $A=\E\Theta$. In the
Maurer--Cartan equation \eqref{eq:coc} the derivatives along the
action have mean zero by stationarity. The mixed brackets have mean
zero by centring. We are left with
\[
           -\K(A)(X,Y)=\E[\xi_X,\xi_Y].
\]
The right hand side is the error made by averaging. It is quadratic
and need not vanish even if every scalar coefficient of $\xi$ has
mean zero. The factor $1/2$ in $q_j$ first occurs when one integrates
this alternating error by parts in a two-step quotient.

We have so far ignored a freedom in the problem. A change of origin
in the target may depend on the sample. It replaces $\coc(g)$ by
\[
                      b^{-1}\coc(g)S_g b .
\]
We allow $b$ whose logarithm and first weak derivatives along the
action have all finite moments with polynomial bounds in the moment
order, as in \eqref{eq:poly}. Call an ideal $N$ of $\h$ \emph{attained}
if, after such a change, every fluctuation of the new velocity takes
values in $N$. The full algebra is attained. Among all attained ideals
choose one of smallest dimension. Lemma~\ref{le:least} shows that it
is contained in every other one. We call it the \emph{discrepancy ideal}.
\index{gauge}\index{ideal!least attained}

\begin{mainresult}[The discrepancy ideal]\label{intro:ideal}
Let $N$ be this least ideal and put $N_i=\gamma_i N$. Then
\[
                         [\h,N_3]=0,\qquad N_4=0 .
\]
\end{mainresult}

The first equality implies the second. We display both to emphasise
that the third term is central even in the ambient algebra. Nothing
bounds the nilpotency class of $\h$. This is the reduction which
allows the argument in small class to work in arbitrary class.

Indeed, use the new velocity $\Psi=A+\xi$ and put $J=N_2$. The
mean is already a Lie map modulo $J$. By Theorem~\ref{intro:ideal},
$[J,J]\subset N_4=0$. For a correction $K:\g\to J$ the quadratic
term in \eqref{intro:deform} therefore vanishes. We have to solve
one \emph{linear} equation,
\begin{equation}\label{intro:linear}
        [AX,KY]-[AY,KX]-K[X,Y]=\E[\xi_X,\xi_Y].
\end{equation}
Why should this equation be consistent? The maps $\ad_{AX}|_J$
define a representation of $\g$ since their defect is
$\ad_{\K(A)(X,Y)}|_J=0$. Thus $d_A$ on $J$-valued cochains is the
Chevalley--Eilenberg differential. The Jacobi identity makes
$\E Q(\xi)=-\K(A)$ a two-cocycle. Its class in $H^2(\g;J)$ is
precisely the obstruction to lifting $A\bmod J$.
\index{obstruction class}

Even the vanishing of this class would leave us to prescribe the
second component. We solve both problems together. On each spectral
cut the projection of $\xi\bmod J$ has a stationary primitive for
the induced action. Integration by parts gives a cochain $K_j$
with the desired projection up to a vanishing error. In the full
equation there remains a term $\Omega_j$ with values in $N_3$.
A central correction $L_j$ contributes just $-L_j[X,Y]$. Thus we
must show that $\Omega_j$ tends to zero on the kernel of the bracket
map. Once this is done, $K_j+L_j$ solves the equation up to an error
tending to zero. The cochains themselves may be unbounded. Applying
the same linear extension of the limit to all their coefficients
gives the lift with the required marking.

\subsection{Three further conclusions}

\lead{Convergence.}
How much of the second marking is determined before a linear
extension is chosen? Write $f^0(g)=\pi_1\log\coc(g)-a_0\log g$.
If the $L^2$ size of the increment up to distance $r$ is bounded
by $w(r)$, the natural cost of pairing it with a derivative
averaged at this scale is $w(r)^2/r$. Thus a power $r^\alpha$ gives a summable series for
$\alpha<1/2$. The following test also decides the borderline.
\index{growth!second marking}

\begin{mainresult}[Threshold]\label{intro:threshold}
Let $w:[1,\infty)\to(0,\infty)$ be non-decreasing with $w(r)/r$
non-increasing. Suppose $\sup_{|g|\le r}\|f^0(g)\|_2=O(w(r))$.
If
\[
                         \int_1^\infty w(r)^2\,\frac{dr}{r^2}<\infty ,
\]
then the sequence $q_j$ converges to the same value for all common
cuts. If the integral diverges, there exists a regular ergodic hull
of smooth bilipschitz self-maps of the three-dimensional Heisenberg
group satisfying the bound, with $a_0=I$, for which every central
shear occurs as a subsequential limit on a single sequence of
standard flag cuts.
\end{mainresult}

Here a shear adds a linear map from the horizontal plane to the
centre. For $w(r)=r^\alpha$, the transition takes place at
$\alpha=1/2$. Even $\sqrt{r/\log(2+r)}$ allows all the shears.
See Theorem~\ref{th:threshold} for the rate and the stronger
uniform estimate in the example.

\lead{Compatibility.}
Fix an attaining gauge for the least ideal, centred on ordinary
abelianisation. The intrinsic second marking is the map modulo
$N_3$ obtained from the first two layers of $N$ by the same cut
procedure, with the ambient action on these layers included
(Corollary~\ref{co:second}). The following describes the freedom in
the construction. In its last assertion all auxiliary linear sections
and gauges are fixed.

\begin{mainresult}[Choices]\label{intro:choices}
For common cuts and a common extension the lift in
Theorem~\ref{th:main} can be chosen to realise the intrinsic second
markings of every attained ideal in the same gauge. If $B,B'$ lift
the respective intrinsic second markings of the least ideal for
two choices of cuts and extensions, then
\[
 B'B^{-1}=I+D_0,\quad D_0\in\operatorname{Der}(\h),\quad
                    D_0\h\subset J,\quad D_0 J=0 .
\]
For equal ordinary second markings $D_0\h\subset J\cap\gamma_3\h$.
The simultaneous values of any finite tuple of the ordinary and
intrinsic second markings form an affine space. One increasing
sequence of cuts suffices to obtain the whole space by varying
the extension alone.
\end{mainresult}

The equations of this affine space are given in
Theorem~\ref{th:allchoices}. They also apply if we include the
particular lift constructed in \S\ref{sec:lift}. A simple feature
of the formula for $D_0$ is that successive changes add.

\lead{Moving the basepoint.}
A second way to prescribe a marking is to exhibit it as an actual
limit at large scales. This need not come with a specified ergodic
probability. Write
\[
 C_\g=\{v\in\gr_1\g:[\gr_1\g,[\gr_1\g,v]]=0\text{ in }\gr_3\g\}.
\]
\index{marking!moving basepoint}
\begin{mainresult}[Moving basepoints]\label{intro:moving}
Suppose quasi-isometries from $G$ to $H$ with common constants,
rebased at arbitrary points and rescaled at radii tending to infinity,
converge locally uniformly in scaled coordinates to a graded
isomorphism $P$. There is a Lie isomorphism $\g\to\h$ inducing $P$
on $\gr_1\g/C_\g\to\gr_1\h/C_\h$. When $C_\g=0$ the full graded
marking lifts. The same holds if the first markings of the ergodic
components of the limiting probability in \S\ref{sec:moving}
agree almost surely on $C_\g$.
\end{mainresult}

This includes a differential at a point of an asymptotic cone map,
by a diagonal choice of scales. We make no second-layer prescription
in this assertion.

\subsection{Relation to other work}

Return to \eqref{intro:engel}. Its simply connected group is the
central product of the Engel and three-dimensional Heisenberg
groups. In the notation of Llosa Isenrich, Pallier and Tessera
\cite{LPT}*{Theorem A and \S10}, it is $G_{4,3}$. Its Dehn function
is cubic, that of the graded group quartic. In this example we thus
already know by a different argument that no quasi-isometry can
discard the bracket $[A,B]$.

Cohomology gives another way of recovering information lost in the
cone. The real cohomology algebra is a quasi-isometry invariant
for finitely generated nilpotent groups by Sauer
\cite{Sauer}*{Theorem 1.5} and for simply connected nilpotent
Lie groups by Gotfredsen and Kyed \cite{GK}*{Corollary C}.
Antonelli and Young \cite{AY}*{Theorems 1.1 and 1.3} obtain the
isomorphism by averaging the pullback of forms. Their ergodic
approach is particularly close to our starting point.
Here the question is whether the degree-one
average can be realised by a single map of the original Lie algebras.
For finitely generated torsion-free nilpotent groups, Mukherjee,
Samanta and Thandar \cite{MST}*{Theorems B and C} associate to a
quasi-isometry a convex set of first-layer maps. The dual of each
extreme point is the restriction to degree one of a cohomology
algebra isomorphism.
Our prescription in Theorem~\ref{th:main} is tied to an ergodic
probability and includes $q_*$.

\lead{Integrable measure equivalence.}
In a recent preprint, Das \cite{Das}*{version 1} claims to prove
Gromov's conjecture for finitely generated torsion-free nilpotent
groups as a consequence of a stronger rigidity statement for
integrable measure equivalence. The main theorem of that paper
(Theorem~1.1) is false, as is Theorem~1.2. Indeed, consider uniform
lattices in the group of \eqref{intro:engel} and its associated
graded group. Such lattices exist by Mal'cev's criterion
\cite{CdH}*{Example 5.C.7(4)}, since both Lie algebras have rational
structure constants. Their associated Carnot groups are isomorphic.
By Delabie, Llosa Isenrich and Tessera \cite{DLT}*{Theorem 1.4},
the lattices are $L^p$ orbit equivalent for some $p>1$, hence
integrably measure equivalent. Yet their real Mal'cev completions
have centres of dimensions one and three, respectively.

Moreover, the argument in \cite{Das} fails even for the
quasi-isometric case. Proposition~7.2 asserts the existence of a
connected nilpotent Lie group containing $\Gamma$ and $\Lambda$ as
cocompact lattices whose direct product embeds as a dense subgroup.
This is impossible as soon as either group is nonabelian. Indeed,
each lattice is normal in the dense subgroup $\Gamma\times\Lambda$
and hence, being closed, normal in the ambient Lie group. A discrete
normal subgroup of a connected Lie group is central.

\subsection{How the argument works}

\lead{The small group inside the large one.}
For a minimising gauge put $\dd=A^{-1}N$, $D=\exp\dd$ and
$V=N/N_2$. The gauged cocycle on $D$ takes values in $\exp N$.
Its projection to $V$ differs from its mean by an additive
cocycle $f$. An estimate along an element of $D$ will often use its
length in $D$, which may greatly exceed its length in $G$. No
quasi-isometry between the subgroups is assumed.

Minimality has an analytic consequence. If a non-zero invariant
functional of the first fluctuation has a stationary primitive
on the whole ambient group with the required moment bounds, one can subtract that primitive
by changing the gauge. The fluctuations then lie in a smaller
ideal. The contradiction is useful precisely because it requires
no estimate on the size of the primitive beyond those moment bounds.
A primitive on $D$ alone would not suffice. Extending an equation
from $D$ to $G$ is one of the tasks of \S\ref{sec:transport}.

\lead{What the cones detect.}
Retain the directions in $V$ in which one cannot save a positive
power over linear growth of $f$. Restrict to their preimage and
repeat. The decreasing sequence stabilises at a space $E$.
If the intrinsic graded triple bracket were non-zero on $E^3$,
a limiting bilipschitz map would have to preserve more horizontal
information than the definition of $E$ permits. The geometric
input is affinity when no horizontal vector centralises the second
layer, together with a comparison on invariant subspaces when there
is a kernel. The second use of the cone controls an actual fourth
component of a triple bracket. It requires a power estimate derived
from the first use. These are the two parts of Theorem~\ref{th:detect}.

\lead{One functional at a time.}
If $N_3\ne0$, choose a non-zero functional $q$ on $N_3/N_4$
annihilating the ambient action. Nilpotence supplies one. Write
$T(i,j,k)=q[i,[j,k]]$ on $V$. The comparison of third coordinates
gives an ordered second derivative with leading term $-T(i,f,j)$.
Its order matters because a newly traversed segment has a stationary
error, whereas the error accumulated before reaching that segment
can be large.

\lead{Why a time variable?}
Suppose we take the trace over spatial directions with markings
$i_a$. The term we would like to remove is now a single linear
form in the fluctuation,
\[
                  -\lambda f=-\sum_a T(i_a,f,i_a).
\]
The point of choosing the trace in \S\ref{sec:trace} is that we
can read $+\lambda f$ in a first derivative of the very same
potential. Its direction $Y$ lies in the derived algebra. We
traverse it for time $r^2$ while traversing the spatial directions
$I_a$ for time $r$. On adding the equations the two terms cancel,
leaving the operator
\[
                         D_Y+\sum_a D_{I_a}^2 .
\]
On the free group where we do the calculation, $Y$ is an
independent generator. In particular there is no reason for the
time flow to commute with the spatial derivatives.

At the critical exponent we need a square summable sequence of
errors over the dyadic scales. Even an arbitrarily small loss
in the exponent would spoil the argument. Lemma~\ref{co:time}
passes this square estimate from the equation to the potential
when tested against functions with sufficiently many vanishing
moments. We prove this directly, without invoking a heat kernel.
To estimate a time increment we pair it with a local average
at a finer scale. The error calls for the same estimate over a
shorter time interval and can be absorbed. We iterate this small
gain on nested balls. At each step the vanishing moments control
the average itself.

Returning to the individual mixed derivatives, we now have
estimates for the separate rows $T(i_a,f,i_b)$. These lead to
the restricted form
\[
                         T=\sum_i x_i\otimes(x_i\wedge p_i)
\]
for suitable linear forms $x_i,p_i$. In particular the individual
coordinate squares can be separated. The crucial assertion of
\S\ref{sec:heat} is that $q$ detects a bracket between lifts of
vectors of $E$ however the second-layer section is chosen. Together
with the fourth-component vanishing this gives
Theorem~\ref{th:class}, hence Theorem~\ref{intro:ideal}.

\lead{Closing the equation.}
We may now use all third functionals. Their generic first kernels
coincide. On the quotient by this common kernel the error is an
ordinary additive cocycle on $G$, of growth $o(r^{1/3})$ in each
finite moment. In \eqref{intro:linear} the remaining central error
must factor through the bracket map $\Lambda^2\g\to[\g,\g]$.
To test this it suffices to evaluate it on a sum of wedges whose
brackets add to zero. The one-third estimate allows an integration
by parts on each such cycle. Its auxiliary smoothing may depend on
the cycle. The spectral cut must be the same for all of them.
This is how one obtains a single correction $K$.

\subsection{Reading guide}

Part I constructs the stationary data and develops the estimates.
Part II supplies the geometric input for Part III, where we test
the third layer one functional at a time. Part IV brings these
tests together to solve \eqref{intro:linear}. Part V asks how much
of the answer depends on the choices.

The two visits to the cone are distinguished by the subscripts on
$T$. The geometric proof supplies both implications in
Theorem~\ref{th:detect}. The first application uses only the
upper row. The second requires a power estimate obtained in the
middle row.
\[
\begin{array}{ccccc}
 \text{hull and cuts} &\longrightarrow& \text{stable space}
 &\longrightarrow& \text{cone }(T_3)\\
 \text{\S\ref{sec:hull}}&&\text{\S\ref{sec:residuals}}&&
       \text{\S\S\ref{sec:flag}--\ref{sec:cones}}\\
 &&&&\downarrow\\
 \text{class bound}&\longleftarrow&\text{scalar form}
 &\longleftarrow&\text{powers and cone }(T_4)\\
 \text{\S\ref{sec:heat}}&&\text{\S\S\ref{sec:loops}--\ref{sec:hessian}}&&
 \text{\S\ref{sec:powers}}\\
 \downarrow&&&&\\
 \text{common kernel}&\longrightarrow&\text{one-third bound}
 &\longrightarrow&\text{linear correction}\\
 \text{\S\ref{sec:kernel}}&&\text{\S\ref{sec:exterior}}&&\text{\S\ref{sec:lift}}
\end{array}
\]

\emph{For a first reading}, read \S\ref{sec:hull} through
\eqref{eq:mean} and then the proof of Theorem~\ref{th:main}
in \S\ref{sec:lift}, granting Lemma~\ref{le:cycle}.
This shows exactly which estimates have to survive averaging.

\emph{For the geometry}, follow \S\S\ref{sec:residuals}--\ref{sec:cones}
and the passage to powers in \S\ref{sec:powers}. The companion
paper is needed only for Input~\ref{in:affinity}.

\emph{For the analysis}, start with the cancellation in
\eqref{eq:traceplus}. Read \S\ref{sec:estimates} through
Lemma~\ref{co:time} and then \S\ref{sec:returns} to see how
a square estimate gives a primitive. The same lemma applies
to \eqref{eq:heat2}, this time with a drift. For the derivation
of the equations start at \S\ref{sec:powers}.

\emph{To check the proof in order}, use \S\S\ref{sec:hull}--\ref{sec:lift}.
The sections which follow are applications.
Section~\ref{sec:moving} proves Theorem~\ref{intro:moving}.
Sections~\ref{sec:examples}--\ref{sec:threshold} concern the assumptions
and Theorem~\ref{intro:threshold}. Section~\ref{sec:choices} proves
Theorem~\ref{intro:choices}.

\Needspace{26\baselineskip}
\subsection{AI statement}\label{intro:ai-statement}
This paper is a companion to \emph{Global bilipschitz rigidity of Carnot groups}.
The entire project was carried out
with the assistance of GPT-6.2 Astra and, subsequently, GPT-6.3 Astra,
as well as through numerous conversations with GPT-6 Pro. All proofs
were found by the AI.

My only intellectual contribution to the project was to share with
the AI some ideas that Arthur Bartels and I had developed twenty years
ago concerning an approach based on rational homotopy theory, together
with a few notes of my own accumulated over two decades of intermittent
work on the problem. It is difficult to assess how much this material
contributed to the eventual solution.

I suspect that my more significant contribution was simply persistence.
Whereas GPT-6.3 Astra had solved several other problems and conjectures
I had posed within thirty minutes to three hours, this project required
a sustained effort. In the course of the project, I observed some
intriguing plateaus. ChatGPT would wander through the space of
nilpotent groups, establishing rigidity in an increasing number of
special cases by ad hoc arguments, without any discernible general
pattern emerging. Progress resumed when I presented the AI with
potential counterexamples at the very limits of the methods it had
developed up to that point.

The Lean formalization of the entire project is hosted on GitHub at\newline
\url{https://github.com/hydeparksa/geometry_nilpotent_groups-formalization}.

I do not consider myself an author of this paper in the traditional
sense, and I do not yet fully understand the proofs. I see myself as
a provider of experimental data. For me, the real intellectual work
begins now, with the task of understanding the proofs, absorbing the
ideas behind them, and developing them further. I look forward to
this work and invite others to join me in it.
\route{Part I. The stationary deformation problem}
\section{The hull and the inner comparison}\label{sec:hull}
\index{hull!regular ergodic}\index{stationary action}\index{logarithmic velocity}
\notation{Sg}{S_g}{right action on functions}
\notation{DX}{D_X}{infinitesimal generator}

We turn a single quasi-isometry into a stationary family of increments. We
shall need the scaling argument twice. On the ambient group it gives the
first marking. On a smaller group we must recover a graded isomorphism
without any quasi-isometry hypothesis there. The final step is to
construct the second marking before attempting a full lift.

\subsection{The stationary data}

We use a probability space with a jointly measurable,
ergodic, measure preserving right action of \(G\). Write \(S_gS_h=S_{gh}\) on functions and \(D_X\)
for its infinitesimal generators. These operators act on coefficients
of forms. Translations are strongly continuous in every finite
\(L^p\). Indeed, on a fixed compact group box \(B\) of positive
volume, invariance gives
\[
 |B|\,\|S_hu-u\|_p^p=\int_B\|S_{gh}u-S_gu\|_p^p\,dg.
\]
Use local translation continuity of the orbit function on
the product of the group with the probability space.

On one-forms with values in a fixed Lie algebra set
\[
 dB(X,Y)=D_X B_Y-D_Y B_X-B_{[X,Y]},\qquad
 Q(B)(X,Y)=[B_X,B_Y],\qquad \K(B)=dB+Q(B).
\]
For constant forms the coefficient derivatives are zero. On two
different one-form arguments we alternate without a factor \(1/2\),
so \([B\wedge B]=2Q(B)\). We use \(d_\rho\) for the differential
with \(D_X\) replaced by \(D_X+\rho_X\) in a representation
\(\rho\), and \(d_{\rho,0}\) on constant coefficients.

A regular hull consists of a jointly measurable family of
based smooth maps \(\coc_\omega:G\to H\) with common
quasi-isometry constants, including the radius of coarse density.
The rebasing identity holds for every sample and every group element.
Their left logarithmic velocities and their derivatives
in left frames are uniformly bounded at each order.
Along each fixed flow the map is obtained by integrating
the corresponding translated velocity. In particular we use
\index{cocycle!rebasing}\index{Maurer--Cartan equation}
\notation{K}{\K}{curvature of a form}
\begin{equation}\label{eq:coc}
  \coc(gh)=\coc(g)\,S_g\coc(h),\qquad
  \Theta_X=\left.\frac{d}{dt}\right|_{0}\coc(\exp tX),\qquad
  \K(\Theta)=0 .
\end{equation}
The derivative is at the identity of \(H\).
In particular the first velocity \(\Theta\bmod\gamma_2\h\)
is closed and its mean defines \(a_0\) on \(\gr_1\g\).

We use the smoothing construction of Antonelli and Young
\cite{AY}*{Theorem 7.4, Definition 7.6 and the proof of Theorem 1.3}.
We can start directly with a measurable representative at
bounded distance, using a countable net. The centre of mass of its
values against a fixed smooth kernel based at \(x\) gives a smooth
map \(b(x)\) at bounded distance, with the required uniform derivative
bounds. The essential point is left equivariance. After translating
the target by the inverse of the value at the centre, all the data
in a fixed ball are bounded by the coarse upper inequality.
In exponential coordinates the successive equations for the centre
of mass express it polynomially in finitely many moments. In each
moment all derivatives fall on the kernel.
Take the compact closure, for smooth convergence on compact sets,
of the based maps \(v\mapsto b(x)^{-1}b(xv)\).
The uniform quasi-isometry bounds persist, including coarse
surjectivity by the lower bound. Rebasing defines the action
in \eqref{eq:coc}. Averaging over a Følner sequence and taking
an ergodic component gives the required probability. All the
arguments below apply to any such regular ergodic data.

\subsection{Coordinates and moments}

For a fixed field \(u\) we require
\index{gauge}\index{moment bounds}
\begin{equation}\label{eq:poly}
                 \norm{u}_{L^p}\le C(1+p)^m,\qquad 2\le p<\infty .
\end{equation}
The constants may depend on the field. The same convention
applies to the constants \(C_p\) in estimates unless indicated.
The exponents in power estimates and fixed losses are chosen
before \(p\). Products of a fixed number of factors preserve
this convention by Hölder. A gauge is a stationary \(H\)-valued
function \(b\) whose logarithm and first weak action derivatives
have \eqref{eq:poly}. The transformed cocycle and velocity are
\[
   \coc^b(g)=b^{-1}\coc(g)S_g b,\qquad
   \Psi=\Ad_{b^{-1}}\Theta+b^{-1}db .
\]
Finite products and inverses of gauges are gauges by BCH.
The transformed velocity satisfies \eqref{eq:poly} and
\(\K(\Psi)=0\), and its mean on ordinary abelianisations is
unchanged. To justify the formulas, smooth logarithms by compact
approximate identities of the action. This gives convergence in
the first derivative graph norms in every finite moment. The
group formulas are polynomial in these coordinates and their
differentials. Passing to the limit gives the identities weakly
and the increment formulas along each fixed word in finite
moments. We use this argument also on a subgroup. For forms
one can smooth by the representation
\[
   B\longmapsto
     S_g B(\Ad_{g^{-1}}\cdot,\ldots,\Ad_{g^{-1}}\cdot)
\]
which commutes with \(d\). Adding a fixed finite dimensional
representation on values gives the corresponding smoothing
for \(d_\rho\). For any constant connection on a
finite dimensional space, even with curvature, convergence
in the graph norm of \(d\) also gives convergence for the
covariant differential, whose extra term is bounded.
All uses of Stokes below are limits of identities on
smooth vectors.

\lead{Intrinsic radii.}
Choose sections of \(\gamma_j/\gamma_{j+1}\) in each algebra.
For \(l\ge1\) a group ball of radius \(l\) is described, up to
fixed factors in radius, by bounds \(l^j\) on the logarithmic
coordinates of degree \(j\). Compact sets in a free nilpotent
group can be covered by words with uniformly bounded numbers
of bounded generator segments. One way to see both assertions
is to choose brackets of generators spanning each successive
layer. A commutator word realises its leading bracket, with
higher errors. Correct successive layers by such words.
Coefficients of size \(O(l^j)\) use segments of size \(O(l)\)
and the higher errors have the stipulated bounds by BCH.
The reverse bounds follow by integrating the triangular
logarithmic equation along a length \(O(l)\) path.
In a graded free group dilation also gives exact words for
exponentials of individual Lie monomials, including all higher
corrections. We will use different dilations on different
generators before projecting to the source.

\subsection{Graded comparison}

The following argument will be applied first to \(G,H\) and
then to \(D,\exp N\). For any subgroup write \(Q_D\) for the
conditional expectation onto its invariants, distinguishing it
from the quadratic operator \(Q\) on forms.

\begin{lem}[Intrinsic scaling]\label{le:scaling}
\index{scaling!intrinsic}\index{ergodic theorem}
\notation{QD}{Q_D}{conditional expectation}
Let a jointly measurable cocycle from a simply connected
nilpotent group \(D\) into a simply connected nilpotent group
\(H_1\) be obtained along every fixed generator flow by
integrating its stationary velocities, satisfying \eqref{eq:poly}.
The identities may hold in moment spaces at each fixed endpoint. Suppose the first velocity is
\(a+\eta\), with \(a\) constant on the abelianisation and
\(Q_D\eta=0\). Its additive first error \(f\) satisfies, for
each fixed finite \(p\),
\begin{equation}\label{eq:little}
          \sup_{|d|_D\le l}\norm{f(d)}_{L^p}=o(l).
\end{equation}
In particular the conditional mean of the first error velocity
\(\eta_Y\) on the invariants of each flow \(Y\) is zero. In rescaled logarithmic coordinates
the cocycle converges in every finite moment to the graded
homomorphism with first block \(a\), uniformly on bounded boxes
with the supremum outside the norm.
\end{lem}
\begin{proof}
On a generator \(Y\), \(f(\exp tY)/t\) tends in \(L^2\) by the
mean ergodic theorem to the flow-invariant projection of \(\eta_Y\).
Interpolation gives convergence in all finite moments by raw
velocity bounds. This limit is \(D\)-invariant. Indeed left
multiplication of \(\exp tY\) by a fixed \(h\) changes the point
by a relative displacement of length \(o(|t|)\), since the
coordinate of degree \(j\) in the log of its conjugate is
\(O_h((1+|t|)^{j-1})\). Use the raw linear bound on that
displacement and the identity \(f(hd)=f(h)+S_h f(d)\).
The limit is consequently zero. Bounded word paths give
\eqref{eq:little}, also for negative and shorter segments.

Use a free nilpotent group of class at least the two given
classes on lifts of a basis of the source abelianisation.
Write \(\pi\) for its projection and \(\delta_l\) for ordinary
dilation. Let \(J_0\) be the free graded homomorphism to
\(\gr H_1\) specified by \(a\). For the cocycle \(F\) one has
\index{associated graded Lie algebra}\index{scaling!intrinsic}
\begin{equation}\label{eq:gradedlimit}
   l^{-j}\big(\log F(\pi\delta_l y)\big)_j
                 \ \longrightarrow\ (\log J_0(y))_j .
\end{equation}
Indeed, along each bounded generator word the rescaled bracket
coefficients from degrees \(i,k\) to \(j\) have factors
\(l^{i+k-j}\). They are bounded and tend to the graded ones.
The velocity of degree \(k\) has prefactor \(l^{1-k}\).
The logarithmic equation is a finite polynomial in brackets of
the current log with the velocity. Induction on the layer and
integration give uniform moment bounds on all scaled coordinates,
also for prefixes. They give raw bounds \(C_p(1+l)^j\) on
the actual output over the ball of radius \(l\).
For convergence replace all lower coordinates by their limits
using Hölder and the induction hypothesis. Higher velocities
disappear. The remaining deterministic coefficients of the
first velocity are polynomials of bounded first derivative on
each segment. Integrate its error by parts using \eqref{eq:little}.
This proves \eqref{eq:gradedlimit}.

For a homogeneous source relation of degree \(j\), the actual
logarithm of the projected dilate lies in \(\gamma_{j+1}\dd\)
and is \(O(l^j)\) in linear coordinates. Its length is at most
\(O(1+l^{j/(j+1)})\). Thus the raw bound kills its image in
\eqref{eq:gradedlimit} in degree \(j\), proving factorisation.
For a point with bounded rescaled coordinates take bounded
free representatives. Any converging subsequence of them has
the specified graded source limit by the scaled BCH law.
The limit in \eqref{eq:gradedlimit} therefore depends only on
that graded point, proving the uniform assertion.
\end{proof}

Applied to \(\coc\), ergodicity gives the required centring.
The graded map is an isomorphism by the quasi-isometry bounds.
Indeed, along a sequence of radii tending to infinity pass to a
subsequence with almost sure convergence on a countable dense
set in rescaled coordinates. The upper bound and convergence of
the scaled group laws then give uniform convergence on compact
sets. Here one can use the coordinate ball comparison above to
control displacements tending to zero. The lower bound gives
injectivity and coarse surjectivity gives surjectivity using
bounded scaled preimages. Write \(\Phi\) for the resulting
graded isomorphism. In particular \(\dim\g=\dim\h\).

\subsection{Attainment}

An ideal \(N\triangleleft\h\) is \emph{attained} if some gauge
as above gives
\[
             \Psi=A+\xi,\qquad A=\E\Psi,\qquad \xi\in N .
\]
This notation means that every \(\xi_X\) takes values in \(N\)
almost surely. We minimise dimension among \emph{all} attained
ideals, starting with \(\h\). Keep a realising gauge fixed.
We take its ordinary first coordinate to have mean zero.
Indeed right multiplication of the gauge by a constant
conjugates the velocity by a fixed element and preserves
the ideal. Choose the constant to centre this coordinate.
For the moment the observations apply to any attained \(N\).
Write
\index{ideal!attained}\index{discrepancy ideal}
\notation{N}{N}{attained ideal}
\notation{Nj}{N_j}{intrinsic central series}
\notation{V}{V=N/N_2}{inner first layer}
\notation{W}{W=N_2/N_3}{inner second layer}
\notation{Z}{Z_j}{intrinsic layer}
\notation{D}{D}{inner subgroup}
\notation{d}{\dd}{inner ideal}
\notation{A}{A}{mean velocity}
\notation{xi}{\xi}{centred velocity}
\notation{eta}{\eta}{first fluctuation}
\begin{equation}\label{eq:inner}
 \begin{gathered}
  N_j=\gamma_jN,\qquad V=N/N_2,\qquad W=N_2/N_3,\qquad
  Z_j=N_j/N_{j+1}\quad(j\ge3),\\
  \dd=A^{-1}N,\qquad D=\exp\dd,\qquad
  a=A|_{\dd}\bmod N_2,\qquad \eta=\xi\bmod N_2 .
 \end{gathered}
\end{equation}
Averaging and projecting \(\K(\Psi)=0\) give
\index{Maurer--Cartan equation}\index{curvature}
\notation{rho}{\rho}{ambient action}
\begin{equation}\label{eq:mean}
       \K(A)=-\E Q(\xi)\in N_2,\qquad
       d_\rho\eta=0,\qquad \rho_X=\ad_{AX}|_V .
\end{equation}
Thus \(A\bmod N_2\) is a Lie map.
A correction \(K\) with values in \(N_2\) must satisfy
\(d_AK+Q(K)=\E Q(\xi)\). Already modulo \(N_3\) the quadratic
term disappears. We solve this first linear problem in
Corollary~\ref{co:second}.
The map \(A\bmod N_2\) is onto by surjectivity on
ordinary abelianisations and nilpotence. Consequently \(\dd\)
is an ideal, \(a\) is onto and \(\dim\dd=\dim N\).
The cocycle \(\coc^b|_D\) takes values in \(\exp N\), by the
velocity in \(\h/N\). The representation \(\rho\) annihilates
\(\dd\), and all sufficiently long products of its operators
are zero. The action on every intrinsic graded piece is defined
similarly. In particular
\begin{equation}\label{eq:intertwine}
                    a[X,Y]=\rho_X aY\qquad (Y\in\dd).
\end{equation}

Since \(D\) is normal, \(Q_D\) commutes with the full action.
For \(w=(Q_D\eta)|_{\dd}\), \eqref{eq:mean} gives
\[
              D_X w(Y)=-\rho_Xw(Y)+w([X,Y]).
\]
The right hand side acts by a sum of commuting nilpotents on
\(\Hom(\dd,V)\). The translates of \(w\) on this flow are
polynomials bounded in \(L^2\), hence constant. Ergodicity
and centring give \(w=0\). Lemma~\ref{le:scaling} applies
on \(D\), giving the inner additive \(f\) of the introduction
and, by surjectivity and dimension,
\begin{equation}\label{eq:grinner}
          \gr\dd\simeq\gr N,\qquad \ker a=[\dd,\dd].
\end{equation}
This map intertwines the outer actions by \eqref{eq:intertwine}
and generation. No ergodicity of \(D\) was used.

\subsection{The reversed increment and scalar cuts}

Write \(R_g\) for the integrated action of \(\rho\). The
twisted closed form \(\eta\) defines an increment \(c\)
with zero initial value by integrating \(R_g S_g\eta\)
in left frames. Closedness on the simply connected source
gives independence of the path. Equivalently compare the
cocycle and the mean homomorphism in \(H/\exp N_2\), taking
their difference in the abelian normal subgroup \(V\).
With \(m(g)=R_g^{-1}c(g)\),
\index{cocycle!reversed increment}
\notation{m}{m}{reversed increment}
\notation{f}{f}{inner additive error}
\begin{equation}\label{eq:reversed}
 \begin{aligned}
   c(gh)&=c(g)+R_g S_g c(h),&
   m(gh)&=R_h^{-1}m(g)+S_g m(h),\\
   \partial_X m(g)&=S_g\eta_X-\rho_X m(g),&
   c|_D&=m|_D=f .
 \end{aligned}
\end{equation}
Here \(\partial_X\) is physical differentiation along \(g\exp(tX)\).
Every row killing the action gives an ordinary additive
increment on \(G\). Its velocity has zero conditional mean
on every flow by the proof of Lemma~\ref{le:scaling}.

We will use the following common projections only on scalar
\(L^2\) coefficients.
\begin{lem}[Common cuts]\label{le:cuts}
\index{cut!common}\index{cut!spectral flag}\index{primitive!on a cut}
There are real orthogonal projections \(P_j\) commuting with the
action, annihilating constants and converging strongly to
\(1-\E\). For any centred closed one-form \(\alpha\) in
\(L^2\) twisted by a finite dimensional representation
\(\sigma\) by nilpotent operators, one has a primitive \(p^{(j)}\) with
\[
             P_jp^{(j)}=p^{(j)},\qquad d_\sigma p^{(j)}=P_j\alpha .
\]
\end{lem}
\begin{proof}
Choose an increasing flag of ideals of \(\g\) with one-dimensional
central successive factors. On the difference between the
invariant subspaces for consecutive ideals, the flow of a
lift \(X\) of the factor is central in the action and has no
fixed vectors. Remove the frequencies of modulus below \(1/j\)
on this flow. Sum over the orthogonal differences of the flag.
These projections commute with the action. The limiting
space omits only the full invariants, which are constants.

On this cut the operator \(D_X\) has bounded inverse. In the
Cartan identity
\[
   d_\sigma\iota_X+\iota_X d_\sigma
            =D_X+\sigma_X-\ad_X^*
\]
the last operator denotes the sum of insertions of \(\ad_X\)
in the form arguments. The constant terms together are
nilpotent, so a finite geometric series in \(D_X^{-1}\)
gives the inverse on each degree. Apply the contraction and
this inverse to the cut form, using commutation with the
differential. The identity follows first on smooth vectors
and then by graph approximation. The bound is needed only
at fixed \(j\).
\end{proof}

In what follows any sequence of real orthogonal projections
with these properties may be used. In fact exactness for
untwisted one-forms on each cut suffices. For a representation
by nilpotent operators, take a flag with trivial action on
successive factors by Engel's theorem. Solve the primitive equation on the last
quotient, lift the primitive linearly and subtract its twisted
differential. The remaining closed form is in the preceding
subspace and still on the cut. Iterate. A primitive on a cut
is unique, by the same argument for zero-forms and the absence
of invariant vectors there.

\subsection{The ordinary second marking}\label{sec:secondmark}
\index{marking!second}\index{cut!limit extension}
\notation{pi}{\pi_i}{layer projection}
\notation{beta0}{\beta_0}{ordinary bracket}
\notation{lim}{\mathsf{L}}{extension of the limit}

Fix a splitting through the ordinary second layer of \(\h\),
with projections \(\pi_1,\pi_2\) and graded bracket \(\beta_0\).
Use \(\pi_1\) also on \(V\) and \(\pi_2\) on \(W\) by restriction
and passage to the quotient. Write \(a_0\) also for the pullback
of the first marking to \(\g\), and set
\[
  \eta^0=\pi_1\Theta-a_0,\qquad
  P_j u_j^0=u_j^0,\qquad du_j^0=P_j\eta^0 .
\]
For a single linear extension \(\mathsf L\) of the real
sequence limit put
\begin{equation}\label{eq:secondmark}
 q_j=\E\pi_2\Theta+\tfrac12\E\beta_0(u_j^0,\eta^0),
                      \qquad q_*=\mathsf L((q_j)_j).
\end{equation}
Use it coordinatewise on the space of convergent sequences
enlarged by the finitely many coordinate sequences in this
formula. Such extensions exist by linear algebra. No boundedness
or convergence of the individual sequences is assumed. The value
of any convergent linear combination is its limit. On a
horizontal source section this is the second block of the map on the fourth quotient. A choice made only on that section extends to the
sequences here and to any further finite list without altering
the chosen values. Section~\ref{sec:cutexample} gives
a regular ergodic example with a divergent coefficient.

\begin{lem}[Centred changes of gauge]\label{le:gaugemark}
\index{gauge!centring}
For every attained \(N\) with the gauge centred in the ordinary
first coordinate, let \(p^{(j)}\) be the cut primitive of
\(\eta\) in \eqref{eq:inner}, twisted by \(\rho\). Then
\begin{equation}\label{eq:gaugemark}
       q_j=\pi_2 A+\tfrac12\pi_2\E\beta(p^{(j)},P_j\eta)+o(1).
\end{equation}
\end{lem}
\begin{proof}
Put \(u=\pi_1\log b\), so \(\E u=0\) and
\(\pi_1\eta=\eta^0+du\).
Since \(\pi_1\rho=0\), uniqueness on the cut gives
\(\pi_1 p^{(j)}=u_j^0+P_j u\).
The left logarithmic derivative of the gauge through
degree two yields
\[
    \pi_2 A-\E\pi_2\Theta
          =-\E\beta_0(u,\eta^0)-\tfrac12\E\beta_0(u,du).
\]
Here the bracket with \(a_0\) has zero mean and
the mean of \(d\pi_2\log b\) vanishes. By integration by
parts and self-adjointness,
\[
  \E\beta_0(u_j^0,du)
    =-\E\beta_0(P_j\eta^0,u)
    =\E\beta_0(P_j u,\eta^0).
\]
In the bracket of \eqref{eq:gaugemark} one may omit
the second \(P_j\) since the first factor is on the cut.
After projection this bracket is
\(\E\beta_0(u_j^0+P_j u,\eta^0+du)\).
Expand it and use \(P_j u\to u\) in \(L^2\). The two
changes cancel in the limit, proving the formula.
\end{proof}

\begin{cor}[Matching through the second layer]\label{co:second}
\index{marking!intrinsic}
There is a Lie map \(A_2:\g\to\h/N_3\) equal to \(A\)
modulo \(N_2\). Its correction in \(W\) may be taken to
be any common linear extension of the coordinatewise
limit applied to the sequence
\(\tfrac12\E\beta(p^{(j)},P_j\eta)\).
\end{cor}
\begin{proof}
The bracket \(\beta:\Lambda^2 V\to W\) induced by \(N\) is
equivariant for the actions \(\rho,\rho_2\) on \(V,W\).
Modulo \(N_3\), \(\K(A)=-\E Q_\beta(\eta)\) by
\eqref{eq:mean}. With \(p^{(j)}\) from Lemma~\ref{le:cuts},
\[
  \E Q_\beta(P_j\eta)
       =d_{\rho_2,0}\left(\tfrac12\E\beta(p^{(j)},P_j\eta)\right).
\]
This is the product rule using \(d_\rho(P_j\eta)=0\).
It holds by graph approximation, pairing two \(L^2\) factors.
The left hand side tends to \(\E Q_\beta(\eta)\) by
strong convergence. A linear extension of the limit to
the coordinate sequences of the correcting one-form
commutes with the fixed differential. Adding the resulting
constant one-form into \(W\) kills the curvature, since
\(W\) is abelian in this quotient.
\end{proof}

In particular for \(N_3=0\) this map has second component
\(q_*\) by Lemma~\ref{le:gaugemark} when the same
\(\mathsf L\) is used. It is an isomorphism by surjectivity
on abelianisations and equality of dimensions, proving
Theorem~\ref{th:main} in that case. Otherwise we use
\(A_2\) to choose reference lifts.
On an inner free list send the generators to any lifts in
\(N/N_4\) of their \(A_2\) images. This defines a homomorphism
on the free group. It supplies the second marking of an actual
derived letter and agrees with \eqref{eq:grinner} there. An
inner isomorphism through the third quotient is unnecessary
for this construction.
\section{Estimates on free nilpotent groups}\label{sec:estimates}
\index{free nilpotent group}\index{list of generators}\index{power!infimum}
\notation{r}{r=2^n}{dyadic scale}
\notation{Di}{D_i}{unit derivative}

We replace a family of segments of very different lengths by unit
segments in a free nilpotent group. This allows us to differentiate
before imposing any relations between the segments. The estimates
must survive the passage back to the original action, even when a
power is exactly at its critical value. We end with a sum of
squares in which one more generator enters to first order.
Its estimate will use the actual lengths of the segments.

\subsection{Lists, powers and tests}

A \emph{list} consists of letters \(X_i\) in the source Lie algebra
with positive rational length exponents \(a_i\), written \(X_i:a_i\).
Use the free nilpotent group \(F\) on the list of class at least
\(\max(4,\cl\g)\), with homomorphism \(\pi:F\to G\) sending the
generators to the given letters. They may have repeated, dependent
or zero images. All compact supports below are in exponential
coordinates on \(F\) with Lebesgue Haar measure.
Dilate generator \(i\) by \(r^{a_i}\), denoting the resulting
automorphism by \(\delta_r\). At \(r=2^n\) put
\[
           g_n(y)=\pi\delta_r y,\qquad H[y]=S_{g_n(y)}H .
\]
The dilation precedes projection. The unit derivative \(D_i\)
on \(F\) is left invariant. It acts on a shifted field as
\(D_i H[y]=r^{a_i}(D_{X_i}H)[y]\).
Write \(\partial_i=r^{-a_i}D_i\) and \(D_i^R\) for the right
invariant derivative on \(F\). A subscript referring to a
physical argument on the probability space always means an
action derivative. Pullback of a weak stationary equation is
legitimate even for dependent letters. Test against a smooth
action vector, differentiate the translated test vector, and
integrate in the free variable. This gives the pulled back
identity by density, without restricting a null set to a
submanifold.

For example, consider \(X:1,Y:1,Z:3\) with \(Z=[X,Y]\) in
\(\g\). On a shifted field the commutator of the first two
unit derivatives acts as \(r^2D_Z\) on the action, whereas the
third unit derivative acts as \(r^3D_Z\). The dilation of the
list cannot descend to \(G\) when \(Z\ne0\). On \(F\) we may
nevertheless integrate by parts in all three variables on a
fixed box. The two ways of reaching \(Z\) can be compared after
projection.

A \emph{power} \(u\) on a group means that the norm on the
left of \eqref{eq:little} is at most \(C_p l^u\) for \(l\ge1\),
with \eqref{eq:poly} for \(C_p\). On a flow use \(|t|\le l\).
We use non-negative infima of such powers. In estimates of
powers, writing \(u\) for an infimum always allows \(u+\epsilon\)
for every fixed \(\epsilon>0\). We also denote this convention
by \(u+\). No constant uniform in \(\epsilon\) is required.
A \emph{cost} \(h\) means a bound \(C_p r^h\) on a fixed
compact box, with the supremum outside the moment norm.
A flow of power \(u\) at exponent \(a\) has cost \(au\).
For an additive increment the largest of the letter costs
bounds the whole box by bounded word paths. A spanning set
of generator flows gives the analogous bound in intrinsic
balls. A finite list of rows has a maximum power infimum,
computed on any basis of their span.

The power infimum of a zero row space is zero. In
arguments bounding infima, a proposed length depending
on a real power can be irrational. We then take nearby
rational lengths and a fixed small positive slack in the
test height. The box bounds used in these arguments are
maxima of finitely many continuous expressions. At a
strict improvement keep the height below the return
length before passing to infima. For a drift use a common
upper bound on the defect and tests strictly below the
time length, or keep the old bound at equality. This
convention concerns powers only. An undamped estimate
below will always use a fixed list.

A weak cost is the corresponding bound for pairings against
smooth compact tests, times a fixed finite derivative seminorm
of the test. A \emph{high test} is a smooth compact kernel
with polynomial moments zero through a sufficiently large
fixed degree. We write \(v_n\eqh0\) if
\index{test!high}\index{test!strict gain}\index{square estimate}
\notation{high}{\eqh}{square estimate}
\notation{strict}{\eqs}{strict gain}
\begin{equation}\label{eq:high}
   \norm{\big(\ang{v_n,K}\big)_{n\ge0}}_{L^p(\ell^2)}
        \le C_p\norm{K}_{C^b}
\end{equation}
on each fixed compact support for high tests \(K\), with
\eqref{eq:poly}. The orders are independent of \(p\).
An equality with \(\eqh\) allows this error. The bounded
version uses a uniform single-scale norm. Height \(h\)
means division by \(r^h\). We use \(v_n\eqs0\) for a strict
gain \(O_p(r^{-\epsilon})\) in weak tests, which implies
\eqref{eq:high}. At a positive loss one can always use
geometric summation of a strict gain. At height zero the
undamped condition \eqref{eq:high} must be proved separately.
Both estimates survive further fixed unit derivatives by
transposition. Conversely, after enough further derivatives,
a high estimate holds on arbitrary tests because the adjoint
derivatives annihilate all the prescribed polynomial moments.

\lead{Uniformity of the kernels.}
We can put the supremum over high kernels with
\(\norm{K}_{C^b}\le1\) \emph{inside} \(L^p(\ell^2)\), increasing
\(b\) finitely. Expand such a kernel on a larger cube in a Fourier
series and multiply by a smooth cutoff equal to one on the support.
Project the cutoff modes to the required zero moments by subtracting
fixed smooth functions dual to those moments. The projection fixes
\(K\). The mode at \(k\) has the original \(C^b\) seminorm
\(O((1+|k|)^b)\), and a bound on \(b+\dim F+2\) derivatives
gives the absolutely summable estimate after pairing.
This works for the bounded version and with no moment constraints.
A countable dense family suffices for measurability. Ordinary
and weighted degrees give cofinal moment conditions.

\subsection{Transfer}

For a smooth compact kernel write
\(T_n(K)v=\int K(y)v[y]\,dy\), including integer \(n<0\).
The convolution and differentiation conventions are
\[
 T_n(K)T_n(L)=T_n(K*L),\qquad
 D_{X_i}T_n(K)v=-r^{-a_i}T_n(D_i^R K)v .
\]
We use the following bounds, also at exponent \(p'=p/(p-1)\)
for \(p\ge2\), with constants polynomial in \(p\).
\begin{align}
  \norm{\sup_n|T_n(K)v|}_p &\le C_p\norm{v}_p,\notag\\
  \norm{(T_n(K)v)_n}_{L^p(\ell^2)}
          &\le C_p\norm{v}_p \qquad\left(\int K=0\right),\label{eq:transfer}\\
  \norm{(T_n(K)v_n)_n}_{L^p(\ell^2)}
          &\le C_p\norm{(v_n)_n}_{L^p(\ell^2)}.\notag
\end{align}
The first and third bounds allow domination by positive averages
of fixed compact support. In particular any fixed shifted field
with \eqref{eq:poly} satisfies \eqref{eq:high}.

Here is the argument for the dependence on moments.
First work on the free group. Boxes with sides \(R^{a_\nu}\)
in a homogeneous basis, with bracket weights added, have doubling
volume and bounded enlargement under multiplication at comparable
radii. For smooth normalised kernels at radius \(R\), left and
right translation by an element of a box of radius \(r\le R\)
cost \(O((r/R)^{a_{\min}})\) in \(L^1\) difference, by scaling
and BCH. Here \(a_{\min}=\min_i a_i\). The covering argument
for the maximal operator gives weak type \((1,1)\), and the
strong norm at \(q>1\) is \(O(q/(q-1))\) by truncation.

For a mean-zero kernel set \(Qv=(T_n(K)v)_n\) on any
finite interval of scales. Cancellation and the translation
bound give \(L^2\) operator norms of the entries of \(QQ^*\)
at most \(C2^{-a_{\min}|j-k|}\). Schur's estimate on
\(\ell^2\) gives uniform \(L^2\) bounds for \(Q,Q^*\).
For both these operators the integral of a kernel translation
difference in operator norm outside a fixed enlargement of a
box is bounded uniformly for translations in the box.
Indeed the smaller-scale supports miss that region and the
larger-scale scalar differences sum geometrically.

Apply the Calderón--Zygmund decomposition to the scalar
or Hilbert-valued input, using the norm to select boxes.
Use \(L^2\) on the good part. For each mean-zero bad part
subtract the kernel at the box centre and use the preceding
integral bound. This gives weak type \((1,1)\) for both
operators uniformly. Interpolation gives \(O(1/(q-1))\)
for \(1<q\le3/2\), a bounded norm from \(3/2\) to \(2\),
and the required bound above two by duality. This proves
the middle bound of \eqref{eq:transfer} on the free group.
Transfer finite families to the
action by applying the group estimates to orbit functions on
large Følner boxes, then let the boundary fraction tend to zero.
Finally for a positive average test
\(\sum_n T_n(K)|v_n|^2\) against a positive function in
\(L^{(p/2)'}\) and use the adjoint maximal estimate, with the
direct integral bound at \(p=2\). Jensen gives the third bound
and duality the assertion at \(p'\). In particular the constants
are independent of the images of the free generators. Indeed the
only step involving those images was the use of invariance of
the probability measure in transferring the estimates. This
uniformity allows us to vary a letter, even through zero, while
keeping the free list and the exponents fixed.

\begin{lem}[Changing lists]\label{le:listchange}
\index{list of generators!change of list}
Let \(\iota:H\to F\) be a homomorphism of free lists
intertwining dilations and preserving projection to the
physical group. Let \(u_n^H,u_n^F\) be the pullbacks of
the same ordinary additive increment. Suppose \(P_n\)
are scalar polynomials of bounded order in the left
derivatives of \(H\), with zero constant term. If
\(P_n u_n^H\eqh0\), then for any generator \(D\) of
\(H\) and sufficiently large \(b\),
\[
             \iota_*(D^bP_n)u_n^F\eqh0 .
\]
An estimate on arbitrary compact tests permits \(b=0\).
The conclusion holds on arbitrary compact tests.
\end{lem}
\begin{proof}
Prefix by \(D^b\) to obtain the bound on arbitrary
tests as above. Write \(w_n^H,w_n^F\) for the corresponding
differentiated expressions. By additivity,
\[
 u_n^F(y\iota(h))=u_n^F(y)+S_{g_n^F(y)}u_n^H(h).
\]
For a smooth compact mass-one \(\varphi\) on \(H\),
\[
  \ang{w_n^F,K}
     =\int_F S_{g_n^F(y)}
           \ang{w_n^H(h),\varphi(h)K(y\iota(h))}_h\,dy .
\]
Indeed transfer the derivatives in \(h\) to the test
using the displayed increment identity. The incoming
term disappears. After changing \(y\iota(h)\) back to
the integration variable in \(F\), terms with any
derivative on \(\varphi\) integrate to zero. This
justifies the formula distributionally even for
noninjective maps and for generators mapped to
homogeneous brackets.

Before shifting, the inner pairing is bounded by
\(C\norm K_{C^m} B_n\) for some \(B\in L^p(\ell^2)\)
with \eqref{eq:poly}, uniformly in \(y\) by the kernel
supremum above. It vanishes outside a fixed compact
set of \(y\). Apply the positive version of the last
bound in \eqref{eq:transfer} on \(F\).
\end{proof}
\subsection{Closing differential systems}

\begin{lem}[Character criterion]\label{le:char}
\index{character criterion}\index{universal enveloping algebra}
Take a finite homogeneous system of left invariant linear
differential relations with constant coefficients on \(F\).
Give the generators positive integral degrees, and the unknowns
fixed degrees so each relation is homogeneous. If substitution
of any non-zero complex character in the left sides gives only
the zero solution, high estimates for the right sides imply
the same estimates for every unknown. This holds for square
and bounded tests. These formal degrees need not be the length
exponents.
\end{lem}
\begin{proof}
Let \(\mathcal M\) be the graded left module over the complex
universal enveloping algebra presented by the unknowns and
the homogeneous relations. It is finite dimensional. In the
abelian case the maximal minors annihilate the module and
vanish simultaneously only at the origin, so powers of all
variables annihilate it by the Nullstellensatz. In higher
class divide by the last central layer. Induction and lifting
a homogeneous basis show by degree descent that \(\mathcal M\)
is finite over the polynomial ring of this central layer.
On any finite dimensional fibre of that ring, a last-layer
element acts as a scalar and is a sum of commutators. Taking
the trace shows that all fibres at non-zero central parameters
vanish. A finite presentation over the polynomial ring and
the same minors argument finish the proof. Thus all sufficiently
long words on the unknowns are left consequences of the
relations. We use these identities on pairings modulo those
satisfying the high estimate. Transposition preserves this
subspace, by the polynomial formula for the vector fields.
No moment estimate is required on the other pairings.

A compact mean-zero kernel is a sum of Euclidean derivatives
of compact kernels. Subtract successive coordinate marginals
times a fixed mass-one bump and take primitives in those
coordinates. If moments vanished through a high degree the
primitives lose at most a degree. Rewrite the divergence in
the invariant frame using the polynomial frame matrix and
Haar measure. Bracket fields expand into words of generators.
Retain one derivative and apply the remaining ones to the
kernel. At each iteration the moment and derivative losses
and the supports are bounded. Iterate to the required word
length, leaving enough moments to test each relation. Transfer
the derivatives by parts. The same decomposition on the right
also shows that a kernel of zero mass and zero first generator
moments is a sum of right generator derivatives of mass-zero
kernels, by testing against the additive generator coordinates.
\end{proof}

We will often use just pure powers of the generators. The
character criterion also applies to a single row of an
underdetermined system as follows.

\begin{lem}[Elimination on a row]\label{le:monic}
\index{elimination}
Distinguish letters \(P_h\) in the system above and suppose
the character condition holds for non-zero characters vanishing
on all \(P_h\). Let \(\mathfrak b\) be the Lie ideal generated
by these letters. For any homogeneous element \(u\) of the
presented module and any remaining letter \(I\) there is a
relation
\begin{equation}\label{eq:monic}
          I^m u=\sum_{j<m}a_j I^j u,\qquad
          a_j\in\mathcal U(\mathfrak b)_{(m-j)\deg I}
\end{equation}
in the notation of the universal enveloping algebra.
Thus high estimates of sufficiently high pure \(P_h\) powers
on \(u\), together with high estimates of the original errors,
give high estimates of \(u\) itself.
\end{lem}
\begin{proof}
The quotient by \(\mathfrak b\mathcal M\) is finite dimensional
by the preceding argument. Homogeneous lifts of a basis generate
\(\mathcal M\) over \(\mathcal U(\mathfrak b)\) by descending
degree. This ring is left Noetherian by the Poincaré--Birkhoff--Witt
filtration. The sequence of submodules generated over it by
\(u,Iu,\ldots,I^j u\) stabilises. Take the required homogeneous
part of the next relation. At a character annihilating the
\(P_h\) every coefficient on the right vanishes. Apply
Lemma~\ref{le:char} just to \eqref{eq:monic} for all \(I\)
and the supplied pure powers. Every formal homogeneous
consequence used here is a finite sum of differentiated
relations, so high errors at a common height are preserved.
\end{proof}

\subsection{The heat equation}\label{sec:time}

The character criterion fails for the equation
\((Y+\sum_i X_i^2)u=0\). One may assign arbitrary complex values
to the \(X_i\) and then solve for the value of \(Y\). On pairing
with \(u\), however, the time derivative makes no contribution
to the real part and the squares all have the same sign.
We shall use this distinction twice, in \S\S\ref{sec:trace}
and~\ref{sec:heat}.

\begin{lem}[A time letter]\label{co:time}
\index{heat equation}
Write the free generators as \(X_i,Y,Z_l\), of weights one,
two and arbitrary positive weights respectively. Here we use
the same letters for the left invariant unit derivatives.
Let \(w\) be a real random tempered distribution of fixed finite
Schwartz order with almost surely finite random constant. Put
\(w_n=r^{-J}w\circ\delta_r\) at any fixed height \(J\). Then
\[
  \Big(Y+\sum_i X_i^2\Big)w_n\eqh0,\qquad
  Z_l^2w_n\eqh0\ \text{ for all }l
  \quad\Longrightarrow\quad w_n\eqh0 .
\]
The time letter may be omitted. When present it may be replaced
by \(Y-B\), where \(B\) is a linear combination of brackets of
two letters of weight one. Its real random coefficients satisfy
\eqref{eq:poly} and are constant on the free group and across scales.
\end{lem}

\begin{proof}
First take \(B=0\). Put \(H=Y+\sum_i X_i^2\) and
\(\mathcal P=\{H\}\cup\{Z_l^2\}_l\). Think of a test on a small
ball inside a much larger one. We average at an intermediate
radius. The vanishing moments of the test make the average as
small as we please. For the difference from the average we
shall need only a small power of this radius.

\lead{The local estimate.}
Let \(Q\) be the sum of the weights in a homogeneous basis.
Choose \(0<\rho\le1/2\) and \(d\ge1\) so that all these weights
lie in \([\rho,d]\). Fix a non-negative smooth compact kernel
\(\eta\) of mass one and write
\(\eta_t=t^{-Q}\eta\circ\delta_{1/t}\).
For coordinate balls \(U\Subset V\) we claim that
\begin{equation}\label{eq:localaverage}
 \norm{f-f*\eta_t}_{2,U}\le C t^\rho E_V(f),\qquad
 E_V(f)=\norm f_{2,V}+\sum_{P\in\mathcal P}\norm{Pf}_{2,V}
\end{equation}
for smooth real \(f\) and all sufficiently small \(t>0\).
Here the norms are in the group variable.

Take \(h=\chi f\) with \(\chi\) smooth, supported inside \(V\)
and equal to one near \(\overline U\). Then
\[
 L=\norm h_2+\norm{Hh}_2+\sum_i\norm{X_i h}_2
                         +\sum_l\norm{Z_l h}_2\le C E_V(f).
\]
Indeed, expanding \(H(f^2)\) gives
\[
 2\int \xi\sum_i |X_i f|^2
       =\int f^2 H^*\xi-2\int \xi f Hf .
\]
Take \(\xi\ge0\) equal to one on the support of \(\chi\)
and supported inside \(V\). This controls all first derivatives
needed in expanding \(H(\chi f)\). The same identity with \(Z_l^2\)
in place of \(H\) controls \(Z_l f\) there.

Only the time direction is missing. Write
\(T_s h(x)=h(x\exp(sY))\) and put
\(\Omega(t)=\sup_{|s|\le t^2}\norm{(T_s-1)h}_2\),
or zero if \(Y\) is absent. For \(0<t\le1\) we have
\begin{equation}\label{eq:wordaverage}
         \norm{h-h*\eta_t}_2\le N\big(t^\rho L+\Omega(t)\big).
\end{equation}
Indeed, by the word description in \S\ref{sec:hull}, each
element of \((\operatorname{supp}\eta)^{-1}\) is a product of
at most \(N\) generator segments of length at most one.
Dilate the word by \(t\) and telescope the right translations,
which are unitary. On each segment other than a time segment
use the fundamental theorem of calculus.

\lead{Testing a time increment.}
We know how to test \(Yh\) against a smooth function. We want
to test a time increment against \(h\) itself, since
\(\norm{(T_s-1)h}_2^2=-2\ang{(T_s-1)h,h}\).
Use instead \(v=h*\eta_{ct}\) with \(0<c<1\). By
\eqref{eq:wordaverage}, for \(|s|\le t^2\),
\[
 \norm{(T_s-1)h}_2^2
 \le 2|\ang{(T_s-1)h,v}|
      +2N \Omega(t)\big((ct)^\rho L+\Omega(ct)\big).
\]
In the first pairing integrate \(\ang{Yh,T_{-\sigma}v}\)
from zero to \(s\). Substitute \(Yh=Hh-\sum_i X_i^2h\)
and integrate by parts once in each \(X_i\). It matters
that we differentiate the \emph{translated} kernel, since
the spatial fields need not commute with the time flow.
Indeed
\[
 \norm{X_i T_{-\sigma}v}_2
 \le \norm h_2\norm{X_i T_{-\sigma}\eta_{ct}}_1
 \le C_c t^{-1}\norm h_2 .
\]
On dilating back by \(t\) the kernels are
\(T_{-\sigma/t^2}\eta_c\), a smooth family on a fixed compact
set. Thus the pairing costs at most \(C_c t^2(1+t^{-1})L^2\).
Taking the supremum in \(s\) and solving the quadratic
inequality, we obtain, since \(\sqrt t\le t^\rho\),
\[
                  \Omega(t)\le C_c t^\rho L+2N\Omega(ct).
\]
Now \(\Omega(t)/t^\rho\) is bounded on \((0,1]\), since
\(\Omega(t)\le t^2\norm{Yh}_2\). Choose \(2Nc^\rho<1\) and
take the supremum after division by \(t^\rho\). We obtain
\(\Omega(t)\le C t^\rho L\) with no dependence on \(\norm{Yh}_2\).
This proves \eqref{eq:localaverage} by \eqref{eq:wordaverage},
since \(\chi=1\) on \(U(\operatorname{supp}\eta_t)^{-1}\)
for small \(t\).

\lead{A seminorm for the iteration.}
Write \(B_s\) for the coordinate ball of radius \(s\) about
the identity. We work sample by sample. The uniformity of
the kernels proved above gives, simultaneously for
\(P\in\mathcal P\),
\[
    |\ang{Pw_n,\phi}|\le \mathcal E_n\norm\phi_{C^b},\qquad
                   (\mathcal E_n)\in L^p(\ell^2)
\]
with \eqref{eq:poly}, for high tests supported in
\(\overline B_1^{-1}\overline B_1\). Increase \(b\) to cover
the order of \(w\) as well.

Require our kernels \(K\) to annihilate all polynomials of
weighted degree below \(dM\), with \(M\) a sufficiently large
integer to be chosen. These include all ordinary polynomials
of degree below \(M\). By BCH, translations on either side
do not increase weighted degree. Thus the moment conditions
survive translation, invariant differentiation, inversion and
dilation. Increasing \(M\) will cost us no further derivatives
in the preceding bound.

Take the supremum over such kernels supported in \(\overline B_1\)
with \(\norm K_{C^b}\le1\), and set
\[
 A_n=\sup_K\norm{K*w_n}_{2,B_1},\qquad
       (K*w_n)(x)=\ang{w_n(z),K(xz^{-1})}.
\]
There is a deterministic \(g\ge0\), independent of \(M\), with
\(A_n\le C_\omega 2^{gn}\). Indeed the test against \(w\) is
\(r^{-J-Q}K(x(\delta_{1/r}z)^{-1})\). Its support lies in a
ball of radius \(O(r^d)\) and its fixed Schwartz seminorm grows
at most polynomially in \(r\). No moment of \(C_\omega\) is needed.

For \(\psi\) with the same support and moments we have
\begin{equation}\label{eq:testvalue}
          |\ang{w_n,\psi}|\le C A_n\norm\psi_{C^{b+m}},
                                      \qquad m=\dim F .
\end{equation}
Indeed reflect \(\psi\) by inversion and evaluate its left
convolution with \(w_n\) at the identity. Right invariant
derivatives fall on the reflected kernel, so \(A_n\) controls
the local \(L^2\) norms of all coordinate derivatives up to
order \(m\) at the indicated cost. These control the value at
zero by cutting off inside the ball and integrating once in
each coordinate. We shall use \eqref{eq:testvalue} on the
average. Using it on the difference at every step would lose
derivatives.

\lead{Two radii.}
Here we use that all the \(w_n\) come from one distribution.
For \(R=2^j\) we have exactly
\[
 \ang{w_n,R^{-Q}\phi\circ\delta_{1/R}}
                   =R^J\ang{w_{n+j},\phi}.
\]
Thus to estimate \(K*w_n\) we may compress the kernel and
work at scale \(n+j\),
\[
 K_R=R^Q K\circ\delta_R,\qquad u=K_R*w_{n+j},\qquad
              (K*w_n)(x)=R^J u(\delta_{1/R}x).
\]
Since left invariant operators commute with convolution on the
left, we have, with \(D=Q+db\),
\begin{equation}\label{eq:outertime}
 \norm u_{2,B_1}\le C R^D A_{n+j},\qquad
 \sum_{P\in\mathcal P}\norm{Pu}_{2,B_1}\le C R^D \mathcal E_{n+j}.
\end{equation}
Indeed \(K_R\) has \(C^b\) norm at most \(R^D\), and for
\(x\in B_1\) the test \(K_R(xz^{-1})\) has the required
support and moments in \(z\).

For \(x\in B_{1/2}\) write \((u*\eta_t)(x)=\ang{w_{n+j},\psi_x}\).
Changing variables in the convolution gives
\[
 \psi_x(z)=\int K(y)\eta_t\big(z^{-1}(\delta_{1/R}y)^{-1}x\big)\,dy .
\]
The integrals involve smooth tests on a common compact set,
so we may pass the pairing through the integral. For large \(R\)
and small \(t\) the support of \(\psi_x\) is in \(B_1\).
It has the same vanishing moments as \(K\). Indeed substitute
\(z=(\delta_{1/R}y)^{-1}xv^{-1}\) in a moment integral and
use cancellation in \(y\) for each \(v\).

Differentiate up to \(b+m\) times in \(z\) and expand in
\(\delta_{1/R}y\) at zero to ordinary degree \(M-1\).
All Taylor terms disappear. The argument has size at most
\(R^{-\rho}\) and each derivative of \(\eta_t\) costs at
most a further \(t^{-d}\). Thus \eqref{eq:testvalue} gives
\[
 \sup_{B_{1/2}}|u*\eta_t|
 \le C R^{-\rho M}t^{-Q-d(M+b+m)} A_{n+j}.
\]
Take \(t=R^{-\theta}\) with \(\theta=\rho/(2d)\).
Each increase of \(M\) by one now saves \(R^{-\rho/2}\).
For any prescribed \(S>0\) we may therefore fix \(M\) so that
the last bound is at most \(C R^{-S}A_{n+j}\).

\lead{Absorption.}
Choose \(k\) with \(k\rho\theta\ge S+D\). Write \(U_i\)
for the \(L^2\) norms of the \emph{same} function \(u\) on
\(k+1\) nested balls increasing from \(B_{1/4}\) to \(B_{1/2}\).
Splitting off the average and using \eqref{eq:localaverage}
and \eqref{eq:outertime} on each successive pair gives
\[
 U_i\le C\big(R^{-\rho\theta}U_{i+1}
                   +R^D \mathcal E_{n+j}+R^{-S}A_{n+j}\big).
\]
After \(k\) steps the term containing \(U_k\) is at most
\(C'R^{D-k\rho\theta}A_{n+j}\le C'R^{-S}A_{n+j}\)
by \eqref{eq:outertime}. The constant \(C'\) may depend on
\(M,k\) but is independent of \(R\).
Returning to \(B_1\) at scale \(n\) costs \(R^{J+Q/2}\),
since \(\delta_{1/R}B_1\subset B_{1/4}\). Hence
\[
 A_n\le \lambda A_{n+j}+C_R \mathcal E_{n+j},\qquad
                     \lambda=C'R^{J+Q/2-S}.
\]
Choose \(S>\max(0,g+J+Q/2)\) first, then \(M,k\), and finally \(j\)
large enough that \(\lambda 2^{gj}<1\). The remainder after
\(h\) iterations is bounded by
\(C_\omega 2^{gn}(\lambda 2^{gj})^h\) and disappears. Thus
\[
              A_n\le C_R\sum_{h\ge0}\lambda^h \mathcal E_{n+(h+1)j}.
\]
Forward shifts contract the square norm and the coefficients
are summable. We obtain \eqref{eq:high} by \eqref{eq:testvalue}.
Any larger fixed support reduces to \(B_1\) by a fixed forward
shift, using the same scaling identity.

\lead{The drift.}\index{drift}
Let \(L\) send \(Y\) to \(Y+B\) and fix the other generators.
This gives a homogeneous automorphism of the free group,
triangular by bracket length and of determinant one. In
exponential coordinates \(L,L^{-1}\) are linear, with norms
bounded by a polynomial \(P_\omega\ge1\) in the absolute
values of the coefficients of \(B\). Thus \(P_\omega\)
satisfies \eqref{eq:poly}.

We check that pushing forward by \(L\) preserves the square
estimate for any exactly scaled family
\(v_n=r^{-a}v\circ\delta_r\). Only the support of the transformed
test presents a difficulty, since the change is random.
Choose \(j\ge0\) least with \(R^\rho\ge P_\omega\), \(R=2^j\).
Then \(\psi=R^Q\phi\circ L\circ\delta_R\) has fixed bounded
support since \(\norm{\delta_{1/R}}\le R^{-\rho}\). It retains
the ordinary vanishing moments of \(\phi\). For any fixed
derivative order \(b\) we have
\(2^j R^a\norm\psi_{C^b}\le C P_\omega^N\norm\phi_{C^b}\)
for some \(N\), by minimality of \(j\). Using the uniform
high test bound \(\mathcal E_n\) for \(v_n\) on this support gives
\[
 |\ang{v_n,\phi\circ L}|=R^a|\ang{v_{n+j},\psi}|
   \le C P_\omega^N\norm\phi_{C^b}\sum_{i\ge0}2^{-i}\mathcal E_{n+i}.
\]
Hölder gives the assertion, also for \(L^{-1}\).

Now \(L\) carries \(Y-B\) to \(Y\), so
\(L_*((Y-B)w_n)=Y(L_*w_n)\). Push forward the equations,
applying the preceding observation to each left side, of height
\(J-\deg P\) by homogeneity of the corresponding operator \(P\).
The pushed forward potential still has fixed finite order
and height \(J\). Apply the result without drift and push back
by \(L^{-1}\).
\end{proof}

\lead{The heat kernel alternative.}\index{heat kernel}\index{Rockland operator}
For more general systems one can form a sum of powers of \(P^*P\)
of common homogeneous degree. If this is a positive Rockland
operator, Fischer and Ruzhansky \cite{FR}*{Theorem 2.8} give
its Schwartz heat kernel, after clearing denominators in the
weights. One can then evolve the test and integrate in time,
using its vanishing moments to control large times. Here we
have used only the local estimate \eqref{eq:localaverage}.
\section{Returning to the action}\label{sec:returns}

A bound against smooth tests says little, at first sight, about the value
at the end of one segment. Here stationarity supplies the missing
information. We recover flow bounds by averaging at successive scales, and
a primitive if the errors are square summable at height zero. The same
argument with a drift term will control areas.

\subsection{An additive increment}

Consider a list and an ordinary additive increment \(f\) with
stationary velocities \(\alpha_i\) satisfying \eqref{eq:poly}.
Assume each \(\alpha_i\) has zero projection onto the joint
invariants of the list. This holds for the inner errors,
even on sublists, by the flow centring of
Lemma~\ref{le:scaling}. It also holds for ordinary rows of
\eqref{eq:reversed} on \(G\). Put \(f_n(y)=f(g_n(y))\).

\begin{thm}[Return]\label{th:return}
\index{primitive!stationary}\index{power!return from tests}\index{square estimate}
Suppose \(r^{-s}f_n\) satisfies bounded high tests for \(s>0\).
On every \(X_i\) with \(a_i>s\) the physical flow power
\(s/a_i\) holds. With high square tests one obtains in addition
stationary fields \(p_n\), common to these letters, with
\index{window estimate}
\begin{equation}\label{eq:window}
   (r^{-s}p_n)_n,\qquad
   \big(r^{a_i-s}(\alpha_i-D_{X_i}p_n)\big)_n
                 \ \in L^p(\ell^2)
\end{equation}
with \eqref{eq:poly}. If \(f_n\eqh0\) at \(s=0\) there is
one stationary field \(p_*\) with \eqref{eq:poly} such that
\(f(g)=S_g p_*-p_*\) on the generated subgroup.
\end{thm}

\begin{proof}
Lift the increment to the free group. It is continuous in every
finite moment norm along each generator flow by integration of
its velocity. Translations are strongly continuous in these
norms by \S\ref{sec:hull}. By the increment law, the graph over
a compact word box is thus the continuous image of a compact
set of word parameters. Its projection to the box is a
continuous bijection, hence a homeomorphism. Every compact
neighbourhood lies in such a box.

Choose a smooth compact kernel \(\varphi\) of mass one and
vanishing nonconstant moments through a sufficiently high
degree, allowing signs. Put
\begin{equation}\label{eq:pn}
 \begin{split}
 p_n&=-\ang{f_n,\varphi},\qquad H_n=p_{n+1}-p_n,\\
 R_{i,n}&=\alpha_i-D_{X_i}p_n
        =-r^{-a_i}\ang{f_n,D_i^R\varphi}.
 \end{split}
\end{equation}
Indeed translate the base on the left, subtract the initial
increment and transfer the derivative to the kernel.
Differences of the two neighbouring kernels are high, also
after a fixed invariant derivative if the starting order was
chosen large enough. Therefore
\[
           (r^{-s}H_n)_n,\qquad
           \big(r^{a_i-s}(R_{i,n+1}-R_{i,n})\big)_n
\]
are square, or bounded in the bounded case. In particular
\(R_{i,n}\) converges in every finite moment for \(a_i>s\).

To identify the limit let \(k\) be any old cost for \(f_n\).
Further base derivatives act only on the already mass-zero
kernel in \eqref{eq:pn}, giving
\[
       \norm{D_{X_j}^b R_{i,n}}_p
                       \le C_{b,p}r^{k-a_i-ba_j}.
\]
Fix \(j,t\) and put \(U=S_{\exp(tX_j)}\). Repeated integration
along the flow gives, for \(b\) sufficiently large,
\[
 \norm{(U-I)^bR_{i,n}}_2\le |t|^b\norm{D_{X_j}^bR_{i,n}}_2
 \longrightarrow 0 .
\]
Thus \((U-I)^b\) kills the limit. So does \(U-I\), since its range
is orthogonal to its kernel. The limit is therefore joint invariant
and vanishes by centring and orthogonality of derivatives to the
invariants.
This works for any polynomial old cost, including when some
other letters have \(a_j\le s\).

Sum the residual differences from above. For \(s>0\) sum
the differences of \(p_n\) from below. Geometric convolution
gives \eqref{eq:window}, or the corresponding single-scale
bounds. On a segment of length at most \(r^{a_i}\) integrate
the residual and add the endpoint difference of \(p_n\).
This gives the power assertion by choosing \(r\) dyadically.

\lead{The zero endpoint.}
We prove a uniform bound for \(p_N-p_0\) from the high square
estimates. The individual square bound on \(H_n\) alone would
not suffice. For instance, the scalar sequence \(1/(n+1)\)
is square summable and its partial sums diverge. We exploit the
fact that each difference is a derivative on the action. This
allows us to sum after pairing against a test field, moving the
derivative to the factor varying on the longer scale.

Write \(H_n=\ang{f_n,h}\) with a fixed
kernel of sufficiently many vanishing moments. By the
right derivative decomposition in Lemma~\ref{le:char}
write \(h=\sum_i D_i^R h_i\), retaining enough moments
on the \(h_i\) for the high square estimate. Additivity
and \(\int h_i=0\) give
\[
           H_n=-\sum_i 2^{na_i}D_{X_i}\ang{f_n,h_i}.
\]
Both \(\ang{f_n,h_i}\) and \(2^{na_i}D_{X_i}H_n
=-\ang{f_n,D_i^R h}\) satisfy the square estimate.

Take \(A_m=T_m(\phi)\) for a smooth compact kernel of
mass one and zero first generator moments, \(m\in\mathbb Z\).
Pair \(H_n\) against a bounded test field \(v\), first
using \(A_n v\). Transfer the derivative in the display
to this factor. Then \(2^{na_i}D_{X_i} A_n v\) has a
mass-zero kernel, so \eqref{eq:transfer} at \(p'\) and
Cauchy--Schwarz in \(n\) bound the sum by \(C_p\norm v_{p'}\).

For the rest use continuity at small scales to write
\[
 (1-A_n)v=\sum_{j\ge0}(A_{n-j-1}-A_{n-j})v,\qquad
 A_{m-1}-A_m=\sum_i 2^{ma_i}D_{X_i}T_m(k_i),
\]
where the second identity uses the same decomposition
with mass-zero \(k_i\), by the vanishing first moments
of the difference. With \(m=n-j\) transfer this derivative
to \(H_n\), gaining \(2^{-ja_i}\) from the second square
estimate above. For each fixed \(j\) use \eqref{eq:transfer}
on \(T_{n-j}(k_i)v\), including negative indices. Hölder
and summation of the geometric bounds give
\[
       \big|\E[(p_N-p_0)v]\big|\le C_p\norm v_{p'} .
\]
The same estimate on a tail tends to zero for fixed \(p\),
by the two square bounds involving \(f_n\). Thus \(p_N\)
converges in every finite moment to a field satisfying
\eqref{eq:poly}. Since \(R_{i,n}\to0\), its derivatives
are \(\alpha_i\). Integrate on each flow and use additivity to
obtain the stationary primitive on the whole generated subgroup.
\end{proof}

We call \eqref{eq:window} a square estimate at cost \(s\) on
the indicated arms. The separate fields \(p_n\) can be used
on other lists at the same physical lengths. A strict power
below \(s\) at the indicated length also gives such an estimate
on that flow. Use \eqref{eq:pn} in one dimension and sum
the geometric gain.

\subsection{A drift for a nonadditive increment}

\begin{lem}\label{le:drift}
\index{drift}
Let \(k\) on the generated subgroup satisfy
\[
              k(gl)=k(g)+S_g k(l)+e(g,l) .
\]
On a list with \(Y:a\), suppose \(k\) costs \(a+\), the
defect on two boxes costs \(a-\epsilon\), and the tests
on \(k_n/r^{a-\epsilon}\) are bounded high. Take \(0<\epsilon<a\).
Then for a list-invariant \(b\) with \eqref{eq:poly},
\[
          k(\exp(tY))=t b+O_p(r^{a-\epsilon})
                                  \qquad(|t|\le r^a).
\]
Here \(O_p\) means a bound in \(L^p\) with \eqref{eq:poly}.
\end{lem}
\begin{proof}
The high tests presuppose that the corresponding pairings
exist as integrals in \(L^2\). We may work with a continuous
increment on the free group. Indeed choose a relatively compact
unit neighbourhood \(U\) there and a locally finite partition of
unity \((\chi_j)\) subordinate to translates \(g_j U^{-1}\). Put
\[
           \widetilde k(g)=\sum_j\chi_j(g)k(\pi g_j).
\]
Whenever \(\chi_j(g)\ne0\) we have \(g_j=gu\) with \(u\in U\).
Thus the change from \(k(\pi g)\) costs \(a-\epsilon\) on a box,
by the defect bound and the unit bound on \(k(\pi u)\).
The same estimate on a larger box controls the change of defect.
Integration against the tests preserves the required bound,
and the conclusion for the replacement implies that for \(k\).

Write \(k\) for \(\widetilde k\). The letters now denote the free
generators, \(g_n(y)=\delta_r y\) and \(S_g=S_{\pi g}\). Smooth by
\(K_n(g)=\int k(g g_n(y))\varphi(y)\,dy\) using the preceding
moment kernel. Adjacent-scale differences telescope from below
to give \(K_n(1)=O_p(r^{a-\epsilon})\). The derivatives along
the \(Y\) flow at the identity, denoted \(b_n\), have
differences \(O_p(r^{-\epsilon})\) by moving the derivative
onto the adjacent difference kernel. Thus \(b_n\to b\) at
that rate. At \(g\) in the box first move the derivative to
the kernel, then use the increment law. It gives
\(\partial_Y K_n(g)=S_g b_n+O_p(r^{-\epsilon})\).
For fixed \(g\) in the free group the translated differentiated
kernel differs from the original in \(L^1\) by
\(O_g(r^{-a-a_{\min}})\). Use the old cost to conclude
\(\partial_Y K_n(g)-b_n\to0\), proving invariance. Finally
\(K_n(g)-k(g)=O_p(r^{a-\epsilon})\) by the increment law.
Integrating the derivative along \(Y\) proves the assertion.
\end{proof}

\subsection{Products and interval integrals}\label{sec:products}

In a flow box for a generator of length \(r^a\), call values
at the beginning of a line \emph{incoming} and increments
from there \emph{fresh}. On integrating an ordinary additive
increment the fresh part is a stationary shift of a based
increment. Estimates are uniform in the line, with the
supremum outside the moment norm. A physical density whose
subinterval integrals cost \(k\) has weak cost \(k-a\) in
the unit box by integration by parts. In a unit derivative
one can first subtract the incoming constant. A finite cover
by flow boxes suffices.

Suppose \(u,v,w\) are fresh costs on this arm, with physical
powers \(u/a,v/a,w/a\) for the corresponding increments
\(f,g,h\). Suppose the velocities have \eqref{eq:poly}. Then
the based integrals have costs
\begin{align}
       \int f\,dg &:\quad \max(a,u+v)+,\notag\\
       \int fg\,dh &:\quad \max(u+v+w,a+\max(u,v))+ .
                                                  \label{eq:areas}
\end{align}
For the first line bisect intervals down to unit length.
At length \(l\) there are \(O(r^a/l)\) products of fresh
increments of size \(O_p(l^{(u+v)/a})\). For the second,
difference \(fg\) and retain one undifferenced factor at
full cost. Unit fragments use the velocities. At most
logarithmic losses result. To treat incoming values expand
them separately, for example adding the possible cost
\(u_{\rm in}+v\) in the first line. These rules also apply
when only the indicated bilinear pairings of increments
are bounded. In that case the bounds on products must hold
for the two successive pieces of the split.

\begin{lem}[Stationary replacement on a flow]\label{le:replacement}
\index{stationary replacement}
Write \(A(x,y)=S_x A(0,y-x)\) for a measurable based interval
quantity with bounded moments on lengths at most one. Suppose
its defect at any split of an interval of length \(l\ge1\)
is \(O_p(l^\gamma)\) for \(0<\gamma<1\). There is a fixed
field \(H\) with \eqref{eq:poly} such that
\[
           A(0,L)=\int_0^L S_t H\,dt+O_p(L^\gamma)
                                       \qquad(L\ge1).
\]
\end{lem}
\begin{proof}
Write \(A(t)=A(0,t)\), \(P_t=\int_0^t S_u\,du\) and
\(E(s,t)=A(s+t)-A(s)-S_s A(t)\). For \(h>0\) put
\[
 R_h(t)=P_t\frac{A(h)}h+(I-S_t)\frac1h\int_0^h A(u)\,du .
\]
Integrating the defect in each argument gives
\[
 h\big(A(t)-R_h(t)\big)=\int_0^t E(u,h)\,du-\int_0^h E(t,u)\,du .
\]
Thus \(A(L)-R_h(L)=O_p(L^\gamma)\) for \(L\le h<2L\).
The point of retaining the boundary term in \(R_h\) is that
on doubling \(h\) only defects remain:
\[
 R_{2h}(L)-R_h(L)
 =P_L\frac{E(h,h)}{2h}+(I-S_L)\frac1{2h}\int_0^h E(u,h)\,du .
\]
Indeed \(P_L(S_h-I)=(S_L-I)P_h\). Sum over the dyadic scales from
one up to the first power of two at least \(L\). The boundary terms,
including that of \(R_1\), cost \(O_p(L^\gamma)\) in all. The terms
under \(P_L\) give the beginning of
\[
 H=A(1)+\sum_{j\ge0}2^{-j-1} E(2^j,2^j).
\]
Since \(\gamma<1\), the series satisfies \eqref{eq:poly} and the
omitted tail costs \(O_p(L^{\gamma-1})\) before applying \(P_L\).
\end{proof}

In particular the first line of \eqref{eq:areas} with
\(u+v<a\) has this replacement with any positive
\(\gamma\ge (u+v)/a\) below one for which the bounds hold.
If the incoming times fresh cost is also below \(a\),
the resulting physical density equals a shifted fixed field
up to a strict weak gain. This follows by testing the integral
in each flow box, since the incoming times fresh contribution
is controlled on every subinterval. Consequently the density
has square estimates on high tests by \eqref{eq:transfer}.

\subsection{An affine estimate on a box}

\begin{lem}\label{le:affine}
\index{affine estimate}
For an ordinary additive increment put \(u_n=r^{-s}f_n\)
with \(s>0\). Suppose that on each letter either
\begin{equation}\label{eq:affine}
 D_i u_n=H_i[y]\qquad\text{or}\qquad
 D_i u_n=D_i(e_{i,n}[y])+d_{i,n}[y]
\end{equation}
with \(H_i\) fixed or both stationary sequences square.
Write \(\xi_i(y)\) for the additive generator coordinates.
Then
\[
       u_n(y)=\sum_i \xi_i(y) A_{i,n}+L_n(y)
\]
where \(A_i\in L^p(\ell^\infty)\), square in the second case,
and \(L\in L^p(\ell^2(L^2(Q)))\) on every fixed compact \(Q\).
In particular \(u_n B[y]\eqh0\) for any fixed field \(B\)
satisfying \eqref{eq:poly}.
\end{lem}
\begin{proof}
A compact smooth kernel of zero mass and first generator
moments is a sum of left generator derivatives of mass-zero
kernels, by the divergence decomposition of Lemma~\ref{le:char}
on the left. Pairing \(u_n\) with such a kernel therefore
gives a square sequence by \eqref{eq:affine} and transfer.
Choose a smooth compact kernel \(\varphi\) of mass one and
zero first moments. Then \(c_n=\ang{u_n,\varphi}\) is
square by differencing it with \(2^{-s}c_{n-1}\) and
summing geometrically. Set
\[
 A_{i,n}=\ang{D_i u_n,\varphi},\qquad
 U_n(y)=\int\varphi(z)u_n(yz)\,dz=u_n(y)+c_n[y].
\]
The bounds on \(A_{i,n}\) follow by transfer. For fixed
\(y\), \(D_i U_n(y)-A_{i,n}\) tests \(u_n\) against the
difference of a translated right derivative and a left
derivative, with zero mass and first moments. Integrate
along bounded word paths. This gives a square bound on
\(U_n(y)-\sum_i\xi_i(y)A_{i,n}\), uniform on compact sets
of \(y\). Integrate its squares. For the other term use
\begin{equation}\label{eq:positive}
     \norm{\left(\norm{b_n[y]}_{L^2(Q)}\right)_n}_{L^p(\ell^2)}
             \le C_{p,Q}\norm{(b_n)_n}_{L^p(\ell^2)},
\end{equation}
which follows by the positive dual maximal argument of
\eqref{eq:transfer} applied to \(|b_n|^2\). For the product
use Cauchy--Schwarz on the box for the error, positive
maximal transfer for \(|B|^2\), and the mass-zero estimate
on \(\xi_i K\) for the linear part.
\end{proof}

In \eqref{eq:affine} the second case follows from
\eqref{eq:window} at \(s\) on the individual flow. The
primitives can differ between letters. It also holds with
\(e_{i,n}=0\) on arms shorter than \(r^s\).

\subsection{An area at the limiting exponent}

Here is the estimate needed for the unprojected first area
in the trace argument. It includes directions invisible
to a scalar triple tensor.

\begin{lem}\label{le:area}
\index{area estimate}
Use any inner list of letters at exponent one and a letter
\(Y\in[\dd,\dd]\) at exponent two. For any two coordinates
\(f,g\) of the entire inner additive error, with velocities
\(\eta^f,\eta^g\), one has
\[
     f_n/r\eqh0,\qquad
     (f_n/r)\eta_I^g[y]\eqh0\quad(I:1),\qquad
                f_n\,\eta_Y^g[y]\eqh0 .
\]
The first two assertions hold with or without \(Y\).
\end{lem}
\begin{proof}
First take an auxiliary list with all the letters needed
to express \(Y=\sum_l [X_l,Z_l]\) at exponent one and
\(Y\) at two. The derivative \(D_Y(f_n/r)\) is a sum
of commutators \([D_{X_l},D_{Z_l}](f_n/r)\), by pullback
and closedness. This is an identity on the increment. The
first derivatives on all the exponent-one letters are
fixed shifted fields. Lemma~\ref{le:char} gives high squares
for \(f_n/r\), so Theorem~\ref{th:return} gives
\[
        (r^{-1}P_n)_n,\qquad
        (r e_n^f)_n=(r(\eta_Y^f-\partial P_n))_n
                                      \quad\text{square},
\]
where \(\partial=D_Y\) on the probability space. Obtain
\(Q_n,e_n^g\) for \(g\) in the same manner.
On the original list use these estimates in Lemma~\ref{le:affine}.
This proves the first two assertions and gives
\(\sup_n\norm{f_n/r}_{L^2(Q)}\) in every moment.

\lead{A truncation estimate.}
For a smooth mass-zero kernel \(K\), \(T_n=T_n(K)\), one has
\begin{equation}\label{eq:trunc}
 \norm{\left(T_n\sum_{0\le j\le n} H_j\right)_{n\ge0}}_{L^p(\ell^2)}
            \le C_p\norm{\sum_{j\ge0}|H_j|}_p .
\end{equation}
For finite sequences it suffices by duality to control
\(\sup_{m\ge0}|\sum_{n\ge m}T_n^*u_n|\) in \(L^{p'}\)
by \(C_p\norm{u}_{L^{p'}(\ell^2)}\).
Let \(A_m\) be a smooth probability transfer at scale \(m\).
The maximal function of \(A_m\sum_n T_n^*u_n\) has this
bound by \eqref{eq:transfer} and its dual. For \(n\ge m\)
the kernel of \((1-A_m)T_n^*\) is bounded by
\(C2^{-(n-m)a_{\min}}\) times a positive normalised box
kernel at scale \(n\), by translation of the larger kernel.
For \(n<m\) the same holds for \(A_m T_n^*\) with scales
reversed by cancellation. Geometric summation bounds the
difference pointwise by a constant times the box maximal
function of \(\sup_n|u_n|\), proving \eqref{eq:trunc}.

\lead{The doubled letter.}
Suppress shifts on stationary factors in the next identity,
in which \(D_Y\) is the unit derivative on the free group.
One-dimensional weak differentiation gives
\[
 f_n\eta_Y^g=P_n\eta_Y^g+(f_n-P_n)e_n^g
        +r^{-2}D_Y\big((f_n-P_n)Q_n\big)-e_n^f Q_n .
\]
The last three terms are square at arbitrary compact tests
by the estimates on \(P_n,Q_n,e_n^f,e_n^g\), \eqref{eq:positive},
the box bound on \(f_n/r\) and Cauchy--Schwarz in the box.
For the first term set \(P_{-1}=Q_{-1}=0\),
\(e_{-1}^g=\eta_Y^g,\ u_j=P_j-P_{j-1}\).
On stationary fields write
\[
 \begin{split}
 P_n\eta_Y^g&=\sum_{j=0}^n H_j+
                  \partial\sum_{j=0}^n u_jQ_{j-1},\\
 H_j&=u_j e_{j-1}^g-(\partial u_j)Q_{j-1}.
 \end{split}
\]
Indeed expand \(\eta_Y^g=e_{j-1}^g+\partial Q_{j-1}\)
in each term. The sequences
\[
    (2^{-j}u_j),\quad (2^j\partial u_j),\quad
    (2^{-j}Q_{j-1}),\quad (2^j e_{j-1}^g)
\]
are square by the two windows. For the derivative of
\(u_j\) difference the residuals, keeping the fixed
initial term. Hence the absolute sum of the \(H_j\)'s
satisfies \eqref{eq:poly} by Cauchy--Schwarz, so apply
\eqref{eq:trunc}. In the other term move the derivative
to the test with factor \(r^{-2}\). The sequence
\(r^{-2}\sum_{j=0}^n u_j Q_{j-1}\) is square by
geometric convolution with \(2^{-2(n-j)}\), since the
products of the two normalised sequences are absolutely
summable. Apply \eqref{eq:transfer}. This
proves the third assertion at exactly the indicated height.
\end{proof}
\route{Part II. What the asymptotic cone detects}
\section{The stable subspace of the first layer}\label{sec:residuals}

Suppose we can improve the linear bound on some coordinates of the first
error. Throw those coordinates away and try again on the resulting
subgroup. We show that what remains is intrinsic, and compare the brackets
of two remaining directions by traversing them at different speeds.
The distinction between the whole group and the subgroup will matter
throughout. A stationary primitive for a non-zero invariant row on
the whole group, with the bounds of \eqref{eq:poly}, would allow
a further change of gauge.

For \(B\subset V\) a subspace write
\[
           \dd_B=a^{-1}B,\qquad D_B=\exp\dd_B,\qquad
           \wt B=\{n\in N:n\bmod N_2\in B\}.
\]
Always use the intrinsic length of the indicated subgroup.
Define \(L(B)\subset V\) as the least subspace modulo which
\(f\) has a power strictly below one on \(D_B\). This subspace
exists by taking the common kernel of the rows having
the required property, then using a finite basis of such rows.
The map \(L\) is monotone by restriction. Set
\index{stable subspace}\index{power!residual space}
\notation{E}{E}{stable subspace}
\notation{LB}{L(B)}{remaining directions}
\notation{DB}{D_B}{subgroup over a subspace}
\begin{equation}\label{eq:chain}
          V_0=V,\qquad V_{j+1}=L(V_j),\qquad
          E=V_j\quad(j\text{ sufficiently large}).
\end{equation}
This chain decreases, \(L(E)=E\) and \(E\subset V_1\).
Adding \(S_gv-v\) to \(f(g)\) with \(v\) satisfying
\eqref{eq:poly} preserves all these spaces.

\subsection{Minimality}

Return to the choice of a minimal attained \(N\).
If \(x\in V^*\) annihilates the action and \(x m\) has a
stationary primitive \(u\) on the whole group with \eqref{eq:poly},
then \(x=0\). Indeed, otherwise centre \(u\), lift it by
a fixed \(n\in N\) with \(x(n\bmod N_2)=1\) and use the
additional gauge \(\exp(-u n)\). Its first derivatives have
\eqref{eq:poly} by the primitive equation. It kills the
\(x\)-component of the discrepancy and preserves the mean
modulo \(N_2\), attaining \(\wt{\ker x}\), a proper ideal.
We shall use this contradiction repeatedly.

In fact the minimal ideal depends only on the stationary
data. This will also clarify the scope of the second marking
in \S\ref{sec:cutexample}.

\begin{lem}\label{le:least}
\index{ideal!least attained}\index{gauge!independence}
There is a least attained ideal. For this ideal \(\dd\) and
the spaces \(V_j,E\) are independent of the realising gauge.
\end{lem}
\begin{proof}
Suppose gauges \(b_0,b_1\) attain ideals \(N,N'\) and
put \(u=b_0^{-1}b_1\). Work in \(H/\exp(N+N')\), where
the two velocities \(\alpha_0,\alpha_1\) are constant.
On each flow we have
\[
  S_{\exp(tX)}u=\exp(-t\alpha_0 X)\,u\,\exp(t\alpha_1 X).
\]
By BCH the logarithm on the right is a polynomial in \(t\)
with coefficients in \(L^2\). Its norm is constant by
stationarity, so the polynomial is constant. Thus \(\log u\)
is invariant in \(L^2\), hence constant by ergodicity.
Back in \(H\), adjust \(b_1\) on the right by a constant and write
\(u=n n'\) with factors in \(\exp N,\exp N'\).
Indeed lift the logarithm modulo \(N'\) linearly to \(N\),
exponentiate and take the remainder. Both factors are gauges
by BCH. The gauge \(b_0n=b_1(n')^{-1}\) attains \(N\cap N'\)
since its velocity is deterministic modulo each ideal.
A dimension minimiser is therefore least.

If \(N=N'\), before adjustment we have \(u=n h\) with
\(h\in H\) constant and \(v=\log n\bmod N_2\) centred,
by absorbing a constant into \(h\). Right multiplication
of the gauge by \(n\) changes the velocity modulo \(N_2\)
by \(dv+\rho v\), leaving its mean there unchanged.
The final constant acts by \(\Ad_{h^{-1}}\), so \(\dd\)
is unchanged. With \(T_h=\Ad_{h^{-1}}|_V\), the inner
marking becomes \(T_h a\) and its additive error on \(D\)
becomes \(T_h(f(g)+S_gv-v)\). Hence the new chain in
\eqref{eq:chain} is \(T_h V_j\). By Lemma~\ref{le:conj}
below, \(V_1\) is fixed pointwise by every such \(T_h\)
since \(A\) is onto modulo \(N_2\). This proves the
assertion for the whole chain.
\end{proof}

\subsection{Inner directions from the ambient action}

Let \(\pi_1:V\to\gr_1\h\) be the ordinary first projection,
\(\mathcal R V=\sum_X\rho_X V\) and \(V^\rho=\bigcap_X\ker\rho_X\).
We need the following two gains for any attained \(N\).
\begin{lem}\label{le:conj}
On \(D\) the projection of \(f\) modulo \(V^\rho\) has a
power strictly below one. On \(D_{\ker\pi_1}\) its projection
modulo \(\mathcal R V\) has power at most \(1/2\).
\end{lem}
\begin{proof}
Fix \(X\in\g\), \(Y\in\dd\) and \(l\in V^*\). Conjugating
a long segment \(y_s=\exp(sY)\) by a shorter one
\(x_t=\exp(tX)\) displays the two actions of \(X\).
Put \(Y_j=(\ad X)^jY/j!\) and \(l_j=l\rho_X^j/j!\).
For \(s,t\ge1\), the first identity in \eqref{eq:reversed} gives
\[
 l f\Big(\exp\sum_j st^jY_j\Big)
       = S_{x_t}\sum_j t^j l_j f(y_s)+O_p(t^B).
\]
Indeed the argument on the left is \(x_ty_sx_t^{-1}\in D\).
Since \(R\) is trivial on \(D\), the omitted term is
\(l(1-S_{x_ty_sx_t^{-1}})c(x_t)\), polynomially bounded
in \(t\) by integration of \(R_{x_t}S_{x_t}\eta_X\).

Both sums terminate. By descending induction on \(b\ge1\)
we show that the two functions
\[
       F_p(z)=\norm{l f(\exp(zY_b))}_p,\qquad
       G_p(z)=\norm{l_b f(y_z)}_p
\]
have powers strictly below one. Take \(s=r^m,\ t=qr\)
with \(q=1,2\), \(r\ge1\), and put \(h=m+b\).
For \(m\) sufficiently large all terms of degree \(j\ne b\)
cost strictly less than \(h\), on the left when taken on
their own flows. For \(j<b\) use the linear bound. For
\(j>b\) a power \(u<1\) gives costs \((m+j)u\) on the
left and \(j+mu\) on the right. Take also \(B<h\).

To separate the leading flow on the left put
\(v_j=st^jY_j\). Every BCH monomial of
\[
             \log\Big(\exp(-v_b)\exp\sum_j v_j\Big)
\]
contains a letter other than \(v_b\). Thus in the letters
\(r^{-\epsilon}v_b\) and \(r^{d\epsilon}v_j\) for \(j\ne b\),
where \(d=\cl\dd\), its coefficients are bounded. A monomial
with \(a\) copies of \(v_b\) and \(k\ge1\) other letters
acquires a factor \(r^{(a-dk)\epsilon}\) with \(a+k\le d\).
For small \(\epsilon>0\) all these
flows cost strictly less than \(h\). The same holds for
the product by bounded word paths in the free group and
additivity of \(f\) on \(D\).

Taking norms and using stationarity now gives, for some \(\delta>0\),
\[
       |F_p(q^b r^h)-(qr)^b G_p(r^m)|\le C_p r^{h-\delta}.
\]
Hence \(F_p(z)/z\) changes by at most \(C'_p z^{-\delta/h}\)
on replacing \(z=r^h\) by \(2^bz\). It tends to zero by
Lemma~\ref{le:scaling}. Summing towards infinity gives the
gain for \(F_p\), then substitution gives it for \(G_p\).
Negative times have the same norms by stationarity.
At \(b=1\) this gives the gain on every inner flow for the
rows \(l\rho_X\). These span the annihilator of \(V^\rho\),
so finitely many rows and generator flows suffice.

Finally \(\dd_{\ker\pi_1}=\dd\cap[\g,\g]\) since the
ordinary first marking is invertible. Every basis flow
there has ambient length \(O(1+|t|^{1/2})\). Modulo
\(\mathcal R V\), \(m\) is ordinary additive on the
ambient group. Its raw linear estimate in ambient length
and bounded word paths give the second assertion.
\end{proof}

\subsection{Transport in the entire second layer}

On an inner free list let \(A^{\rm f}\) be the reference
homomorphism into \(\exp(N/N_4)\) obtained by lifting \(A_2\)
on the letters. Choose a section \(v\mapsto v^\sharp\) of
the first layer. Use the actual cocycle pulled back to the
list, writing \(\coc^b\) for its projection. Put
\begin{equation}\label{eq:defK}
      K'=\log\big((A^{\rm f})^{-1}\coc^b\exp(-f^\sharp)\big)
          \in N_2/N_4,\qquad K_2=K'\bmod N_3 .
\end{equation}
Only the fixed \(A_2\) is needed for \(K_2\), so this
component descends to \(D\). If a letter \(I\) has marking
\(i=aI\), then
\begin{equation}\label{eq:K2}
          \partial_I K_2=H_{2,I}[y]+\beta(f,i+\partial_I f/2).
\end{equation}
Here \(H_{2,I}\) is the second component of
\(\Psi_I-A_2 I-\eta_I^\sharp\), and we suppress pullbacks
of increments to the running point. This follows by the
two-step BCH formula, or by the differentiation in
\S\ref{sec:powers} below. In particular every alternating
form \(\omega=l\beta\), \(l\in W^*\), has the same potential
equation after applying \(l\).

\begin{lem}[Two lengths]\label{le:transport}
\index{two lengths}\index{transport}
For any \(A'\subset B'\subset V\), put \(M=L(A')\),
\(M'=L(B')\). Then
\begin{equation}\label{eq:transport}
    \beta(M,B')+\beta(A',M')\ \subset\
                          \beta(M,A'+M').
\end{equation}
\end{lem}
\begin{proof}
Take \(l\) annihilating the right hand side. Use a lift \(Y\)
over \(A'\) at exponent one and \(X\) over \(B'\) at
\(1-\epsilon\). Choose rational \(\epsilon>0\) so small that
the strict physical powers on the two subgroups modulo
\(M,M'\) respectively are below \(1-2\epsilon\).
The box costs modulo \(M,M'\) are then at most \(1-\epsilon\)
and \(1-2\epsilon\), since \(M\subset M'\). In the
\(\omega\)-area two coordinates off \(M\) cost \(2-2\epsilon\)
together, while an \(M\) component pairs only with a coordinate
modulo \(M'\). The same bounds hold with one incoming and one
fresh factor, so the integrated area is strict at height
\(h=2-3\epsilon/2\) by \eqref{eq:areas}.

In the pure unit second derivative on \(Y\) the extra
derivative removes the incoming constant of the linear
term of \eqref{eq:K2}. The fresh cost is below
\(1-2\epsilon\) since the marking kills \(M\) in \(\omega\).
On \(X\) use the raw fresh length. Thus both pure squares
of \(l K_2/r^h\) have a strict weak gain. Lemma~\ref{le:char}
gives high estimates for the first derivatives. On \(X\)
one reads \(\omega(f,aX)\) at cost \(1-\epsilon/2\),
improving \(Y\) by Theorem~\ref{th:return}. On \(Y\)
one reads \(\omega(f,aY)\) at \(1-3\epsilon/2\), improving
\(X\). Take all pairs of basis lifts, including the basis
of \(\ker a\) in each list. This gives
\(\omega(M,B')=\omega(A',M')=0\). Duality proves
\eqref{eq:transport}.
\end{proof}

\begin{cor}\label{co:beta}
With the chain \eqref{eq:chain} one has
\begin{align}
  \beta(E,\ker\pi_1\cap E)&=0,\label{eq:invisible}\\
  \beta(E,V)=\beta(V_1,V_1)=\beta(V_2,V)&=\beta(E,E).
                                                  \label{eq:beta}
\end{align}
\end{cor}
\begin{proof}
For \eqref{eq:beta} the choice \(A'=E,\ B'=V_j\)
gives \(\beta(E,V_j)\subset\beta(E,V_{j+1})\) and thus
\(\beta(E,V)=\beta(E,E)\). For every \(j\ge1\) take \(A'=V_j,\ B'=V\).
Since \(V_j\subset V_1\) this gives
\[
  \beta(V_{j+1},V)+\beta(V_j,V_1)\subset\beta(V_{j+1},V_1).
\]
Thus all the spaces \(\beta(V_j,V_1)\) for \(j\ge1\)
coincide with \(\beta(E,V_1)=\beta(E,E)\).
At \(j=1\) the assertions follow, with reverse containments
by inclusion.

Now \(E\subset V_1\subset V^\rho\) by Lemma~\ref{le:conj}.
Thus for every \(X\) bracket equivariance gives
\[
           \beta(E,\rho_X V)=\rho_2(X)\beta(E,V)
                      =\rho_2(X)\beta(E,E)=0 ,
\]
where \(\rho_2\) is the action on \(W\). For
\(A'=E\cap\ker\pi_1\) the same lemma and \(L(E)=E\)
give \(L(A')\subset E\cap\mathcal R V\).
Apply \eqref{eq:transport} with \(B'=E\). Its right side is
zero by the displayed identity and its left side contains
\(\beta(A',E)\), proving \eqref{eq:invisible}.
\end{proof}
\section{Weights for a triple tensor}\label{sec:flag}
\index{triple bracket}\index{weight!flag}
\notation{ST}{S(T)}{first kernel}
\notation{CT}{C(T)}{common kernel}

A change of scale can destroy a bracket. Here we choose the scales so
that the top part of a triple bracket still detects precisely the
same vectors in its first and last arguments.

Let \(T:U^3\to Z\) be trilinear, skew in its
last two slots, with cyclic sum zero. Put
\[
 S(T)=\ker T(\cdot,U,U),\qquad C(T)=\ker T(U,U,\cdot).
\]
Skewness and the cyclic identity show that \(C(T)\) kills
all three slots. Call \(S(T)\) the first kernel and \(C(T)\)
the common kernel. Write \(\mathcal A(T)\) for the group
of invertible pairs \((g,k)\) on \(U,Z\) with
\(T(gx,gy,gz)=kT(x,y,z)\).

\begin{thm}[Tensor weights]\label{th:flag}
\index{weight!leading tensor}
\notation{Tplus}{T_+}{weight-two part}
There is a splitting \(U=\bigoplus_s U_s\) with rational
weights \(1/2\le s\le1\), \(S(T)\subset U_1\), such that
the following hold.
\begin{enumerate}
\item \(T\) vanishes above weight sum two. Its part \(T_+\)
at sum two has exactly the same first and common kernels.
\item The upper flag \(U_{\ge s}=\bigoplus_{v\ge s} U_v\)
is preserved by \(\mathcal A(T)\) and by the identity component
of \(\mathcal A(T_+)\).
\item \(x\mapsto T_+(x,U_{1/2},U_1)\), interpreted as a
bilinear map in the remaining arguments, is injective on
\(U_{1/2}\).
\end{enumerate}
\end{thm}
\begin{proof}
Write \(S=S(T)\). The zero case is immediate. The real
algebraic group \(\mathcal A(T)\) has finitely many components,
and a maximal compact \(K\) meets them all. See
Cornulier and de la Harpe \cite{CdH}*{Remark 2.E.13 and Theorem 2.E.16}.
Use \(K\)-invariant Euclidean structures and set \(B_0=S^\perp\).
Identify covectors with vectors, so that
\(\Lambda x=T(x,\cdot,\cdot)\) maps \(B_0\) into
\(U\otimes U\otimes Z\).

\lead{Asymmetric weights.}
Fix rational \(0<\theta<1\). For each \(r>1\) solve
\[
 B=r^2\big(I+\Lambda^*(\widehat B^\theta\otimes
              \widehat B^\theta\otimes I_Z)\Lambda\big)^{-1},
                   \qquad \widehat B=B\oplus r^2 I_S .
\]
Brouwer's theorem applies on the compact convex set of
symmetric \(0\le B\le r^2 I\) commuting with \(K\), by
equivariance and continuity. The solution is positive
definite. Take orthonormal eigenvectors \(e_i(r)\) with
eigenvalues \(d_i^2\), using a fixed basis of \(S\) with
\(d_i=r\). We can make these choices with convergent
Laurent series in a fixed root of \(1/r\) at infinity.
Indeed the bounded variables \(1/r,d_i/r,e_i(r)\) satisfy
semialgebraic conditions. Commuting with \(K\) amounts
to finitely many linear equations and positive rational
powers are semialgebraic. Apply analytic curve selection at
a limit point with \(1/r=0\), then take an analytic root
of the positive leading unit and invert the parameter.
See Coste \cite{Coste}*{Theorem 1.15 in the ICTP notes}. In particular
\[
          d_i\sim c_i r^{a_i},\quad c_i>0,\quad
          a_i\in\mathbb Q,\quad a_i\le1,\qquad e_i(r)\to e_i .
\]

\lead{Keeping the rank in the limit.}
In the moving frame the rows for \(i\) in \(B_0\)
\[
 M_i=\left(r^{-1}d_i e_i(r),\
      \big(r^{-1}d_i d_j^\theta d_k^\theta
                     T(e_i(r),e_j(r),e_k(r))\big)_{j,k}\right)
\]
are orthonormal by the matrix equation. Dots denote
derivatives in \(\log r\). The derivatives of bounded entries
are bounded by their expansions, as are \(\dot d_i/d_i\).
Put \(\Omega_{li}=\ang{e_l(r),\dot e_i(r)}\) and
\(D=\max_{i,l}(d_i/d_l)|\Omega_{li}|\). In \(\dot M_i\)
the first frame derivative contributes exactly
\(\sum_l(d_i/d_l)\Omega_{li}M_l\), with no terms from \(S\).
Frame derivatives in the last two positions contribute
\(O(D^\theta)\), since
\[
      (d_j/d_l)^\theta|\Omega_{lj}|
          =\big((d_j/d_l)|\Omega_{lj}|\big)^\theta
                                      |\Omega_{lj}|^{1-\theta}.
\]
Thus \(D\le C(1+D^\theta)\) by orthonormality, so \(D\)
is bounded. Skewness gives
\[
  |\Omega_{li}|\le C r^{-|a_i-a_l|},\qquad
  |\ang{e_l,e_i(r)}|\le C r^{-|a_i-a_l|}.
\]
For the second inequality the transition matrix satisfies
\(O'=O\Omega\), \(O(\infty)=I\). Take \(t=r^{-1/m}\) for a common series
denominator. Write \(O=\sum O_n t^n\) and
\(\Omega=\sum_{n\ge1}\Omega_n t^n\). Then \(O_0=I\) and
\[
                 -\frac n m O_n=\sum_{k=1}^n O_{n-k}\Omega_k .
\]
By induction and the triangle inequality every entry
\((O_n)_{li}\) vanishes for \(n/m<|a_i-a_l|\). This is
the desired estimate.

Consequently replacing the frame in \(M_i\) by the fixed
limit frame preserves upper and positive lower singular
value bounds. The row change and the two changes on the
tensor columns conjugate the orthogonal transition by the
diagonals \(d_i\) or \(d_i^\theta\). Both the matrices
and their inverses are bounded by the preceding estimates.

Each non-zero entry in this fixed frame therefore satisfies
\begin{equation}\label{eq:asym}
             a_i+\theta(a_j+a_k)\le1
                  \qquad\text{if }T(e_i,e_j,e_k)\ne0 .
\end{equation}
For an index of \(B_0\) with \(a_i<1\) some entry attains
equality, since the first summand of the row tends to zero.
All \(a_i>0\). Otherwise take such an equality for \(a_i\le0\).
Interchanging \(j,k\) if necessary, Jacobi gives
\(T(e_j,e_k,e_i)\ne0\). Comparing \eqref{eq:asym} for \(j\)
with equality for \(i\) gives \(a_j\le a_i\). Then
\(1\le(1+\theta)a_i+\theta<1\), impossible.
Now \(a_i=1\) is excluded on \(B_0\) by the non-zero row.
The limiting rank is carried entirely by the equality
entries in \eqref{eq:asym}. Their rows on \(B_0\) are
independent since the scalars \(c_i,c_j^\theta,c_k^\theta\)
give invertible diagonal transformations.

\lead{The flag.}
The sums of moving eigenspaces for different exponents are
separated for large \(r\), so their limits are \(K\)-invariant.
For the identity component consider an infinitesimal stabiliser
\((M,Q)\) and suppose \(M\) lowers some exponent. Choose the
largest drop \(b>0\) and a homogeneous \(x\) of exponent \(a_i\)
with \(Mx\) having non-zero component \(v\) in \(a_i-b\).
It lies in \(B_0\). Choose homogeneous \(y,z\) detecting \(v\)
in an equality entry. For \(x,y,z\) the upper bound in
\eqref{eq:asym} is exceeded by \(b\). In
\[
  T(Mx,y,z)+T(x,My,z)+T(x,y,Mz)=Q T(x,y,z)
\]
the first term is \(T(v,y,z)\ne0\), while all others vanish
because the last two drops are at most \(\theta b<b\).
This contradiction proves invariance of the upper flag.
The argument applies also to any subtensor retaining all
equality entries and satisfying the same inequalities.

\lead{Symmetric limit.}
Let rational \(\theta\uparrow1\). Pass to a subsequence
with the same weak ordering and ties of the exponents,
the same \(S\) indices, the same non-zero vector entries
and the same equality indices in \eqref{eq:asym}. Fix
\emph{one} frame from this subsequence. All inequalities
of the subsequence hold in it, and all the selected
equality rows remain independent. Choose one equality
triple per \(B_0\) row. With the \(S\) exponents fixed at
one, the resulting matrix is \(I+\theta M_0\) for an
integer matrix \(M_0\). It is invertible except at finitely
many parameters. Thus the exponents are bounded rational
functions with rational limits \(a_i^*\). Set \(s_i=(1+a_i^*)/2\).

The weight sum bound follows by taking limits.
To see that the new equalities preserve rank, take the component
of a non-zero vector of \(B_0\) at its smallest \emph{prelimit}
exponent. Choose an equality pair detecting that component.
Larger exponents already have zero entries on the pair
by \eqref{eq:asym}, and all contributions of equal exponent
are retained. Thus \(S(T_+)=S\). A vector in the common
kernel of \(T_+\) lies in \(S\), of weight one. Its only
possible non-zero pair in \(T\) has weights \(1/2,1/2\), so
it is in \(C(T)\) as well. Conversely \(C(T)\subset S\)
is retained in the common kernel. If \(s_i=1/2\), the
comparison \(a_j\le a_i\) for a detecting pair, after
interchange as above, forces \(s_j=1/2,s_k=1\).
This proves assertion 3. The limiting flag is a coarsening
of the prelimit flag. The infinitesimal argument applies
to \(T_+\) with the fixed prelimit parameter since it retains
all its equality entries. This proves assertion 2.
\end{proof}

We may choose bases within the weight-one space adapted
to \(C(T)\subset S(T)\). The tensor descends to \(U/C(T)\),
where it has zero common kernel. One can equivalently do the
construction there and assign weight one to \(C(T)\). In
particular, writing \(R(T)=\ker T(\cdot,U,S(T))\), every
row on \(U/R(T)\) sees only components of weight \(1/2\).
Indeed the other two arguments have weights at least
\(1/2\) and one respectively. For \(s\in S(T)\) the form
\(T(\cdot,\cdot,s)\) is symmetric by Jacobi and vanishes
on \(S(T)\) in either argument.
\section{Geometric detection on a subgroup}\label{sec:geometry}

The preceding comparison sees a second bracket. We next ask what survives
on taking a third one. We state both vanishing assertions together and
build the limiting maps on which their proofs depend. The quantitative
argument is completed in \S\ref{sec:cones}.
The same construction will serve twice. Its first application
controls the graded triple bracket. Once we improve the powers of
the first error, its second application detects a component lost
on passing to the graded algebra.

Write \(T_j\) for the \(j\)-th component of an actual
triple bracket of fixed first lifts in \(N\),
\[
             T_j(x,y,z)=\pr_j[x^\sharp,[y^\sharp,z^\sharp]]
                               \qquad (j=3,4).
\]
Here \(T_3\) is the graded intrinsic triple. The possible
dependence of \(T_4\) on sections matters.

\begin{thm}\label{th:detect}
\index{triple bracket!fourth component}\index{stable subspace}
\notation{Tj}{T_j}{triple component}
For any attained ideal, with \(E\) as in \eqref{eq:chain},
\[
                         T_3(E,E,E)=0 .
\]
If also \(E\subset C_3=C(T_3)\) and \(f\bmod C_3\) has
power infimum at most \(2/3\) on \(D_E\), then
\[
                   T_4(E,V,E)=T_4(V,E,E)=0 .
\]
\end{thm}

The two assertions follow from the same argument. The extra
premises of the second will follow in \S\ref{sec:powers}
using only the first. We separate the path comparison of
this section from the quantitative compactness argument
in \S\ref{sec:cones}. The main qualitative input is the
Carnot affinity result stated there.

\subsection{The tensor on the ordinary first image}

In either assertion it suffices to prove \(T_j(E,E,E)=0\).
For \(j=3\) one has \(T_3(e,x,y)=[e,\beta(x,y)]\)
in the graded algebra. For \(j=4\), under the extra premises,
the graded fourfold bracket vanishes whenever any input
lies in \(C_3\). For the inner three this is immediate.
For the first, commute past the second. The new term is a
bracket of two second-layer elements, one of the form
\([c,x]\), \(c\in C_3\). Skew the two pairs and expand
by Jacobi to see that this vanishes as well. In particular
\([C_3,Z_3]=0\) in the graded algebra. Consequently
\begin{equation}\label{eq:fourpair}
   T_4(e,x,y)=\mu(e,\beta(x,y)),\qquad
       \mu(e,w)=\pr_4[e^\sharp,w^\sharp]
                          \quad(e\in E,\ x,y\in V)
\end{equation}
for a fixed second section. By \eqref{eq:beta} vanishing
on \(E^3\) therefore gives vanishing on \(E,V,E\), and
Jacobi gives it on \(V,E,E\).

Both restrictions to \(E^3\) descend to tensors
\(\mathcal T\) on \(U=\pi_1 E\). Indeed \eqref{eq:invisible}
kills the kernel in the last two slots and Jacobi in the
first. Suppose for a contradiction that the selected tensor
is non-zero. Put \(Z_*=\spanlin\mathcal T(U,U,U)\subset Z_j\).
Identify the ordinary graded source and target by \(\Phi\)
of \S\ref{sec:hull}. Let \(H_U\) be the entire Carnot subgroup
of this graded group generated by \(U\), retaining every
ordinary layer. Write \(W_0\) for its second layer.
The natural graded maps from intrinsic to ordinary layers
intertwine the markings because they do in degree one.
It follows that the ordinary cubic evaluation on the free
algebra of \(U\) factors through \(\mathcal T\) when \(j=3\).
For \(j=4\) the ordinary cubic is zero by the first assertion.

Form a three-step Carnot group \(J\) with layers \(U,B,Z_*\),
where the second is spanned by the pairs
\index{Carnot group!auxiliary extension}
\begin{equation}\label{eq:J}
   [v,w]_J=\big([v,w]_0,\mathcal T(\cdot,v,w)\big)
             \in W_0\oplus\Hom(U,Z_*),\qquad
        [u,(b,l)]_J=l(u).
\end{equation}
The subscript zero denotes the ordinary graded bracket.
The cyclic identity is Jacobi for \(J\). In \(H_U\times J\)
take the subgroup \(\widehat J\) generated by the diagonal
first layer. Its first two layers are \(U,B\), its third
layer is the graph over \(Z_*\) of the ordinary cubic map
just described, and its higher layers are those of \(H_U\).
Thus its triple tensor identifies with \(\mathcal T\).
In the projection
\[
                   \widehat J\longrightarrow H_U
\]
the kernel \(K\) has only degrees two and three, is abelian,
and has no non-zero central element of degree two, by the
evaluation in \eqref{eq:J}.

\subsection{Paths and their endpoints}

We use Carnot distances on graded groups. A Lipschitz
curve is horizontal almost everywhere. Indeed in exponential
coordinates on compact sets it is Euclidean Lipschitz,
and in degree \(i\) its relative increments are
\(O(|\Delta t|^i)\). Conversely a Lipschitz first path
starting at zero has a Lipschitz lift from the identity.
On each interval of a partition lift the chord by a
horizontal segment. The Lipschitz bounds are uniform,
so a subsequence converges as the mesh tends to zero.

The following estimate gives both uniqueness and the
stability needed below. Let \(u,v\) be based \(1\)-Lipschitz
curves on \([0,1]\) whose first paths differ by at most
\(\epsilon\). For \(t-s=h>0\) put \(a=u(s)^{-1}u(t)\),
\(b=v(s)^{-1}v(t)\). The first coordinate of \(ab^{-1}\)
is at most \(2\epsilon\) in norm, the higher ones
\(O(h^2)\) since its distance to the identity is at most
\(2h\). Inserting this factor between \(u(s)\) and
\(v(s)^{-1}\) changes the logarithm by \(O(\epsilon+h^2)\)
by smoothness on compact sets. Summing on \(m\) equal
intervals and multiplying on the right by \(v(1)\) gives
\[
        \norm{\log u(1)-\log v(1)}
                      \le C(m\epsilon+1/m).
\]
This gives uniqueness at \(\epsilon=0\) and a bound
\(O(\sqrt\epsilon)\) otherwise. Dilation handles any common
Lipschitz bound.

Use the free Carnot group \(F\) on a basis of \(U\), with
step at least \(\max(4,\cl\g)\). Choose a linear lift
\(u\mapsto Y_u\) to \(\dd_E\) such that \(\pi_1 aY_u=u\).
Write \(\lambda:F\to D_E\) for the resulting homomorphism
and \(\lambda_0:F\to H_U\) for the ordinary graded one.
Let \(P_U\) be a fixed projection of \(\gr_1\h\) onto \(U\).
With \(p_H\) ordinary abelianisation set
\[
               x_\omega(w)=P_U p_H\coc_\omega(\lambda w).
\]
This uses the original uniformly smooth hull. It is
uniformly Lipschitz on \(F\) for its Carnot distance.
Along any piecewise horizontal word path from the identity,
lift this first path horizontally to \(J\) starting at the
identity and denote the endpoint by \(\widehat x\). Initially
it can depend on the word. Write
\(L=\log\coc^b(\lambda w)\) for the attained logarithm
at its endpoint, in intrinsic coordinates.

\begin{lem}\label{le:path}
\index{path comparison}
There are linear maps \(\ell_1=P_U\pi_1,\ell_2:W\to B\)
and a \(\nu>0\) such that for each word of length at most
\(R\ge2\)
\begin{align}
 (1-P_U)p_H\coc(\lambda w)&=O_p(R^{1-\nu}),\notag\\
       (\log\widehat x)_i-\ell_i L_i
           &=O_p(R^{i-\nu})\qquad(i=1,2),\label{eq:paths}\\
       (\log\widehat x)_3-L_j&=O_p(R^{3-\nu})\quad\text{in }Z_j .
                                                        \notag
\end{align}
Bounds are uniform for every fixed maximum number of pieces,
also after any fixed change of base. The polynomial degree
in \eqref{eq:poly} is independent of the piece count.
\end{lem}
\begin{proof}
On \(\beta(E,E)\) the map \(\ell_2\) is specified by
\eqref{eq:J}. Its first component is ordinary projection.
Its second is evaluation against a lift of the first input
using the graded bracket or \eqref{eq:fourpair}, independent
of lift by descent. Extend linearly to \(W\).

Let \(s\) be the first path of the corrected cocycle
parametrised by free arc length. With a projection \(P_E\)
onto \(E\) and a section \(\sigma:U\to E\) define the path
\[
           s_*=P_Es+\sigma(x_\omega-\pi_1 P_Es).
\]
Since its marking lies in \(E\), \(s\bmod E=O_p(R^{1-\nu})\)
on each prefix by \(L(E)=E\). In this formula \(L(E)\)
denotes the residual map of \eqref{eq:chain}.
Only two stationary gauge endpoints separate \(\pi_1s\)
from the original first path. Thus \(s-s_*=O_p(R^{1-\nu})\)
on each prefix, giving also the first line of \eqref{eq:paths}.
Both velocities have uniformly bounded moments.

The component of degree \(i\) of an endpoint logarithm
is a sum of ordered integrals of at most \(i\) velocities
evaluated by Lie brackets. This follows by truncating the
free tensor signature and taking its logarithm, or by
iterating the triangular logarithmic differential equation.
The length \(i\) term uses only first velocities and graded
brackets. For \(i=1,2\), and for \(i=j=3\), terms of lower
length cost at most \(i-1\). In any length \(k\) term
replacing \(ds\) by \(ds_*\) costs \(k-\nu\) at most.
Telescope in the differentials, integrating the changed one
first between its two neighbours. This leaves two endpoint
differences of cost \(1-\nu\) and \(k-1\) velocities with
bounded moments, so Hölder and integration suffice.
This argument applies to products of ordered integrals
as well. The resulting terms on \(s_*\) have exactly the
bracket images in \eqref{eq:J}. This proves the assertions
through degree three.

For \(j=4\), take \(2/3<\alpha<3/4\). The path
\(p=s\bmod C_3\) has increments \(O_p(l^\alpha)\) on
every subinterval of length \(l\ge1\), by the power premise
and the marking in \(E\). Each ordered integral of \(k\)
copies of \(dp\) has bound \(O_p(l^{k\alpha})\) for \(k\le4\).
Bisect the interval. Its defect of addition is a sum of
products of two lower integrals and hence has that bound
by induction. The geometric ratio \(2^{1-k\alpha}<1\)
for \(k\ge2\) gives the assertion using the velocity
bounds on unit intervals. In particular only fixed products
of moments enter, regardless of the depth of bisection.

In \(L_4\) the four-velocity term uses only \(dp\) by the
fourfold vanishing proved above. It costs \(4\alpha<3\).
A length-three term with one second and two first velocities
also uses only \(dp\) in the two first slots, since every
second symbol lies in \(\beta(V,V)\). Integrating on either
side of the second velocity, or using the second ordered
integral when both first velocities are on the same side,
gives cost \(1+2\alpha<3\). Terms of length at most two
cost at most two. The surviving length-three term uses
\(ds\) and actual \(T_4\). Replacing its path by \(s_*\)
as above gives precisely the third coordinate of the
horizontal lift. Decreasing \(\nu\) proves \eqref{eq:paths}
also in this case.
\end{proof}

\begin{lem}[Cubic relations]\label{le:cubicrel}
For homogeneous \(Y\) of ordinary degree three in the free
algebra with \(\mathcal T(Y)=0\), interpreted linearly
on Lie words, one has
\[
             \lambda_*Y\in\gamma_{j+1}\dd .
\]
Consequently at the endpoint \(\exp(l^3Y)\) the attained
components \(L_i\), \(i=1,2,j\), have bounds
\(O_p(l^{3i/(j+1)})\) for \(l\ge1\), uniformly for bounded \(Y\).
\end{lem}
\begin{proof}
For \(j=3\) this follows directly from \eqref{eq:grinner}.
For \(j=4\) we already have \(\lambda_*Y\in\gamma_4\dd\)
for every \(Y\) of degree three by the first assertion
of Theorem~\ref{th:detect}. Represent \(\exp(l^3Y)\) by
an exactly dilated free word. At radius \(l\), the corrected
first path differs from its marking by \(o(l)\) in every
finite moment on prefixes by Lemma~\ref{le:scaling}.
The same is true of the original projected first path.
After division by \(l\) the latter paths are uniformly
Lipschitz on a fixed interval, so a finite mesh gives
convergence in every finite moment of the uniform norm.
Their horizontal lifts therefore converge to the lift of
the marking path, whose cubic endpoint is \(\mathcal T(Y)\).
By \eqref{eq:paths} this gives
\[
                    l^{-3}L_4\longrightarrow\mathcal T(Y).
\]
At radius \(l^{3/4}\) the same endpoint has bounded
rescaled intrinsic logarithm, whose only possible non-zero
limit lies in the fourth layer. Lemma~\ref{le:scaling}
now identifies the same limit as the image of
\(\lambda_*Y\bmod\gamma_5\dd\) under \eqref{eq:grinner}.
This uses the entire fourth output in \eqref{eq:paths}.
Injectivity proves the assertion. Finally the intrinsic
length is \(O(l^{3/(j+1)})\) in \(D\). Use the raw
growth bounds of Lemma~\ref{le:scaling}.
\end{proof}

\subsection{Uniform tests at moving bases}

Use Theorem~\ref{th:flag} on \(\mathcal T\) on \(U\).
Let \(\Delta_{r,t}\) be the free automorphism multiplying
generators of weight \(s\) by
\[
       d_s=r t^{s-1/2},\qquad
       H_0\le r\le H_0^2,\quad 1\le t\le r^\kappa .
\]
Here \(H_0\) is a large number. Reduce \(\nu\) to at most
\(1/5\) and fix \(0<\kappa<\nu/20\).
A word of size at most \(n\) has at most \(n\) straight
horizontal pieces with input vectors of norm at most \(n\).
Write \(X_m(b,w,r,t)\) for the \(m\)-th logarithmic
coordinate of the lift of the original first path at
base \(\omega b\) on \(\Delta_{r,t}w\). That base means
rebasing the original map by \(b\in D_E\).

\begin{lem}\label{le:nets}
There exist \(\eta_0>0\), \(n(H_0)\to\infty\), and sets
\(\Omega_{H_0}\) of measure at least
\(1-\exp(-H_0^{\eta_0})\) such that at every \(\omega\)
in them, all \(|b|_{D_E}\le H_0^4\), the indicated scales
and all words of size at most \(n(H_0)\) satisfy
\begin{align}
  |(1-P_U)p_H\coc_{\omega b}(\lambda\Delta_{r,t}w)|
                                      &\le r^{1-\nu/2},\notag\\
  |X_m(b,w,r,t)-X_m(b,w',r,t)|
                                      &\le r^{m-\nu/2},
                                      && w=w'\text{ in } F,
                                                    \label{eq:nets}\\
  |X_m(b,w,r,t)| &\le r^{m-\nu/2},
                                      && w\text{ a cubic relation}.
                                      \notag
\end{align}
The last two lines use \(m=1,2,3\). A cubic relation has
endpoint \(\exp Y\) as in Lemma~\ref{le:cubicrel}. When
\(t>1\) require all summands of \(Y\) to have equal weight
sum. At \(t=1\) there is no such condition.
\end{lem}
\begin{proof}
First fix \(n\) and all the parameters. The path length
is at most \(C_n r\sqrt t\). For equal free endpoints
the attained endpoint terms in \eqref{eq:paths} cancel
exactly. For a cubic relation of weight sum \(v\) take
\(l=r t^{(v-3/2)/3}\le r\sqrt t\) in
Lemma~\ref{le:cubicrel}, and \(l=r\) at \(t=1\).
Thus the moment bound for each left side, with \(m=1\)
in the first line, is
\[
             C_n(1+p)^d r^{m-3\nu/4}.
\]
Indeed the largest exponent ratio from the relator
bound is \(4/5\) in the third output. The constant \(d\ge1\)
is independent of the piece count.

The original first maps \(P=p_H\coc_\omega\) are
uniformly Lipschitz on \(G\). Rebasing replaces \(P(x)\)
by \(P(bx)-P(b)\). Its Lipschitz constant in \(b\)
is bounded by
\[
           C\big(1+\|\Ad_{x^{-1}}\|\big),
\]
since right translation by \(x\) has differential
\(\Ad_{x^{-1}}\) in left frames. This bound is polynomial
in the coordinates of \(x\). Parametrise bases in
exponential coordinates and words by their
segment vectors with possible zero segments. All parameters
range over boxes of polynomial size in \(H_0\) for fixed
\(n\). By BCH the maps to source paths have polynomially
bounded Lipschitz constants in these parameters, also for
the left invariant Riemannian metric. Give the segments
equal time on \([0,1]\). The first paths and their lifts
then have a common Lipschitz bound polynomial in \(H_0\).
Dilate to make this bound one, apply the square-root
estimate above and dilate back. The endpoint logarithms
are thus Hölder of exponent \(1/2\) in the parameters
with polynomially bounded constant.

It follows that nets of polynomial cardinality suffice for
the normalised left sides with a uniform error at most \(1/4\).
Take centres inside the sets of endpoint pairs or relations,
separating \(t=1\) and the finitely many weight sums when
necessary. With \(p=H_0^{\nu/(16d)}\) the normalised
moment bound is at most \(C'_n H_0^{-3\nu/16}\).
Markov's inequality and the union bound give the assertion
with \(\eta_0=\nu/(32d)\) above a threshold depending
on \(n\). Increase these thresholds to infinity to obtain
\(n(H_0)\). The gauge was used only in the individual
moment comparisons.
\end{proof}

\subsection{The ordinary cone and its lift}

We use Pansu's differentiation theorem \cite{Pansu}*{Theorem 2}
for Lipschitz maps of Carnot groups.
For clarity, the relevant assertion follows by taking
common Lebesgue points of the bounded horizontal derivatives
of the first coordinate in a basis. These weak derivatives
exist by integration along lines. On rescaling about such
a point the derivatives converge locally in \(L^1\) to their
constants by differentiation on homogeneous balls.
The based maps are locally precompact by the Lipschitz
bound. Every limit has the indicated linear first coordinate,
since the generators span by brackets. By uniqueness of
horizontal lifts the limit is a homomorphism, obtained
by applying this same linear block on every generator
segment. It is graded and independent of the subsequence.
For bilipschitz self-maps this differential is a graded
automorphism wherever it exists.

\begin{lem}\label{le:liftcone}
\index{asymptotic cone}\index{Pansu differential}
Take \(H_0\to\infty\), \(\omega\in\Omega_{H_0}\),
\(|b|_{D_E}\le H_0^4\), \(H_0\le r\le H_0^2\).
Every subsequential ordinary limit of
\[
        r^{-1}x_{\omega b}(\delta_r w),\qquad w\in F ,
\]
is the first coordinate of a based global bilipschitz
map of \(\widehat J\), pulled back by the canonical free
projection. The constants are uniform.
\end{lem}
\begin{proof}
After selection the original rebased maps converge in
ordinary scaled coordinates to a global bilipschitz map
of the ambient graded group. This follows by the same
compactness and scaled ball argument as in
\S\ref{sec:hull}, using the uniform quasi-isometry
constants and the graded identification there. The arguments
\(\lambda\delta_r w\) converge in those coordinates to
\(\lambda_0w\). The first line of \eqref{eq:nets} puts
the first coordinate of the restriction to \(H_U\) in
\(U\). Thus the restriction lies in \(H_U\) by horizontal
lifting, and is bilipschitz for its intrinsic Carnot
metric by homogeneity and compactness. Its image is closed
and open by completeness and invariance of domain. Denote
this bijection by \(\phi\).

On each fixed horizontal word path lift the limiting first
coordinate to \(J\). The ordinary rescaled lifts converge
to it by the square-root estimate, since the first paths
converge uniformly with a common Lipschitz bound.
The second line of \eqref{eq:nets}
gives independence of the path at equal free endpoints.
Together with \(\phi\lambda_0\) the lift gives a map
\(\Xi:F\to\widehat J\), since both components are horizontal
with identical first increments. Appending paths gives
the intrinsic Lipschitz bound by length. For
\(h\in\ker\lambda_0\), paths beginning at \(h\) and at
the identity have identical first increments after left
translation. Consequently
\begin{equation}\label{eq:fiber}
                         \Xi(hx)=\Xi(h)\Xi(x).
\end{equation}

On \(\ker\lambda_0\) the map is therefore a homomorphism
into \(K\). It respects degrees by the Lipschitz bound
on each one-parameter subgroup at both zero and infinity.
Indeed an output of degree \(l\) on an input \(\exp(tY)\)
of degree \(m\) is linear in \(t\) and \(O(|t|^{l/m})\).
Let \(I\) be the kernel of \(F\to\widehat J\). Thus
\(\Xi\) kills its layers above three. It kills the third
by the last line of \eqref{eq:nets} at \(t=1\), where
there is no restriction on weight sums. For \(h\in I\)
we therefore have \(\Xi(xhx^{-1})=\Xi(h)\), since the
commutator belongs to \(I\) in degrees at least three.
By \eqref{eq:fiber},
\[
         \Xi(x)^{-1}\Xi(xh)=\Xi(x)^{-1}\Xi(h)\Xi(x).
\]
For fixed \(h\) the left side is bounded by the Lipschitz
estimate. On the right \(\log\Xi(h)\) has only degree two,
so the third component is its bracket with the first
coordinate of \(\Xi(x)\). This coordinate ranges over
\(U\) since \(\phi\) is onto. The bracket is therefore
bounded on all of \(U\), hence zero by linearity.
As \(K\) has no central direction of degree two,
\(\Xi(h)=1\). By \eqref{eq:fiber} the map descends to
\(\widehat J\) with the same Lipschitz bound in quotient
distance.

The resulting map covers \(\phi\) and acts on \(K\) by
a graded homomorphism as in \eqref{eq:fiber}. For a
horizontal target path from the identity project it
to \(H_U\), apply \(\phi^{-1}\), and lift horizontally
from the identity to \(\widehat J\). Its image under
\(\Xi\) is the original path by uniqueness, since the
projection is an isomorphism on the first layer.
This proves surjectivity. Since \(\phi\) is bijective,
\(\Xi(K)=K\). A surjective endomorphism of this finite
dimensional vector group is invertible. Equation
\eqref{eq:fiber} gives injectivity on every fibre, hence
globally. Starting at any point, the same construction
lifts a target path under \(\Xi^{-1}\). Its length is
bounded by a fixed multiple of the original length,
since the first path comes from \(\phi^{-1}\). Taking
infima gives the uniform bound for the inverse.
\end{proof}
\section{A power gain from the cone}\label{sec:cones}

A qualitative statement about a limiting map is useful here only if it
yields a fixed improvement in a power. Indeed a sublinear
error such as \(r/\log r\) disappears in a cone and still has
power infimum one. We first specify what the map must
preserve. We then compare boxes with different side lengths, so that
failure of an improvement would produce a limiting map violating that
prescription.

\subsection{The qualitative statement}

Here is the input from the companion manuscript
on Carnot groups. It concerns ordinary Carnot groups
of arbitrary finite step, with their intrinsic horizontal
distances. We record precisely the two consequences needed from
\emph{Global bilipschitz rigidity of Carnot groups}, Theorems A and B.
In the notation of that paper \(E=B\) and \(D_E=D_B^0\).
The full invariance here implies invariance under the differential.

\begin{inputth}[Affinity and translation comparison]\label{in:affinity}
\index{Carnot group!affinity}\index{translation comparison}
Let \(L\) be a Carnot group with horizontal layer \(U\)
and third tensor \(\mathcal T\ne0\). Put \(S=S(\mathcal T)\)
and \(C=C(\mathcal T)\).
\begin{enumerate}
\item If \(S=0\), every global bilipschitz self-map is
a left translation followed by a graded automorphism.
\item Suppose \(C=0\). Let \(B\subset U\) be invariant
under the graded automorphisms and set
\(D_B^0=\ker\mathcal T(\cdot,B,B)|_B\).
Suppose either \(\mathcal T(B,B,B)=0\), or
\(\mathcal T(B,U,D_B^0)=0\) and every global bilipschitz
self-map of the group generated by \(B\) has affine first
coordinate modulo \(D_B^0\).
For a based global bilipschitz self-map \(F_0\) of \(L\),
first projection \(p\) and a horizontal Pansu block \(A\)
of that map one has
\[
           p F_0-Ap\in K(B):=\ker\mathcal T(\cdot,U,B).
\]
\end{enumerate}
\end{inputth}

We spell out the remaining argument for arbitrary \(S,C\).
An invariant horizontal subspace \(B\) determines preserved
cosets of its generated subgroup by integrating on almost
every generator line and using continuity. Both the map
and its inverse have this property. They preserve cosets
of the normal closure as well. Indeed each real Lipschitz
function of the quotient map composed with \(F_0\) is
constant on the original cosets. Smooth any such scalar
function by small left translations, preserving constancy
on the cosets and the global Lipschitz bound. For the smooth
function \(h\), if \(D_X h=0\) then for every horizontal
\(Y\)
\[
        D_Y h(g\exp(tX))=D_{\Ad_{\exp(tX)}Y}h(g).
\]
Indeed move \(\exp(tX)\) to the right of the differentiating
segment. The left side is bounded and the right side is a
polynomial in \(t\). Hence \(D_{[X,Y]}h=0\).
Iterating gives invariance under the generated ideal.
Pass to the limit and apply this to distances from points
of the quotient.
The induced map of the normal quotient is bilipschitz by
the quotient distance.

\begin{lem}\label{le:qual}
Use the flag for \(\mathcal T\) on \(U\).
Let \(F_0\) be a based global bilipschitz self-map of \(L\)
and \(A\) one of its first Pansu blocks. Then
\[
         p F_0-Ap\in U_1,\qquad
          (p F_0-Ap)\bmod C
            \text{ factors through } L/I_{>1/2},
\]
where \(I_{>1/2}\) is the connected normal subgroup generated
by all weights above \(1/2\).
\end{lem}
\begin{proof}
First quotient by the ideal \(C+[U,C]\) generated by \(C\).
Indeed \([U,[U,C]]=0\) so this is the full ideal. It
preserves the third layer, and the differential of the
induced map at the projected base is the induced block,
as follows by taking homogeneous lifts of bounded size
before rescaling. The flag descends with \(C\) in weight
one. It therefore suffices to treat \(C=0\).
Take the least subspace \(P_0\) invariant under all graded
automorphisms containing the values of \(pF_0-Ap\).
Put \(D=D_{P_0}^0\). Since \(\mathcal T(D,D,D)=0\),
Input~\ref{in:affinity}(2) puts the displacement in \(K(D)\).
This is invariant since \(D\) is, so \(P_0\subset K(D)\),
or \(\mathcal T(P_0,U,D)=0\).

If \(D=P_0\) the internal triple vanishes. Otherwise
\[
           \big\langle P_0\big\rangle_{\rm Lie}/
                   (D+[P_0,D])
\]
retains the internal third layer and has zero first kernel
by the definition of \(D\). The denominator is exactly the
ideal generated by \(D\), by the vanishing just proved.
Every bilipschitz self-map of the group generated by \(P_0\)
descends to this quotient since \(D\) is intrinsic to its
third tensor. Input~\ref{in:affinity}(1) gives the leaf
property. Thus in either case part 2 applied to \(P_0\)
puts the displacement in \(K(P_0)\), and minimality gives
\[
                           \mathcal T(P_0,U,P_0)=0 .
\]

Normalise at the chosen Pansu point by translations and
postcomposition with the inverse graded differential.
The flag and the spaces just used are invariant. We now
have identity differential there, at the origin. Write
\(u,v,z\) for the first three components of
\(\log(g^{-1}F_0(g))\), reading \(v\) modulo the subspace
of the second layer commuting with \(U\). In these coordinates
\begin{equation}\label{eq:linearcone}
   D_i v=-[i,u],\qquad D_i z=-[i,v],\qquad
   D_iD_j z=\mathcal T(j,i,u),\qquad
   D_{[i,j]}z=\mathcal T(u,i,j)
\end{equation}
on horizontal generators. Indeed \(u,D_i u\in P_0\)
and \([P_0,P_0]\) commutes with \(U\) by Jacobi.
The second equation for the logarithmic displacement
in degree two thus reduces to the first formula and
places \(v\) in \([U,P_0]\) modulo the discarded space.
In degree three the additional terms contain either
two \(P_0\) slots or \([v,D_i u]\), all zero. These
computations follow by differentiating
\(F_0(g)=g\exp(u+v+z)\) through degree three on horizontal
lines. Commuting the two derivatives gives the last identity.
They hold distributionally on the entire group.

We first show that if \(D_i^m z=0\) for any horizontal
\(i\) and some \(m\), all three functions are invariant
under the normal closure of that line. By commuting high
powers of \(D_i\) past two other derivatives, higher powers
kill all \(D_j D_k z\), hence \(u\) by \(C=0\).
On \(i\)-lines \(u\) is polynomial, first on almost every
line, then on every line by continuity and interpolation.
Global Lipschitz bounds make it affine on each. Slopes at
different bases agree since the distance between the two
corresponding points grows sublinearly, by conjugation as
in Lemma~\ref{le:scaling}. The slope at the origin is zero.
Thus \(u\) is invariant under the normal closure by the
argument preceding the lemma.

For \(h\) in this normal subgroup, \eqref{eq:linearcone}
makes \(v(hg)-v(g)\) constant in \(g\). This is a continuous
homomorphism in \(h\) with differential \(l\), so
\(D_i v(g)=l(\Ad_g i)\).
At \(g=\delta_r g_0\) this is polynomial in \(r\),
\(O(r)\) at infinity and \(o(r)\) at zero by
\eqref{eq:linearcone} and normalisation. Hence it vanishes.
The conjugates span the generated ideal, proving invariance
of \(v\). The identical argument for \(z\) uses \(O(r^2)\)
and \(o(r^2)\) for \(v\) by homogeneity and the differential
at the origin.

Suppose the smallest weight \(s\) occurring in \(u\) is
below one. Put \(b=(2-s)/2>1/2\). For any letter \(i\)
of weight above \(b\), \eqref{eq:linearcone} gives
\(D_i^2 z=0\) by the weight bound. The preceding observation
applies. Now \(u_s\) is determined linearly by
\[
           \mathcal T(u,i,j)=D_{[i,j]}z,\qquad
                                 s_i+s_j=2-s ,
\]
using the leading first kernel of Theorem~\ref{th:flag}.
Higher components of \(u\) cannot contribute. All pairs
involving a letter of weight above \(b\) give zero by
normal invariance. Thus the remaining pairs have both
letters of weight \(b\). On that block we have
\[
          D_iD_j z=\sum_{k,l\in\mathcal B_b}
                        C_{ij}^{kl}D_{[k,l]}z
\]
for fixed linear maps and a basis \(\mathcal B_b\) of
\(U_b\), again by \eqref{eq:linearcone} and the weight
bound. Lemma~\ref{le:char} on these letters makes high
pure powers kill \(z\) since all second derivatives have
zero symbol on the right. The observation gives normal
invariance for this block too. Thus every reading of
\(u_s\) vanishes, a contradiction, also if the block
was empty.

We have proved \(u\in U_1\). For each weight above
\(1/2\), the corresponding pure second derivatives of
\(z\) now vanish directly. This proves the claimed
factorisation. Undoing normalisation
preserves both conclusions since the map was based.
\end{proof}

\subsection{Approximation on boxes with different side lengths}

Resume the notation of \S\ref{sec:geometry} under
\(\mathcal T\ne0\). Fix a compact product box \(Q\)
about the identity in free exponential coordinates
homogeneous in the individual generators. It is stable
under diagonal contractions. Put \(\bar U=U/C\).
For a base in Lemma~\ref{le:nets} let \(N_{\omega,b}(r,t)\)
be the best uniform error on \(Q\) in approximating
\[
       X_{\omega,b,r,t}(w)
        =\left(\frac{(x_{\omega b}(\Delta_{r,t}w))_s}
                           {d_s}\right)_s \bmod C
\]
by \(A p_F(w)\), where \(p_F\) is free abelianisation and
\(A:U\to\bar U\) is any block diagonal linear map for
the weights. The weight-one block is initially unrestricted
on inputs in \(C\). Minima exist by finite dimension and
testing on generator segments.

Let \(d\) be the smallest positive weight gap capped at
\(1/2\), with \(d=1/2\) if there is only one weight.
Fix \(0<\sigma<\min(d,1/6)\).

\begin{prop}\label{pr:boxes}
\index{box comparison}\index{weight!flag}
For all sufficiently large \(H_0\), \(\omega\in\Omega_{H_0}\)
and dyadic \(t\ge1\),
\begin{equation}\label{eq:boxes}
 \left.
 \begin{gathered}
   H_0 t^{1/\kappa}\le r\le H_0^2 t^{-4}\\
                |b|_{D_E}\le H_0^4/t
 \end{gathered}
 \right\}\qquad\Longrightarrow\qquad
                   N_{\omega,b}(r,t)\le C_0 t^{-\sigma}.
\end{equation}
\end{prop}
\begin{proof}
We argue by contradiction. A first failure of the estimate gives
a small error which is large compared with \(t^{-\sigma}\).
Dividing by its size gives a limiting variation. We shall see that
this variation is itself a block diagonal linear map. It can therefore
be absorbed into the approximating map, contrary to minimality of
the error. The delicate point is to exclude entries which lower the
weight. It is here that the cubic relations are needed.

\lead{Choice of scales.}
Let \(M_B(t)\) be the supremum of the errors over the range
in \eqref{eq:boxes} for \(H_0\ge B\), including the good
sets and bases. The raw Lipschitz bound gives \(C\sqrt t\).
For each fixed \(t\)
\begin{equation}\label{eq:fixedt}
                \limsup_{B\to\infty}M_B(t)\le C t^{-d}
\end{equation}
with \(C\) independent of \(t\).
Indeed pass to an ordinary limit at radius \(r\) on the
compact set \(\Delta_{1,t}Q\). Apply Lemmas~\ref{le:liftcone}
and \ref{le:qual} on \(\widehat J\). Its Pansu blocks preserve
the upper flag by Theorem~\ref{th:flag}. Each off-diagonal
entry thus costs at most \(Ct^{-d}\) after rescaling.
The nonlinear first displacement modulo \(C\) lives at
weight one and factors through the quotient retaining
only half-weight generators. On that quotient the argument
has bounded size independent of \(t\). Hence its normalised
cost is \(Ct^{-1/2}\). This proves \eqref{eq:fixedt}.

For \(t\ge2\) one has \(M_B(t)\le2M_B(t/2)\) by using
\((2r,t/2)\) and contracting the generator variables
diagonally. Both restrictions on \(r\) and that on the
base allow this change. If \eqref{eq:boxes} fails,
\(t^\sigma M_B(t)\) is unbounded for every \(B\). For each
large \(i\) take \(B_i\to\infty\) so large that no dyadic
\(t\le i^{2/\sigma}\) has \(t^\sigma M_{B_i}(t)>i\),
by \eqref{eq:fixedt}. Take the first crossing \(t_i\)
and select admissible \(H_i\ge B_i,\omega_i,b_i,r_i\)
with error at least half the supremum. Thus
\begin{equation}\label{eq:records}
 \begin{split}
 \epsilon_i=M_{B_i}(t_i)\to0,\qquad
 &t_i^\sigma\epsilon_i\to\infty,\qquad
     N_{\omega_i,b_i}(r_i,t_i)\ge\epsilon_i/2,\\
 M_{B_i}(t_i2^{-j})&\le\epsilon_i2^{j\sigma}
                       \quad(0\le j\le\log_2 t_i).
 \end{split}
\end{equation}
Indeed \(\epsilon_i\le 2^{1+\sigma}i/t_i^\sigma\).

Let \(A_i\) be the minimising blocks and \(X_i\) the
normalised first maps. The blocks are bounded by testing
on generator lines of matching weight. After selection
they converge to a map \(A_0\) inducing an invertible block
diagonal operator on \(\bar U\) and killing \(C\). To see
this separately for each \(s\), use an ordinary cone limit
at the corresponding length \(r_i t_i^{s-1/2}\), between
\(H_i\) and \(H_i^2\). On a line in \(U_s\) its output
at \(s\) agrees modulo \(C\) with the corresponding Pansu
block by Lemma~\ref{le:qual}. This holds also for \(s=1\)
since those inputs disappear in the quotient by \(I_{>1/2}\).
The diagonal blocks are invertible modulo \(C\) by flag
invariance. Different weights may use different ordinary
limits.

\lead{Small segments.}
Put \(u_i=(X_i-A_i p_F)/\epsilon_i\).
We prove local bounds and equicontinuity along horizontal
generator segments, with a fixed Hölder exponent greater
than \(1/2\). For \(h=2^{-j/\kappa}\) compare with
\((r_i h,t_i h^\kappa)\). The relative side in weight \(s\)
is \(h^{b_s}\), \(b_s=1+\kappa(s-1/2)\). The lower
radius restriction is multiplied by \(h\) and the upper
one expands. For \(j\ge1\) every change of base by a point
in a fixed compact set of normalised variables is allowed,
since it costs \(O_Q(r_i\sqrt{t_i})=o(H_i^4/t_i)\) and
the base allowance at least doubles. Here the subscript
on \(O_Q\) can be replaced by any fixed compact set.
At \(j=0\) use \((2r_i,t_i/2)\) at shifted centres and
restrict to the original box. The error there is still
\(O(\epsilon_i)\).

At such a centre, on the box with relative sides \(h^{b_s}\)
the normalised first \emph{increments} in output \(k\)
are approximated by a block diagonal map with error
\(O(\epsilon_i h^{b_k-\kappa\sigma})\) by \eqref{eq:records}.
This uses exact rebasing of the original first coordinates.
The blocks at initial size differ from \(A_i\) by
\(O_Q(\epsilon_i)\). Indeed two sufficiently close boxes
contain common translated generator segments of fixed
positive length in every direction. Compare differences
there, then chain finitely many overlaps on a compact set
using bounded word paths. At the same centre, comparison
of consecutive scales on the smaller generator segments
costs \(O_Q(\epsilon_i h^{-\kappa\sigma})\) in the blocks,
since their side ratios are fixed. Summation gives the same
bound for comparison to \(A_i\). It follows that \(u_i\)
changes in output \(k\) by \(O_Q(h^{b_k-\kappa\sigma})\)
on input \(s\) of relative length at most a fixed multiple
of \(h^{b_s}\) within that box.

Below the last size \(h=t_i^{-1/\kappa}\) the raw Lipschitz
bound for this component is \(O(t_i^{s-k}/\epsilon_i)\),
including subtraction of the diagonal map. It matches the
preceding bound at the cutoff since
\(t_i^{s-k}h^{b_s}=h^{b_k}\) and \(1/\epsilon_i\le t_i^\sigma\).
Thus any fixed exponent
\[
            \tfrac12<\gamma<
                    \frac{1-\kappa\sigma}{1+\kappa/2}
\]
works. Bounded generator paths and their ordinary dilates
give local bounds and equicontinuity for the Carnot distance,
hence on all straight horizontal segments. Pass to a local
uniform limit \(u\).

\lead{Large radii.}
Use \((2^{4j}r_i,2^{-j}t_i)\) at the initial base. These
parameters obey both radius restrictions. Their relative
sides grow by factors between \(2^{7j/2}\) and \(2^{4j}\).
For fixed ordinary free radius \(R\ge1\) take the least
\(j\ge0\) with \(2^{7j/2}\ge C R\) for the box comparison
constant. This choice is available for large \(i\).
The error, divided by \(\epsilon_i\), is \(O(2^{(4+\sigma)j})\)
on this larger box. Comparing the blocks on consecutive
boxes with bounded side ratios costs \(O(2^{j\sigma})\)
after division and summation, so their linear contribution
on radius \(R\) is \(O(R2^{j\sigma})\). Therefore
\begin{equation}\label{eq:subquad}
        |u(w)|\le C(1+|w|)^{(4+\sigma)/(7/2)},\qquad
                             (4+\sigma)/(7/2)<2.
\end{equation}

\lead{Linearisation.}
For \(t\ge1\) use the Lie algebra with vector space
\(\bar U\oplus\Hom(U/S,Z_*)\oplus Z_*\) and brackets
\[
 \begin{split}
      [x,y]_t(z)&=\mathcal T_t(z,x,y),\qquad [z,B]_t=B(z\bmod S),\\
      \mathcal T_t(z_l,x_s,y_k)&=
                  t^{l+s+k-2}\mathcal T(z_l,x_s,y_k).
 \end{split}
\]
Jacobi holds because the scaling is cyclic. The laws
converge to the corresponding law for \(\mathcal T_+\).
No preservation of the rank of the second image is needed.
The maps on logarithmic coordinates of \(J\)
\begin{equation}\label{eq:normal}
        x_s\mapsto x_s/d_s\bmod C,\qquad
        (b,L)\mapsto \big(L|_{U_l}/(r^2t^{1-l})\big)_l,\qquad
        z\mapsto z/(r^3 t^{1/2})
\end{equation}
are homomorphisms to these groups by \eqref{eq:J}. In
particular they take horizontal lifts to horizontal lifts.

On each word path in \(F\) let \(F_i\) be the lift of
\(X_i\) to this varying law, and \(J_i\) the free homomorphism
with generator images \(A_i\). Write
\[
              F_i=J_i\exp_{t_i}(\epsilon_i(u_i+v_i+z_i)).
\]
By \eqref{eq:nets} and \eqref{eq:normal}, at equal free
endpoints the logarithms of \(F_i\) differ by
\(O(r_i^{-\nu/2})\). The same bound relative to the
identity holds on a cubic relation of one weight sum.
These estimates survive division as errors tending to zero,
since \(t_i^\sigma\le r_i^{\kappa\sigma}\) and
\(\kappa\sigma<\nu/2\).

Here are details justifying the limit of the relative
coordinates. Along a segment of direction \(X\) their
equations, with all brackets at \(t_i\), are
\begin{align*}
   dv_i&=-[A_iX,u_i]\,dl+\tfrac{\epsilon_i}{2}[u_i,du_i],\\
   dz_i&=-[A_iX,v_i]\,dl+\tfrac{\epsilon_i}{2}[v_i,du_i]
              +\tfrac{\epsilon_i^2}{12}[u_i,[u_i,du_i]].
\end{align*}
Here \(l\) is the segment parameter. They follow by
differentiating the relative product through degree
three, both paths having zero higher velocities.
The integrals of Hölder paths have the needed uniform
bounds directly by bisection. For an integral \(\int a\,db\)
the defect after subtracting the left endpoint times the
increment on each interval is bounded by the sum of
products of two increments over the successive bisections.
The geometric ratio is \(2^{1-2\gamma}<1\). This gives
uniform convergence under uniform convergence of the
paths with common Hölder bounds, and a Hölder bound for
the integral. Use the first equation and then the second
on bounded word paths. Thus the relative coordinates are
bounded on them and converge with the terms containing
\(\epsilon_i\) dropping out. By the equal-endpoint bound,
also valid on relative products since \(J_i\) is bounded
on compact sets, the limits depend only on the free point.
Short connecting word paths show continuity. Appending
segments proves
\begin{equation}\label{eq:limitD}
        D_X v=-[A_0X,u]_+,\qquad D_X z=-[A_0X,v]_+,\qquad
                     D_k u_1=0\quad(k\in U_{1/2}).
\end{equation}
In the last equation \(u_1\) denotes the weight-one output
of \(u\). Its derivative on a half-weight letter tends
to zero by the raw Lipschitz bound \(Ct_i^{-1/2}/\epsilon_i\).

\lead{The limiting linear map.}
Give \(u,v,z\) formal degrees \(2,1,0\) and letters degree
one. At any non-zero complex character, commuting the first
two equations in \eqref{eq:limitD} yields
\(\mathcal T_+(u,A_0X,A_0Y)=0\), hence \(u\in S/C\).
If any half-weight frequency is non-zero the last equation
kills \(u\). Otherwise the first gives \([A_0k,u]_+=0\)
for all half-weight inputs. Since a non-zero pair measuring
a last slot in \(S\) must have both weights \(1/2\),
this again kills \(u\) by the common kernel property.
Then \(v=z=0\) at the character. Lemma~\ref{le:char} in
its exact form shows that all sufficiently long words
annihilate the solution. Its components are polynomials
in exponential coordinates. Indeed smooth by small left
translations, expand along products of exponentials of
a homogeneous basis and use that bracket derivatives are
sums of words. The Taylor expansions terminate in fixed
degree. The resulting polynomials have a common degree
bound in exponential coordinates by BCH and the space
is closed under distributional limits. By \eqref{eq:subquad}
and basing, \(u=D p_F\) for a linear map \(D:U\to\bar U\).
Any weight-increasing entry of \(D\) is zero by the raw
bound \(Ct_i^{-d}/\epsilon_i\) on the corresponding lines.

\lead{Testing the cubic relations.}
View \(A_0\) as lifted to a block diagonal automorphism of
\(U\) preserving \(C\), choosing any invertible lift on
\(C\). On a cubic word \(Y\) of sum two with
\(\mathcal T(Y)=0\) the undivided limit gives
\(\mathcal T_+(A_0^{\otimes3}Y)=0\). This notation means
applying the block to each letter in a Lie word.
The other weights vanish automatically for \(\mathcal T_+\).
Thus \(A_0\) preserves the kernel of the leading cubic map.
By invertibility it induces an automorphism of its image,
which can be extended to \(Z_*\). This places \(A_0\) in
the first projection of \(\mathcal A(\mathcal T_+)\).

Every cubic word above sum two is a relation for
\(\mathcal T\), and \(J_i\) sends its endpoint to the
identity since \(A_i\) is block diagonal. The divided
limit gives, on each such word \([x,[y,z]]\),
\begin{equation}\label{eq:derT}
  \mathcal T_+(Dx,A_0y,A_0z)+
  \mathcal T_+(A_0x,Dy,A_0z)+
  \mathcal T_+(A_0x,A_0y,Dz)=0 .
\end{equation}
Indeed when the first variation is \(D p_F\), the first
two equations in \eqref{eq:limitD} determine the other
variations uniquely along every path from the identity.
They are exactly those obtained by differentiating the
free homomorphism with generator block \(A_0+\lambda D\)
in the limiting law at \(\lambda=0\), relative to the one
with block \(A_0\). On a cubic endpoint only its central
component occurs, giving \eqref{eq:derT} directly.

Keep only the strictly weight-decreasing part \(D_-\).
The diagonal contribution to \eqref{eq:derT} was zero.
For sums at most two every term with \(D_-\) is zero
separately. Lift the output of \(D_-\) to the lower weight
spaces of \(U\). Thus \((A_0^{-1}D_-,0)\) belongs to the
Lie algebra of \(\mathcal A(\mathcal T_+)\).
Theorem~\ref{th:flag} excludes a strictly decreasing
infinitesimal stabiliser. Hence \(D_-=0\).
Now \(A_i+\epsilon_i D\) is an admissible block diagonal
approximation with error \(o(\epsilon_i)\) on \(Q\),
contradicting \eqref{eq:records}. This proves the proposition.
\end{proof}

\subsection{The contradiction on the stable subgroup}

\begin{proof}[Conclusion of Theorem~\ref{th:detect}]
The smallest weight \(s_0\) of a non-zero \(\mathcal T\)
is below one. Set \(l_0=\pr_{U_{s_0}}P_U\pi_1\) on \(V\).
It maps \(E\) onto \(U_{s_0}\ne0\). Put \(\theta=\kappa/8\)
and for large \(R\) take
\[
            H_0=R^{2/3},\qquad
            t=2^{\lfloor\theta\log_2 R\rfloor},\qquad
            r=R t^{1/2-s_0}.
\]
These satisfy \eqref{eq:boxes} at the identity, since
\(H_0 t^{1/\kappa}\le R^{2/3+1/8}\),
\(r\ge R^{1-\theta/2}\) and
\(H_0^2t^{-4}\ge R^{4/3-4\theta}\).
The denominator at \(s_0\) is \(R\) and all input lengths
are at least \(R\). Scale a weight basis of \(U\) by fixed
constants to put its unit segments in \(Q\). For each basis
vector \(u\) and \(|l|\le R\) write
\(g_u(l)=\pr_{U_{s_0}}P_U p_H\coc(\exp(lY_u))\).
Comparison with the chord eliminates the possibly varying
linear approximation and gives
\[
 \norm{g_u(l)-(l/R)g_u(R)}_p
     \le C R^{1-\theta\sigma}
         +C R\exp(-H_0^{\eta_0}/p)
     \le C_p R^{1-\theta\sigma}.
\]
We used the original velocity bound on the exceptional
set. The last constant is polynomial in \(p\) by maximising
\(R^{\theta\sigma}\exp(-R^{2\eta_0/3}/p)\).

The same estimate holds for \(h_u(l)=l_0 f(\exp(lY_u))\),
as the marking is linear and only stationary gauge endpoints
were added. Taking lengths \(R,2R\) bounds successive slope
differences by \(C_p R^{-\theta\sigma}\). The slope limit
is zero by \eqref{eq:little}. Summing from infinity gives
the strict power on these flows. Complete the list to a
basis of \(\dd_E\) by a basis of
\(\ker((\pi_1 a)|_{\dd_E})\).
These latter letters are ambient derived, so use the
ordinary square-root bound and two stationary endpoints.
Bounded word paths give a power below one for \(l_0 f\)
on \(D_E\). This contradicts \(L(E)=E\).
Thus the selected \(\mathcal T\) vanishes in both applications
under the stated premises.
\end{proof}
\route{Part III. The third layer and the class bound}
\section{The ordered Hessian and powers}\label{sec:powers}
\index{ordered Hessian}\index{third potential}
\notation{tau}{\tau}{third part of a bracket}
\notation{M}{M}{third potential}
\notation{psi}{\psi}{pairing with a second layer}

We translate bracket information into bounds on increments. The key is to
differentiate a third coordinate twice, keeping the order of the two
operations. The resulting equation measures one first coordinate without
paying for the whole path that preceded it.
The two differentiations also explain the choice of lengths below.
For a leading triple of weights \(s,t,u\) with \(s+t+u=2\), the
first error of size \(r^s\) and two lengths \(r^{t+1/2},r^{u+1/2}\)
give exactly \(r^3\). On a letter of weight one the length is
\(r^{3/2}\). Measured in this length, costs \(r\) and \(r^{1/2}\)
give the powers \(2/3\) and \(1/3\), respectively.

\subsection{Comparison equations}

Use sections of the intrinsic lower central series throughout.
For any linear \(q:Z_3\to Z\), including the identity, write
\[
  \begin{aligned}
  T&=qT_3, &
  \tau(u,v)&=q\,\pr_3[u^\sharp,v^\sharp],\\
  \psi(w)(u)&=q[u,w]\quad(w\in W),&
  \Omega_u(v,v')&=T(u,v,v') .
  \end{aligned}
\]
Thus \(\psi\beta(v,v')\) evaluated on \(u\) is
\(\Omega_u(v,v')\). In the scalar case \(\im\psi=S(T)^\perp\),
where the notation denotes the annihilator. Indeed
\(\beta(V,V)=W\). For the comparison \eqref{eq:defK} put
\[
              k=\psi(K_2),\qquad k_u=k(u),\qquad
              M=q\,\pr_3 K' .
\]
Write \(i,y_I\) for the first and second markings of a
letter \(I\) under \(A^{\rm f}\), and \(H_{2,I},H_{3,I}\)
for the corresponding velocity differences in degrees two
and three. Fixed stationary terms below are evaluated at
the running point. We have, with physical derivatives,
\begin{align}
 \partial_I k_u&=\psi(H_{2,I})(u)+T(u,f,i+\partial_I f/2),
                                                 \label{eq:k}\\
 \partial_I M&=-k_i+C_I+T(f,f,i/2+\partial_I f/3),
                                                 \label{eq:M}\\
 C_I&=qH_{3,I}+\tau(f,i+\partial_I f/2)
                         +\psi(y_I+H_{2,I})(f). \notag
\end{align}
Indeed differentiate
\(\exp K'=(A^{\rm f})^{-1}\coc^b\exp(-f^\sharp)\).
The logarithmic derivative on \(N_2/N_4\) is ordinary.
The left factor contributes the negative reference velocity
and its bracket \(-[i^\sharp,K']\).
Conjugation of the actual velocity by \(\exp(f^\sharp)\)
and the derivative of the last exponential give coefficients
\(1-1/2\) and \(1/2-1/6\) in the two terms containing
brackets with the first velocity error. This gives
\eqref{eq:K2} and \eqref{eq:k}--\eqref{eq:M}, with the
reference second marking retained. Integrating \eqref{eq:k}
also gives on \(D\)
\begin{equation}\label{eq:rebase}
 k_u(gl)=k_u(g)+S_g k_u(l)+
                 T(u,f(g),x(l)+S_g f(l)/2),
\end{equation}
where \(x(l)=a\log l\) is the integrated first marking.

Differentiate \eqref{eq:M} once more in the direction
\(J\) of marking \(j\). Using \eqref{eq:k} and Jacobi gives
\begin{equation}\label{eq:hessian}
 \begin{split}
 \partial_J\partial_I M={}&-T(i,f,j)+T(f,\partial_J f,i)
                       -\psi(H_{2,J})(i)\\
               &+\partial_J\{C_I+T(f,f,\partial_I f)/3\}.
 \end{split}
\end{equation}
In particular the area on the first line has its velocity
in the middle slot. This feature will be used with unequal
fresh and incoming bounds.

For a zero first marking the two terms
\begin{equation}\label{eq:E}
             \mathcal E(f)=\psi(H_2)(f)+T(f,f,\partial f)/3
\end{equation}
have a useful exact increment law. On a segment write
\(f=c+b\) with \(c\) incoming and \(b\) fresh. Let \(k^b\)
be the shifted fresh second increment. Then
\begin{equation}\label{eq:Einc}
 \mathcal E(c+b)-\mathcal E(b)=
       \partial\{T(c,c,b)/3+T(b,c,b)/6\}
                              +(\partial k^b)(c).
\end{equation}
To check the mixed coefficients, insert \eqref{eq:k} with
zero marking and use
\(T(\partial b,c,b)=-T(c,b,\partial b)+T(b,c,\partial b)\).
The second increment in this formula is the one on the
\emph{right} interval at a split. The same computation is
valid on any interval and hence can be summed by bisection.

\subsection{Two slow inputs}

Here we use the third-component conclusion of
\S\ref{sec:geometry}. The fourth-component conclusion will
only be invoked after the power calculation below.

\begin{lem}\label{le:twoslow}
Write \(C_3=C(T_3)\). Then
\[
       V_2\subset C_3,\qquad
       T_3\text{ vanishes whenever two inputs belong to }V_1 .
\]
\end{lem}
\begin{proof}
By \(T_3(E,E,E)=0\) and \eqref{eq:beta}, the graded bracket
of \(E\) with \(\beta(E,V)\) vanishes. Jacobi gives
\([V,\beta(E,E)]=0\). The same corollary now gives
\[
       T_3(V,V_2,V)=0,\qquad T_3(V,V_1,V_1)=0 .
\]
Thus \(V_2\subset C_3\). We must still put \(V_1\) into
the first and one further slot.

Take \(q=\id\), a lift \(Y\) over \(y\in V_1\) at exponent
one and a full basis of \(\dd\) at \(1-\epsilon\)
on the same list. Denote any one of these latter letters
by \(X\), with marking \(x\).
Choose rational \(0<\epsilon<1/10\) so small that
\(f\bmod V_1\) on the list and fresh \(f\bmod V_2\) on
\(Y\) cost less than \(1-5\epsilon\), by \eqref{eq:chain}.
Modulo \(V_2\) the box cost is at most \(1-\epsilon\).
Use \eqref{eq:hessian} at height \(h=3-5\epsilon/2\).
The fixed and \(C_I\) terms cost at most two in unit variables.
The integrated cubic costs at most \(3-5\epsilon\).
If an undifferentiated entry is off \(V_1\), this follows
directly. If only the differentiated entry is off \(V_1\),
integrate by parts with its fresh primitive. A derivative
on either raw factor costs a stationary velocity in physical
time and gives the same bound.

In the \(Y\) square the linear term has the gain off \(V_1\).
The middle area has that gain too, since its last marking
lies in \(V_1\). A gained velocity is treated by transferring
the derivative from its fresh primitive. In the \(X\) square
both leading terms have cost at most \(3-3\epsilon\)
because \(V_2\) lies in the common kernel. Thus both
pure squares of \(M/r^h\) have a strict weak gain.
In the mixed order with last marking \(y\) the same
middle area estimate gives
\[
             D_XD_Y(M/r^h)\eqs -r^{-1+3\epsilon/2}T_3(y,f,x).
\]
The character criterion on the two pure squares therefore
gives high tests for this first row. Return at cost
\(1-3\epsilon/2<1-\epsilon\) improves the \(X\) flow.
In fact each fixed reading \(T_3(y,\cdot,x)\) improves
\emph{all} the short flows, since their pure squares
were tested together. By bounded word paths the reading
has a strict power gain on \(D\) and thus kills \(V_1\).
The markings \(x\) span \(V\). Vary \(y\) over \(V_1\)
to finish.
\end{proof}

\subsection{Effective powers for any measurement}

Apply Theorem~\ref{th:flag} to \(T=qT_3\) on \(V\). Denote
its weight spaces by \(V[s]\) to distinguish them from
\eqref{eq:chain}. A component of \(f\) modulo \(C(T)\)
in weight \(s\) is denoted \(f_s\). In the unmeasured
equations keep the full first increment.

\begin{thm}\label{th:powers}
\index{power!inner directions}
On an inner basis flow with marking of weight \(t\),
\(f_s\) has power \(s/(t+1/2)\).
Any extra letters with zero marking can be assigned weight
one. The power on \(D\) is \(s\) and on \(D_{S(T)}\)
it is \(2s/3\). On the full list at exponents \(t+1/2\)
there are high square estimates for \(f_s/r^s\), hence
joint windows \eqref{eq:window} at height \(s\) on the
letters with \(t+1/2>s\).
\end{thm}
\begin{proof}
The zero tensor needs no estimate. Choose a full adapted list
including a basis of \(\ker a\). For \(0<\theta<1\) rational put
\[
        a_I=1+\theta(t_I-1/2),\qquad e_s=1-\theta(1-s),
          \qquad m_0=\max_I a_I\le1+\theta/2 .
\]
Use \(z=M/r^3\), \(u_s=f_s/r^{e_s}\). We prove, in finitely
many steps for each fixed terminal \(\theta<1\), the estimates
\begin{equation}\label{eq:joint}
   D_JD_I z\eqh-\sum_s r^{\theta(t_I+t_J+s-2)}
                        T(i,u_s,j).
\end{equation}
All coefficients are bounded by the tensor weight inequality.

\lead{Closing the system.}
Adjoin \(D_I u_1\eqh0\) on half-weight letters, since this
derivative is a fixed shifted field. Give the letters formal
degree one and \(z,u_s\) degrees zero and two respectively.
At the limit \(r\to\infty\) the tensor in \eqref{eq:joint}
is \(T_+\). At any complex character the Hessian is symmetric.
The difference of the two orders and Jacobi therefore put
\(u=\sum_s u_s\) in \(S(T_+)=S(T)\) modulo \(C(T)\).
Only \(u_1\) remains. Any non-zero half-weight frequency
kills it by the added equations. If all such frequencies
vanish, the half--half pairs give \(T_+(V,u_1,V)=0\),
so \(u_1=0\) by the common kernel assertion. All pure squares
then force \(z=0\) at any non-zero character.

The limiting argument of Lemma~\ref{le:char} here applies
also to the converging coefficients. Indeed in one fixed
large degree the left consequences span the entire free
module component. A spanning minor stays invertible with
bounded inverse for large \(r\). Since the letters have
degree one, higher words are obtained by left differentiation.
The same decomposition of high tests now gives
\(u_s\eqh0\), with finitely many initial scales harmless.
Theorem~\ref{th:return} gives the power \(e_s/a_I\) on
each letter for \(e_s<a_I\). At equality use the raw bound.

\lead{Initial step.}
Write \(A'=V_1\) in the chain \eqref{eq:chain}. On \(D\)
there is a power \(0<\alpha<1\) modulo \(A'\). Choose rational
\(\theta_0>0\) with \((2+\alpha)(1+\theta_0/2)<3\).
In \eqref{eq:hessian} the fixed and single-increment errors
use at most \(2m_0\) after scaling and weak differentiation.
The middle area in the \(J\) flow uses a moving coordinate
modulo \(A'\) by Lemma~\ref{le:twoslow}. It has integrated
cost at most \((1+\alpha)m_0+\) by \eqref{eq:areas},
before multiplication by \(r^{a_I}\).
The cubic has at least one undifferentiated input modulo
\(A'\), hence costs at most \((2+\alpha)m_0\) after
integration. This gives \eqref{eq:joint} with strict errors.

\lead{Continuation up to losses.}
Suppose the effective costs on the current list are at most
\(e_s+\epsilon\), including fresh powers
\((e_s+\epsilon)/a_I\) on every flow. For a non-zero pair
with marked letter \(I\) one has
\[
                  a_I+e_s+e_l\le3-\theta/2 .
\]
Thus all paired costs in the middle area are strict,
including incoming products, for small fixed \(\epsilon\).
The raw length term of that area and fixed or single-increment
terms cost at most \(2m_0<3\). The integrated cubic costs
at most
\(\max(3-\theta+3\epsilon,m_0+1+\epsilon)+\)
by \eqref{eq:areas}. The same estimate includes incoming
values by expansion. Hence \eqref{eq:joint} holds.
These margins are uniform on each compact interval from
\(\theta_0\) to a terminal value below one. The powers from
the preceding step give the required costs for the next one
by bounded word paths and continuity of \(e_s/a_I\).
Take finitely many sufficiently small steps and then let
the terminal value tend to one. The ordinary and restricted
assertions follow by bounded word paths, choosing the adapted
basis to include a basis of \(S(T)\) in weight one.

\lead{The endpoint.}
We now use the list at \(\theta=1\), first allowing
arbitrarily small fixed losses from the powers just proved.
The paired costs and the integrated cubic still have strict
gains. In \(r^{a_I+a_J}\psi(H_{2,J})(i)/r^3\)
a tie gives the high square estimate by transfer of
a fixed field. In \(r^{a_I}D_J C_I/r^3\)
a tie can occur only for \(a_I=3/2\) and a term linear
in the full first increment. Lemma~\ref{le:affine} applies
to \(f/r^{3/2}\) since each exponent is at most \(3/2\).
This gives high squares also after the fixed unit derivative.

The remaining equality is the length term in the middle
area when \(a_I=a_J=3/2\), including distinct such letters.
The weight of \(i\) is then one, so both first entries
paired in \(T(f,\partial_J f,i)\) have weight \(1/2\).
Their fresh and incoming costs sum to at most \(1+\)
on the whole box. This is strictly below \(3/2\).
The stationary replacement of Lemma~\ref{le:replacement}
and transfer give high squares. Thus \eqref{eq:joint}
holds at the endpoint. The same character test and
Theorem~\ref{th:return} prove the power and window
assertions.
\end{proof}

In particular \(E\subset C_3\) by Lemma~\ref{le:twoslow}
and
\begin{equation}\label{eq:fourentry}
              f\bmod C_3:\quad 2/3\quad\text{on }D_E .
\end{equation}
This supplies the premise of the fourth-component geometric
argument in \S\ref{sec:geometry}. Only the power
infima are needed for that application.
\section{A derived direction and a projected line}\label{sec:loops}
\index{passive form}\index{invariant functional}
\notation{R}{R}{joint radical}
\notation{Bd}{B_d}{passive form}

From here until the class bound we observe one scalar third coordinate at
a time. A loop in two horizontal directions supplies a long segment in a
derived direction. Comparing it with a projected line gives the first
strict improvement in the exponents and isolates the symmetric forms to be
studied next.

\subsection{One invariant scalar measurement}

Assume \(N_3\ne0\) for the rest of the nonlinear comparison.
Take any
\[
           0\ne q\in Z_3^*,\qquad q[\h,N_3]=0
                                \quad\bmod N_4 .
\]
There is such a row by nilpotence. Write \(T=qT_3\), non-zero
since the triple brackets span \(Z_3\), and use
\eqref{eq:k}--\eqref{eq:Einc} for this choice. Set
\[
 \begin{split}
 S&=S(T),\qquad C=C(T),\qquad
 R=\{x:T(x,V,S)=0\},\\
 \pi&:V\to V/R,\qquad U=\pi f,\qquad
 B_d(x,y)=T(x,y,d)\quad(d\in S).
 \end{split}
\]
The spaces \(C\subset S\subset R\) are invariant under
the ambient action \(\rho\) by the choice of \(q\).
The \(B_d\)'s are symmetric forms on \(V/R\) with joint
radical zero there. They are parametrised injectively
by \(S/C\). Call rows on \(V/R\) regular and directions
in \(S\) passive. The rows \(B_d(e,\cdot)\) span the
regular rows. We do not yet know that \(R=S\).

Write \(t_i\in[1/2,1]\) for the scalar weights in an
adapted basis and \(f_i\) for the corresponding coordinates.
In any occurrence inside \(T\), use the powers
\begin{equation}\label{eq:basiccosts}
  f_i:\quad t_i\ \text{on }D,\qquad
        t_i/(t_l+1/2)\ \text{on a basis lift of }l,\qquad
        2t_i/3\ \text{on }D_S .
\end{equation}
Only coordinates modulo \(C\) occur there. All power
inequalities in these sections are for infima unless
attainment is stated, and hence permit arbitrarily small
positive losses. On a derived letter \(Y\in[\dd,\dd]\)
the effective power is at most \(t_i/2\) by intrinsic
distortion. The whole \(f\), including hidden coordinates,
has power at most \(1/2\) there. Write \(t_0,s\) for
the power infima of \(U\) on \(D,D_S\) respectively.
Since a regular row sees only half weight, initially
\(t_0\le1/2,\ s\le1/3\).

Our aim through \S\ref{sec:hessian} is to prove
\begin{equation}\label{eq:targetdiag}
      T=\sum_{\nu=1}^m x_\nu\otimes(x_\nu\wedge p_\nu),
       \qquad R=S,\qquad \rho_X V\subset S\quad(X\in\g),
\end{equation}
where the \(x_\nu\) form a basis on \(V/S\) and
the \(p_\nu|_S\) form a basis on \(S/C\).

\subsection{The second coordinates on a derived flow}

For a derived \(Y\), write \(y_Y\in W\) for its second
marking and \(\ell=\psi(y_Y)\). Let \(w\) be the physical
power infimum of \(\ell f\) on that flow. In particular
\(w\le1/2\). Write \(\kappa_i\) for the physical power
infimum of \(k_i\) there. On a letter not necessarily
derived denote by \(k_i^0\) the based integral in
\eqref{eq:k} with the marking term \(T(i,f,aI)\)
omitted. Formula~\eqref{eq:Einc} still holds for
\(\mathcal E\) on such a letter with \(k^b\) replaced
by the unmarked fresh \(k^0\), by exactly the same identity.

We will use \eqref{eq:Einc} repeatedly in the following
form. If the integrated defect terms at a split of a
based interval of length \(r^a\) cost \(h\) and the same
estimate holds at every smaller fresh radius, then the
based integral costs \(\max(a,h)+\), by bisection.
For the incoming value on a line use the two endpoint
cubics and the incoming first value paired with the
fresh unmarked second increment, exactly as in
\eqref{eq:Einc}. For a stationary velocity appearing in
the first area use \eqref{eq:areas}. Costs in these rules
are uniform in the deterministic endpoints.

\begin{lem}\label{le:kappa}
On any derived \(Y\),
\[
                         \kappa_i\le1-t_i/2+w/2 .
\]
\end{lem}
\begin{proof}
All \(\kappa_i\le1\) initially, and
\begin{equation}\label{eq:littlek}
              k_i(\exp(lY))=o_{L^p}(|l|)
                       \qquad(|l|\to\infty)
\end{equation}
in each finite moment. Indeed \(K_2\) descends to \(D\).
Use \eqref{eq:K2} on ordinary inner paths of length
\(O(\sqrt{|l|})\), with \eqref{eq:little} for \(f\)
on prefixes and raw velocity estimates.

With the actual infima \(\kappa_i\), put
\[
       H=\max\{1+w,\ \max_j(\kappa_j+t_j/2)\}.
\]
We shall improve the bound on \emph{each} coordinate at this
same height. Put \(a_i=(H-1+t_i)/2\). We claim
\[
                    \kappa_i\le H-a_i\qquad\text{for all }i.
\]
Indeed, suppose that \(H-a_i<\kappa_i\le1\) and put \(a=a_i\).
Take \(Y:1\) and \(I:a\) over \(i\). Since \(1\le H\le3/2\), we have
\(1/4\le a\le3/4\) and \(a\le(t_i+1/2)/2\).
Thus the measured box costs are \(t_j/2\) by
\eqref{eq:basiccosts}. The full first cost is
\(\max(1/2,a)\).

On \(Y\) the second unit derivative of \(M\) has weak
cost \(H+\). The first area costs at most
\(\max(1,a+1/2)+\). The fresh second marking term
costs \(1+w\), with its incoming constant removed by
the extra derivative. The endpoint cubics in
\eqref{eq:Einc} cost one by the weight sum. The other
defects cost at most \(\max_j(\kappa_j+t_j/2)\), both
for incoming products and at every fresh split.
This proves the claim on \(Y\).

On \(I\) we claim
\[
        D_I M=-r^a k_i+O_{\rm weak}(r^{H+}),\qquad
                   D_I k_i:\ H-a+ .
\]
Indeed the full first terms cost at most
\(\max(2a,a+1/2)\le H\). The marked quadratic costs
\(a+(2-t_i)/2=(H+1)/2\).
In \eqref{eq:Einc} the fresh \(k_j^0\) costs at most
\(\max(a,1-t_j/2)+\) by \eqref{eq:areas} and the weight sum.
Adding \(t_j/2\) gives at most \(\max(1,a+1/2)\),
and endpoint cubics cost one. These bounds apply at
smaller fresh radii too. In \(D_I k_i\) the marking uses
\(T(i,f,i)\), of cost at most \(1-t_i\). Its area costs
at most \(\max(a,1-t_i/2)+\). Thus the total fits \(H-a\)
since \(2a+1-t_i=H\).

The two pure squares of \(M\) have weak cost at most \(H+\).
The character test and the first \(I\) equation give high
tests for \(k_i\) at \(H-a+\). Its defect in
\eqref{eq:rebase} on two boxes costs at most
\(\max(a+1-t_i,1-t_i/2)\le H-a\) since the first marking
is a multiple of \(i\). The same integrated estimate on \(I\)
and the old bound on \(Y\) give old box cost \(1+\)
by bounded word paths. Apply Lemma~\ref{le:drift} at
a height strictly between \(H-a\) and \(\kappa_i\),
using \eqref{eq:littlek} to remove the possible drift.
If \(a\) is irrational, use a rational \(a'<a\) so close
that \(H-a'\) is still below the chosen height. This only
decreases the upper bounds on the box and on the two squares
of \(M\), while the cost read from the first \(I\) equation
becomes \(H-a'+\). The strict margin absorbs the losses.
We have contradicted the infimum on \(Y\), proving the claim.

Now \(\kappa_i+t_i/2\le(H+1)/2\) for every \(i\). If \(H>1+w\),
its defining maximum would therefore give \(H\le(H+1)/2<H\).
Thus \(H=1+w\). Substituting this value in the coordinatewise
claim gives \(\kappa_i\le1-t_i/2+w/2\).
\end{proof}

\subsection{Comparison with a line}

Let \(c=\cl\dd\ge3\) and \(\alpha=c/(c-1)>1\).
\begin{lem}\label{le:loop}
\index{derived direction}
Suppose \(\ell=\psi(y_Y)\) is regular. Write \(s_\ell\)
for the power infimum of \(\ell f\) on \(D_S\), and \(w\)
as above on \(Y\). Then
\begin{equation}\label{eq:loop}
                      s_\ell\le(2-\alpha s_\ell)w .
\end{equation}
If \([\dd_S,Y]=0\), the same estimate holds with \(c=2\)
and \(\alpha=2\), independently of the actual class.
\end{lem}
\begin{proof}
Suppose the contrary, so \(0<s_\ell\le1/3\).
Choose \(2-\alpha s_\ell<b<2\) with \(bw<s_\ell\),
and put \(D_0=1-(2-b)/c\). Thus
\[
            2/3<b/2\le D_0<1,\qquad 1+D_0<b+s_\ell .
\]
For \(I\in\dd_S\) take the free list \(I:1,\ Y:b\).
We may take \(b\) rational. Let \(P\) be the endomorphism
deleting \(Y\) and set
\[
                     M'=M-M\circ P .
\]
This is a subtraction on the free group. It does not
require \(M\) to descend to the physical subgroup.
The projected term is the one-letter potential along
\(I\), defined by its moment-space integral. Thus the
\(I\)-equation there follows directly on that flow.

\lead{The relative displacement.}
The physical displacement from the projected point
to the original one costs \(D_0\) in intrinsic length,
uniformly on compact sets in the free group. Indeed a
bounded word representation makes it a product of boundedly
many conjugates of powers of \(\exp(r^bY)\) by powers of
\(\exp(rI)\), with bounded real parameters. Their logarithms
are sums of bounded multiples of
\[
             r^{b+j}(\ad_I)^j Y,\qquad 0\le j\le c-2,
\]
where \((\ad_I)^jY\in\gamma_{j+2}\dd\) since
\(Y\in[\dd,\dd]\). Thus it is the class of \(\dd\)
that enters the estimate \((b+j)/(2+j)\le D_0\).
In the commuting case there
is only \(j=0\). The measured first coordinates on the
box therefore have costs \(D_0t_l+\) by additivity,
\eqref{eq:basiccosts} on the projection and \(D_0\ge2/3\).
The full first cost is one, with difference from the
projection of cost \(D_0\).

\lead{The \(Y\) equation.}
We claim that
\[
 D_Y M'=D_Y M=r^b\ell f+\text{an error of strict weak
 cost below } b+s_\ell .
\]
Indeed in \eqref{eq:M} the first area uses
\(\max(b,1+b/2)+\). The endpoint
cubics in \eqref{eq:Einc} cost at most \(2D_0\).
For its remaining products use Lemma~\ref{le:kappa} to get
\[
 \begin{split}
 b(1-t_l/2+w/2)+D_0t_l
 &\le b+bw/2+(2-b)(1/2-1/c)\\
 &< b+s_\ell ,
 \end{split}
\]
since \(1/2+\alpha(1/2-1/c)<1\).
This also bounds every fresh split in its own scale.

One more \(D_Y\) removes the incoming constant of
\(\ell f\) on each flow box. Thus \(D_Y^2 M'\) has
strict weak cost below \(b+s_\ell\), since \(b+bw<b+s_\ell\).

\lead{The \(I\) equation.}
Here \(D_I M'=(D_I M)-(D_I M)\circ P\).
In \eqref{eq:M} \(k_{aI}=0\) and the marked quadratic
costs at most \(1+D_0\) by the weight-one marking.
For the unmarked part the fresh \(k_l^0\) bound gives
\[
            \max(1,D_0(2-t_l))+D_0t_l\le1+D_0 ,
\]
again with endpoint cubics of cost at most \(2D_0\).
The second marking against \(f\) costs at most \(1+D_0\).
For the actual \(\tau\)-pair against the first marking
and first velocity, take the difference between the
two equations. When the difference falls on a first
value we gain the bound \(D_0\) above. When it falls
on the velocity integrate by parts, using the same
bound and the velocity moments on the other factor.
The cost is at most \(1+D_0\). The shifted fixed
terms cost at most the length exponent. Thus \(D_I M'\)
also has strict weak cost below \(b+s_\ell\).

Apply Lemma~\ref{le:char} to \(D_I,D_Y^2\) on \(M'\).
The high estimates for \(D_Y M'\) and its equation give
high tests for \(\ell f\) at some positive height strictly
below \(s_\ell\). By Theorem~\ref{th:return} this
improves the power on \(I\). Take a basis of \(\dd_S\)
to contradict the definition of \(s_\ell\).
\end{proof}

\subsection{The initial strict inequalities}

\begin{cor}\label{co:strict}
For regular rows one has
\begin{equation}\label{eq:regular}
       \frac{t_0}{2-t_0}\le s\le
           \frac{t_0}{1+\alpha t_0},\qquad
       t_0\le\frac1{1+\alpha}<\frac12,\qquad
       s\le\frac1{1+2\alpha}<\frac13 .
\end{equation}
\end{cor}
\begin{proof}
If \(V/R=0\), both power infima are zero. Otherwise
a spanning family of regular rows is given by
\(\ell=B_d(e,\cdot)=\psi(\beta(e,d))\) for passive \(d\)
and half-weight \(e\). Take a row attaining the maximum
passive power \(s\), and \(Y=[I_e,I_d]\) for lifts over
\(e,d\). With this choice \(\ell=\psi(y_Y)\) by
\eqref{eq:grinner}. An exact free word for
\(\exp(l[I_e,I_d])\) at lengths \(l^\delta,l^{1-\delta}\)
bounds \(w\) by \(\max(\delta t_0,(1-\delta)s)\).
Minimising gives
\(w\le t_0s/(t_0+s)\) when the denominator is non-zero.
Apply Lemma~\ref{le:loop} to obtain the upper bound for
\(s>0\). It is automatic at zero.

For the other direction, if \(s<t_0/(2-t_0)\), take a
mixed row \(\ell=B_d(e,\cdot)\) and an ordinary basis flow
\(X\) attaining \(t_0\) there. Use \(X:1,\ I_d:a\) with
\(a>2-t_0\) close enough that \(as<t_0\). On this box
\(f_j\) costs at most \(2at_j/3\) since \(a\ge3/2\).
In \eqref{eq:k} for \(k_e\) the integrated areas cost
at most \(a+\) by \(t_e=1/2\). The marked terms after
a second unit derivative cost at most two and \(a+as\)
respectively, since the incoming value drops out.
The pure squares give high tests for \(k_e\) at a
height strictly below \(a+t_0\). Its first \(I_d\)
derivative therefore reads \(\ell f\) at cost strictly
below \(t_0\). Return on \(X\) gives a contradiction.
Combining the two inequalities proves the remaining bounds.
\end{proof}
\section{A trace of the ordered Hessian}\label{sec:trace}

Taking a trace replaces the ordered Hessian by a sum of squares.
We choose the trace so that the passive forms disappear.
This cancellation allows us to estimate the mixed rows without
first bounding the passive terms separately. We obtain a stationary primitive for
every associated mixed row on the testing subgroup. To
use minimality we will then extend the test to the
ambient group in \S\ref{sec:transport}.

\subsection{Rows for a subspace containing the radical}

Let \(A_*\supset R\) be a subspace of \(V\). In the
transport step we require invariance under \(\rho\).
For this section assume there is a basis \(I_a\) of
\(\dd_{A_*}\), with first markings \(i_a\), such that
\begin{equation}\label{eq:traceass}
         \lambda=\sum_a T(i_a,\cdot,i_a)\quad
                              \text{annihilates } S.
\end{equation}
This holds in particular for \(A_*=R\).
The trace may have non-zero terms on \(S\) individually.
Because \(\im\psi=S^\perp\), we may choose a derived
\(Y\) with \(\psi(y_Y)=\lambda\). If \(\lambda=0\)
omit the letter and set \(w=0\). Otherwise \(w\) is
the physical power infimum of \(\lambda f\) on \(Y\).

In the following table take spans of rows for
\(i,j\in A_*,\ e\in V\). The powers are infima on
\(D_{A_*}\) applied to \(f\).
\[
 \begin{array}{c|l|c}
  \text{space}&\text{rows}&\text{power}\\ \hline
  R^\perp & B_d(e,\cdot),\ d\in S & u\\
  \mathcal B&T(i,\cdot,e)&g\\
  \mathcal F&T(\cdot,e,i)&v\\
  \mathcal K&T(e,\cdot,i)&\le\max(g,v)\\
  \mathcal H&T(i,\cdot,j)&h
 \end{array}
\]
Here \(\mathcal K\) denotes a row space locally. Each of
\(\mathcal B,\mathcal F,\mathcal K\) is contained in the
sum of the other two by Jacobi, and
\(\mathcal H\subset\mathcal B\cap\mathcal K\).
Since \(A_*\supset R\), we can take a weight basis
adapted to \(C,S,R,A_*\), choosing all complementary
directions to \(R\) in weight \(1/2\).
Projecting a row to \(A_*\) along its chosen complement
changes it by a regular row. Thus for \(T(i,f,f')\)
the part with both variable inputs in \(A_*\) uses two
rows of \(\mathcal H+R^\perp\). All other pairs use one
regular row with a row of \(\mathcal B+R^\perp\).
In the ordered product \(T(f,f',i)\) we instead project
\emph{only the first input}. Writing \(f=f_A+f_o\)
in the chosen splitting gives the following pairs of row spaces,
in order,
\begin{equation}\label{eq:oneside}
 \begin{array}{c|cc}
     & \text{first variable}&\text{second variable}\\ \hline
 T(f_A,f',i)&\mathcal F+R^\perp&\mathcal H\\
 T(f_o,f',i)&R^\perp&\mathcal K .
 \end{array}
\end{equation}
Indeed, for \(f_A\in A_*\) the second row has its two
fixed arguments in \(A_*\). In particular it needs no
regular correction. In \eqref{eq:hessian} the second
variable is differentiated and needs only a fresh power
on its own flow.

\begin{prop}\label{pr:trace}
\index{heat equation}\index{trace}
Under \eqref{eq:traceass} one has \(h=w=0\).
On the list \(I_a:1,\ Y:2\), possibly omitting \(Y\),
\[
                  l f\eqh0\qquad(l\in\mathcal H).
\]
\end{prop}

\subsection{Two spatial readings at one scale}

Put \(b_0=(1+h)/2\). We first prove
\begin{equation}\label{eq:firsttrace}
                         g,v\le b_0 .
\end{equation}
Write \(k'\) for the spatial power of \(\mathcal K\) and
let \(m_0=\max(g,k')\), so \(v\le m_0\) by Jacobi.
Suppose \(m_0>b_0\). On a single list take the whole spatial
basis at exponent one and a lift \(J\) of an arbitrary
\(e\in V\) at exponent \(a<m_0\) sufficiently close to \(m_0\).
We call \(J\) the reader. The box costs of the
\(\mathcal B,\mathcal F,\mathcal K\) rows are at most
\(m_0\), that of \(\mathcal H\) is at most \(a\), and
that of regular rows at most \(t_0<1/2\).
Use the following estimates with small losses absorbed by
the strict inequalities.

\lead{The second equation.}
For a spatial letter \(I\) of marking \(i\), the integrated
areas of \(k_i\) cost at most
\[
             \max(1,2a,m_0+t_0)<a+m_0
\]
by the two-input projection above and \eqref{eq:areas}.
In the pure unit squares on each spatial letter and on the
reader the marked terms cost at most \(1+h,2a\) respectively
after removal of incoming constants. Since \(1+h<a+m_0\),
the character criterion gives high tests for \(k_i\)
strictly below \(a+m_0\). Its first reader derivative in
\eqref{eq:k} gives high tests for \(T(i,f,e)\) strictly
below \(m_0\).

\lead{The third equation.}
Use \eqref{eq:hessian} at height \(H=1+a+m_0>2\).
In unit variables the fixed terms and differentiated braces
cost at most \(2+\). Indeed all lengths are at most \(r\),
the full first increment costs at most one, and the cubic
integral costs at most two up to losses by the weight sum
and \eqref{eq:areas}, including incoming terms.

In the pure cube on a spatial letter \(I'\) the extra
derivative removes the incoming constant of the marked
term, leaving cost \(2+h<H\). The ordered area inside the
square, before the remaining factor \(r\), costs at most
\[
              \max(1,m_0+h,t_0+m_0)+<a+m_0
\]
by \eqref{eq:oneside}, using \(h\) on fresh \(I'\) segments.
On the reader the corresponding marked term in the pure
cube costs at most \(3a<H\). In its square and in the order
\(D_I D_J\) the integrated middle area costs at most
\(3/2+\) by the weight sum, before the remaining factor
\(r^a\). This is sufficient since \(m_0>1/2\).
Thus all pure cubes of \(M\), and the expression
\[
                  D_I D_J M+r^{1+a}T(e,f,i),
\]
have weak cost strictly below \(H\). The pure cubes give
high estimates for the mixed derivative at a common height
strictly below \(H\). Consequently \(T(e,f,i)\) has high
tests strictly below \(m_0\). Return on all spatial letters
for both sets of readings, varying \(i,e\) over spanning
sets, contradicts the choice of \(m_0\). This proves
\eqref{eq:firsttrace}.

\subsection{The positive height}

Use the full list \(I_a:1,\ Y:2\), with \(Y\) omitted
when \(\lambda=0\). Set \(d=\max(h,2w)\in[0,1]\).

\lead{One preliminary bound.}
For \(0\le d\le1/2\) we claim
\begin{equation}\label{eq:time1}
             f\bmod C:\quad P_*=(3+d)/4
                          \quad\text{on the full list}.
\end{equation}
Adjoin a reader \(J:P_*\) of arbitrary marking \(j\).
Use the pure squares of \(k_e\), \(e\in V\), on the
spatial letters and reader, and its first derivative on
\(Y\) if present. Their common weak cost is at most \(2P_*+\).
Indeed the marked terms in the squares of \eqref{eq:k}
use only fresh variation, costing \(1+b_0\) on spatial
letters by the \(\mathcal K\) bound and \(2P_*\) on \(J\)
by raw length. All measured coordinates cost at most their
weights, so the areas cost at most \(3/2+\). On \(Y\)
the fresh \(k_e\) costs at most \(3/2+w\le2P_*\) by
Lemma~\ref{le:kappa}, and the incoming defect in
\eqref{eq:rebase} costs at most \(3/2\) since the first
marking vanishes there. Lemma~\ref{le:char} gives
the same high bound for the first reader derivative.
Thus \(T(e,f,j)\) has high estimates above \(P_*<1\).
These rows span \(C^\perp\). Return on the original list
proves \eqref{eq:time1}.

\lead{The trace estimate.}
Put \(m=M/r^2\). If \(d>0\) we claim the expressions
\begin{equation}\label{eq:traceplus}
  D_{I_b}D_{I_a}m+T(i_a,f,i_b),\qquad D_Ym-\lambda f
\end{equation}
have weak costs strictly below \(d\), omitting the second
when appropriate. Before division by \(r^2\) the time
errors cost at most \(2+w+\). Indeed the full first
area costs at most \(2+\) since the full first increment
costs one by distortion on \(Y\). The endpoint cubics
of \eqref{eq:Einc} cost two by the tensor weights.
The other products there cost at most
\(t_j+2\kappa_j\le2+w\) by Lemma~\ref{le:kappa}, both
on fresh splits and with incoming values.

On spatial letters the full first terms and unmarked cubic
integrals of \eqref{eq:hessian} fit \(2+\) by the same
weights. It remains to bound the integrated ordered area
\(T(f,\partial_{I_b} f,i_a)\) strictly below \(1+d\).
For \(d>1/2\) the weight bound \(3/2+\) suffices.
For \(0<d\le1/2\) use \eqref{eq:oneside}, with
\eqref{eq:time1} on the first input in the first pair and
the fresh spatial powers on the second inputs. This gives
\begin{equation}\label{eq:trarea}
              \max(1,P_*+h,t_0+b_0)+<1+d
\end{equation}
by \eqref{eq:areas}. In applying \eqref{eq:time1} the
chosen complement of \(A_*\) leaves \(C\subset A_*\)
unchanged under projection to \(A_*\), so the projected
first row indeed kills \(C\). This proves \eqref{eq:traceplus}.

The trace on the spatial letters contributes \(-\lambda f\)
and the time derivative contributes \(+\lambda f\). Choose
\(0<d'<d\) strictly above all remaining normalised costs. Then
\[
       \Big(D_Y+\sum_a D_{I_a}^2\Big)(m/r^{d'})\eqh0 .
\]
Here \(m/r^{d'}\) is the rescaling of a single potential
on the free group at height \(2+d'\). Its moment norms grow
at most polynomially in exponential coordinates, by integration
along generator segments. Integrating its absolute value against
a sufficiently high inverse polynomial weight therefore gives
an almost surely finite bound of fixed Schwartz order.
Lemma~\ref{co:time} gives \(m/r^{d'}\eqh0\), also when
\(\lambda=0\) and \(Y\) is absent.
Read every mixed derivative of \eqref{eq:traceplus} and
the \(Y\) term when present. Return at cost \(d'<1\)
gives \(h\le d'\) on the spatial subgroup and
\(2w\le d'\) on the time letter. This contradicts the
definition of \(d\). We have proved \(h=w=0\).

\subsection{The undamped trace}

The contradiction just proved is at positive heights.
With \(h=w=0\), exactly the same error bounds give
\eqref{eq:traceplus} with weak costs arbitrarily close
to zero. Taking the trace and using Lemma~\ref{co:time}
at every sufficiently small positive height therefore gives
\[
           M/r^{2+\epsilon}\eqh0,\qquad
       l f/r^\epsilon\eqh0\quad(l\in\mathcal H).
\]
Here the second assertion follows by reading the mixed
derivatives again. Return on \(Y\) as well as the spatial
letters gives power infimum zero for \(\mathcal H\)
on the entire list.

\lead{The remaining second products on \(Y\).}
We need one strict bound if \(Y\) is present. Put
\(P_*=3/4\) and \(c_*=\max(1,t_0+P_*)<5/4\).
For a basis marking \(e\in A_*\) with spatial letter \(I\)
read the first derivative
\[
       D_I M+r k_e=r\{C_I+T(f,f,e)/2+T(f,f,\partial_I f)/3\}.
\]
The full first terms and integrated cubic fit \(2+\).
By \eqref{eq:oneside} the marked quadratic uses the pair
sums \(P_*+0\) and \(t_0+P_*\). Thus \(k_e\) has high
tests at every height strictly above \(c_*\).

Its two-box defect in \eqref{eq:rebase} costs at most
\(c_*+\). Indeed the first marking of any word lies in
\(A_*\) and costs one, so its multiplier is a row of
\(\mathcal H\). In \(T(e,f,f')\) project just the last
input. Its \(A_*\) part leaves an exact \(\mathcal H\)
row in the middle slot, and only the component modulo
\(C\) of the last input is needed. The complementary part
costs at most \(P_*+t_0\). An old box bound of \(2+\)
follows by bounded word paths and rebasing from
Lemma~\ref{le:kappa} on \(Y\) and raw spatial integration.
Apply Lemma~\ref{le:drift} at heights between \(c_*\)
and \(5/4\), and \eqref{eq:littlek} to remove the drift.
By linearity this proves
\begin{equation}\label{eq:kclose}
                       2\kappa_e\le c_*<5/4\qquad(e\in A_*).
\end{equation}

\lead{Zero-height errors.}
We now verify \eqref{eq:traceplus} with \(\eqh0\)
instead of positive losses.
\begin{enumerate}
\item In the differentiated product of
\eqref{eq:hessian} the pairs cost at most
\(\max(3/4,1/2+t_0)<1\), including incoming times
fresh. On the spatial flow the replacement of
Lemma~\ref{le:replacement} therefore applies to the actual
density. It leaves a shifted fixed field and strict errors.
\item The endpoint cubics in \eqref{eq:Einc} cost
strictly below two. With an input outside \(A_*\) the
bound is \(t_0+2(3/4)<2\). In the pure \(A_*\) part
the middle coordinate is in \(\mathcal H+R^\perp\),
of box cost at most \(t_0<1/2\). All other measured coordinates cost at most
\(3/4\). On spatial letters the fresh \(k_e^0\) integrals
for \(e\in A_*\) cost at most
\(1+\) by the pair bounds.
Their first multipliers cost at most \(3/4\) or
are invisible to \(\psi\). In a complementary direction
use \(3/2\) by weights and first multiplier \(t_0<1/2\).
Bisection proves a strict gain below two on spatial letters
for \eqref{eq:E}.
\item On \(Y\), the incoming products in \eqref{eq:Einc}
cost at most
\[
             \max(3/4+c_*,\ t_0+3/2)<2
\]
using \eqref{eq:kclose} on \(A_*\), Lemma~\ref{le:kappa}
on its weight-\(1/2\) complement, and \eqref{eq:time1}.
These bounds and the cubic endpoint bounds apply on
fresh subintervals at their own radii. Thus the defect
of the based integral of \eqref{eq:E} has physical power
strictly below one. Lemma~\ref{le:replacement} gives a
shifted fixed field and strict errors, also after
restoring the incoming values by \eqref{eq:Einc}.
\item The unprojected first areas, including the hidden
coordinates, use Lemma~\ref{le:area} on the full list.
The first marking on \(Y\) is zero. On spatial letters
the first marking against \(f/r\) has the same affine
estimate. The second marking there pairs with a measured
coordinate of cost at most \(3/4\). All stationary terms
at equality satisfy \eqref{eq:transfer}.
\end{enumerate}
Further unit derivatives in \eqref{eq:hessian} preserve
these estimates. Thus
\[
      D_{I_b}D_{I_a}m\eqh -T(i_a,f,i_b),\qquad
                        D_Y m\eqh\lambda f .
\]
Taking the trace once more, Lemma~\ref{co:time} now gives
\(m\eqh0\) at height two on \(M\), without any damping.
Reading the mixed derivatives
proves \(l f\eqh0\) for the whole space \(\mathcal H\),
as asserted in Proposition~\ref{pr:trace}. To omit the time
letter, first use Theorem~\ref{th:return} at height zero on
the full list. The resulting primitive \(p_*\) represents the
increment as \(S_g p_*-p_*\) on the generated subgroup.
Restriction to the spatial list and \eqref{eq:transfer}
give the same high estimate there.
\hfill\(\square\)
\section{Transport and the ambient action}\label{sec:transport}

A primitive found on a subgroup need not be a primitive on the whole
group. We show how to transport just enough of it to contradict
minimality. Two applications give a positive definite form and then force
the other forms to commute in the metric it defines.

We keep \(q\) fixed. In particular we know
only its invariance on \(N_3/N_4\). We do not assume any
vanishing of the fourth layer.

\subsection{From an inner test to a contradiction}

Let \(A',B\subset V\) be invariant under all \(\rho_X\).
Write \(\mathfrak b=\dd_B\), so \(D_B\) is normal. Put
\[
  \Omega(v,w)(i)=T(i,v,w)\quad(i\in A'),\qquad
  (\mathcal L z)(Y)=\Omega(aY,z)\quad(Y\in\mathfrak b).
\]
Here \(\mathcal L:V\to\Hom(\mathfrak b,(A')^*)\).

\begin{lem}\label{le:short}
\index{transport}\index{minimality}
Assume \(N\) minimal. Suppose every component of
\(\Omega\) is a sum of products of two rows, one on
each input, whose powers on \(f\) on \(D_B\) have sum
strictly below one. Then no non-zero row of
\(\mathcal Z=(\ker\mathcal L)^\perp\subset V^*\)
has a stationary primitive for its increment on \(D_B\)
with \eqref{eq:poly}.
\end{lem}

\begin{proof}
Write \(Q_B\) for conditional expectation onto the \(D_B\)
invariants. It commutes with the full action by normality,
and \(Q_B\eta_Y=0\) for \(Y\in\mathfrak b\) by flow
centring. We first prove that for \(z\in\mathcal Z\)
killing the action, the one-form \(z Q_B\eta\) has a
stationary primitive on \(G\). For this we use the conditional
second equation.

For \(X\in\g\) put \(L_X b=b\circ\rho_X|_{A'}\) on
\((A')^*\) and
\[
   (\mathcal D_X w)(Y)=D_X w(Y)-L_Xw(Y)-w([X,Y]).
\]
Jacobi and invariance of \(q\) give
\[
  \Omega(\rho_X v,w)+\Omega(v,\rho_X w)=-L_X\Omega(v,w),
     \qquad \mathcal D_X\mathcal L u=\mathcal L((D_X+\rho_X)u).
\]
Restrict \(\psi\) to \(A'\) in its argument and extend
this map on \(N_2\) linearly to \(N\). Set \(\zeta=\psi\xi\).
The Maurer--Cartan equation gives
\begin{equation}\label{eq:curl}
   (\mathcal D_X Q_B\zeta)(Y)=
       (\mathcal L Q_B\eta_X)(Y)-Q_B\Omega(\eta_X,\eta_Y)
                                      +\text{constant}.
\end{equation}
Indeed \(Q_BD_Y\zeta_X=0\). On \(N_2\) we have
\(\psi\ad_{AX}=-L_X\psi\) by the same invariance,
and \(Q_B\xi_Y\in N_2\). The term
\(\psi[AY,Q_B\xi_X]\) gives \(\mathcal L Q_B\eta_X\).
The constant comes from \(\K(A)\).

\lead{Removing the conditional area.}
Use the free group on a vector-space basis of \(\mathfrak b\)
at equal lengths \(r=2^n\). With a smooth compact kernel
\(\varphi\) of mass one put
\[
  p_r=-\ang{f_n,\varphi},\qquad e_Y=\eta_Y-D_Yp_r,\qquad
               \Delta_X=(D_X+\rho_X)p_r-\eta_X .
\]
In each row of power \(b\) on \(D_B\) we have
\begin{equation}\label{eq:condcost}
  p_r,\Delta_X=O_p(r^b),\qquad e_Y,D_Y\Delta_X=O_p(r^{b-1}).
\end{equation}
For \(p_r,e_Y\) this follows from \eqref{eq:pn}.
For \(\Delta_X\) use the identity
\begin{equation}\label{eq:conditionalconj}
     f(g h g^{-1})=(1-S_{g h g^{-1}})c(g)+R_g S_g f(h)
                                   \qquad(h\in D_B).
\end{equation}
Lift conjugation by \(g=\exp(tX)\) on \(\mathfrak b\)
to the free group by its matrix on the full generator
basis. This commutes with the dilation and preserves Haar
measure since it is unipotent on every level. Write
\(\mathcal V_X\) for its infinitesimal field. Integrate
\eqref{eq:conditionalconj} at \(h=g_n(y)\), moving the
conjugation on the left to the kernel, and differentiate
at zero. This gives
\[
           \Delta_X=-T_n(\varphi)\eta_X+
                                  \ang{f_n,\mathcal V_X\varphi}.
\]
The last kernel has mass zero, so a further base derivative
in \(Y\) gains \(r^{-1}\) on both terms by kernel transfer.
This proves \eqref{eq:condcost}.

If \(u\) has the bounds for \(\Delta_X,D_Y\Delta_X\)
on itself and its \(Y\)-derivative, then
\[
        Q_B\Omega(u,\eta_Y)=Q_B\Omega(u,e_Y)
                      -Q_B\Omega(D_Yu,p_r)=O_p(r^{-\epsilon})
\]
by integration by parts on the invariants and the strict
pair sums. This applies to \(u=\Delta_X\) and to
\(u=p_{2r}-p_r\). Consequently \(Q_B\Omega(p_r,\eta_Y)\)
converges along the dyadic scales with \eqref{eq:poly}.
By \(d_\rho\eta=0\) the twisted product rule gives
\[
 \begin{aligned}
 (\mathcal D_X Q_B\Omega(p_r,\eta))(Y)
      &= Q_B\Omega(\eta_X+\Delta_X,\eta_Y)
                        -Q_B\Omega(\eta_Y-e_Y,\eta_X)\\
      &\longrightarrow 2Q_B\Omega(\eta_X,\eta_Y).
 \end{aligned}
\]
Here \(D_X\eta_Y+\rho_X\eta_Y-\eta_{[X,Y]}=D_Y\eta_X\).
Transfer this last derivative to \(p_r\) under \(Q_B\).
The calculation is weak, justified by smoothing the twisted
closed form as in \S\ref{sec:hull} and passing to the limit
at fixed \(r\) using \eqref{eq:condcost}.

Centre \(Q_B\zeta+\frac12\lim_r Q_B\Omega(p_r,\eta)\)
by subtracting its mean and call the result \(w\).
Equation~\eqref{eq:curl} becomes
\[
                        \mathcal D_X w=\mathcal L Q_B\eta_X .
\]
Modulo \(\im\mathcal L\) the right side is zero and the
constant part of \(\mathcal D_X\) is nilpotent. Translates
of this class along the flow are bounded polynomials in
\(L^2\), hence constant. Ergodicity and centring place
\(w\) in \(\im\mathcal L\). Take a fixed linear lift \(v\)
with \(\mathcal L v=w\). Thus
\((D_X+\rho_X)v=Q_B\eta_X\bmod\ker\mathcal L\),
which proves the assertion about \(z Q_B\eta\).

\lead{The remaining part.}
The rows having a stationary primitive on \(D_B\) form
a subspace invariant under composition with \(R_g\) by
\eqref{eq:conditionalconj}. The same holds for
\(\mathcal Z\) by equivariance. If the intersection were
non-zero, a longest non-zero successive composition with
action matrices would give a non-zero row \(z\) in it
killing all \(\rho_X\). Take a primitive \(u\) of
\(zf\) on \(D_B\) with \(Q_Bu=0\).
By \eqref{eq:conditionalconj} the field
\(u+z c(g)-S_g u\) is \(D_B\)-invariant. Hence
\[
                        (1-Q_B)z c(g)=S_g u-u .
\]
Thus \(u+zv\) is a stationary primitive for \(zm=zc\)
on \(G\), contradicting minimality by \S\ref{sec:residuals}.
For complex rows take a non-zero real or imaginary part.
\end{proof}

\subsection{Separation of the passive forms}

From here on \(N\) is the minimal attained ideal chosen
in \S\ref{sec:hull}, with a gauge realising it. This
hypothesis is essential when we apply Lemma~\ref{le:short}.

\begin{prop}\label{pr:positive}
\index{positive definite form}
For every invariant \(A_*\supset R\) satisfying
\eqref{eq:traceass} one has \(T(A_*,V,A_*)=0\).
In particular all triples with two inputs in \(R\)
vanish. There is a \(d\in S\) for which \(B=B_d\)
is positive definite on \(V/R\).
\end{prop}
\begin{proof}
Take \(A'=B=A_*\) in Lemma~\ref{le:short}, so the
row space \(\mathcal Z\) is \(\mathcal H\) by definition.
Use the decomposition of \(\Omega\) following the table
in \S\ref{sec:trace}. By Proposition~\ref{pr:trace} and
\eqref{eq:firsttrace}, the spatial pair sums of powers are at most
\[
             \max(2t_0,t_0+1/2)<1 .
\]
Every row of \(\mathcal H\) has a stationary primitive
on \(D_{A_*}\) by Theorem~\ref{th:return} on the list
of Proposition~\ref{pr:trace}, which contains the full
spatial basis. Thus \(\mathcal H=0\). Taking
\(A_*=R\) and using Jacobi gives the assertion on triples.
Since \(T\ne0\), \(V/R\ne0\).

Suppose the linear space of \(B_d\)'s misses the open
positive definite cone. Separation from this cone gives
a non-zero positive semidefinite tensor \(Q\in\sym^2(V/R)\)
annihilating the space. The cone of such tensors together
with zero is closed and invariant under the group generated
by \(\exp(t\bar\rho_X)\), where the bar denotes the action
on \(V/R\). Indeed the space of forms is preserved under
congruence by invariance of \(S,T\).

We can arrange that the image of \(Q\) is fixed pointwise.
To see this take a longest product
\(\bar\rho_{X_k}\cdots\bar\rho_{X_1}\) non-zero on
\(\im Q\), allowing \(k=0\). On that subspace
\[
  \exp(t_k\bar\rho_{X_k})\cdots\exp(t_1\bar\rho_{X_1})
\]
has degree at most \(k\) with the indicated product
as coefficient of \(t_k\cdots t_1\). Choose \(t_i=c_i t\)
so that the leading coefficient is non-zero and denote
the resulting transformation by \(g(t)\).
Write \(Q\) as a sum of squares of a basis of its image.
The limit of \(t^{-2k}g(t)Qg(t)^t\) as \(t\to\infty\)
is a non-zero sum of squares, with image fixed since every
longer product vanishes on the original image.

Factor this limit again as a sum of squares of independent
vectors. Choose lifts \(i_a\in V\) and put
\(A_*=R+\sum_a\R i_a\), an invariant subspace.
Complete inner lifts of the \(i_a\) by a basis of
\(\dd_R\). This gives \eqref{eq:traceass} since
\(\sum_a T(i_a,i_a,S)=0\), with the terms from \(R\)
vanishing separately. Thus \(T(A_*,V,A_*)=0\).
Since \(S\subset A_*\), we have \(T(A_*,V,S)=0\).
Hence \(A_*\subset R\), a contradiction.
\end{proof}

\subsection{The second equation at equal lengths}

Set \(\bar V=V/R\), choose a section of this space in \(V\)
and use \(B\) to identify \(\bar V^*\) with \(\bar V\).
For \(i\in R\) define \(A_i\in\operatorname{End}(\bar V)\) by
\[
                        B(e,A_i v)=T(e,v,i).
\]
This descends in both variables by Proposition~\ref{pr:positive}.
Here \(A_i\) is indexed by a vector \(i\), with \(A_d=1\).
Every \(A_j\), \(j\in S\), is self-adjoint in \(B\).
Use \(Y\) henceforth in this section for any fixed letter
over \(d\), and set \(K=B^{-1}(k|_{\bar V})/r\) on the section.
All letters in a list at equal lengths are taken at exponent one.

\begin{lem}\label{le:equal}
On \(D_R\) the power infima of \(U\) and \(f\bmod C\)
are respectively at most \(s<1/3\) and \(2/3\).
On any equal-length inner list over \(R\) containing \(Y\)
we have
\begin{equation}\label{eq:equal}
                  D_I K\eqh A_i U,\qquad D_Y K\eqh U.
\end{equation}
On any equal-length inner list containing \(Y\), allowing
further letters even outside \(\dd_R\),
\begin{equation}\label{eq:exclude}
                        xU\eqh0\ \Longrightarrow\ x=0
                       \qquad (x\in \bar V^*\otimes\C).
\end{equation}
\end{lem}
\begin{proof}
On \(D_R\) write \(u\) for the power infimum of \(U\).
We already have \(f\bmod C:3/4\) by the undamped trace
argument for \(A_*=R\) in \S\ref{sec:trace}. Every
measured area in \eqref{eq:k} now contains a regular
factor by Proposition~\ref{pr:positive}. Thus on the
indicated equal-length lists \eqref{eq:k} gives
\eqref{eq:equal} first with high errors at every height
strictly above \(\max(0,u-1/4)\). Indeed the area costs
at most \(\max(1,u+3/4)+\) before division by \(r\),
including the incoming times fresh products.

Apply Lemma~\ref{le:monic} with distinguished letter
\(Y\) to \(D_I K=A_i D_YK\) for all remaining letters.
At characters vanishing on \(Y\) any non-zero frequency
forces \(K=0\). For any row of \(D_YK\) we may use the
fresh \(Y\) derivative of the same row of \(U\), at
every height above \(s\), since \(d\in S\). The ensuing
high tests and return on a spanning list give
\[
                       u\le\max(s,u-1/4),
                   \qquad\text{hence}\qquad u\le s<1/3 .
\]

For \(I:1\) over \(R\) and any inner \(J:2/3\) consider
\eqref{eq:k} for \(k_e\). The regular cost on this box is
at most \(\max(u,2t_0/3)<1/3\). With the other cost
at most one the area fits \(4/3\) by \eqref{eq:areas}.
In \(D_I^2 k_e\) and \(D_J^2 k_e\) the marked terms
use only fresh bounds, with costs \(1+u\) and \(4/3\)
respectively, since \(T(e,\cdot,i)\) is regular.
The two pure squares and the first \(J\) derivative
give high tests of \(T(e,f,j)\) above height \(2/3\).
Return on \(I\) and variation of \(e,j\) give the bound
for \(f\bmod C\). The area on equal-length lists over
\(R\) now has strict pair sum \(u+2/3<1\), so
Lemma~\ref{le:replacement} gives \eqref{eq:equal}
at zero. Repeating elimination with the fresh power
of each row on \(Y\) shows that its power infima on
\(Y,D_S,D_R\) are equal.

Finally suppose \(xU\eqh0\) on any list as in
\eqref{eq:exclude}. Theorem~\ref{th:return} gives a
primitive \(p_Y\) on the single flow \(Y\).
On a new full equal-length list for \(D_R\) containing
\(Y\) we therefore have \(D_Y(xU)=D_Y(p_Y[y])\eqh0\)
by transfer. Repeat the same elimination at height zero
on \(xD_YK\), using \eqref{eq:equal}. We obtain
\(xU\eqh0\) on this whole list, hence a primitive on
\(D_R\). Apply Lemma~\ref{le:short} with \(A'=V\)
and the inner subspace \(R\). Each pair uses a regular
row and a row modulo \(C\) by Proposition~\ref{pr:positive},
with strict power sum. The rows \(T(e,\cdot,d)\) span
the regular dual by definiteness. Thus \(x=0\).
\end{proof}

\subsection{Separation of eigenvalues}

\begin{prop}\label{pr:commute}
\index{passive form!commutation}
Each \(A_i\), \(i\in S\), commutes with every \(A_j\),
\(j\in R\). The passive forms are diagonal in a common
\(B\)-orthonormal basis, and \(\rho_X V\subset R\)
for every \(X\in\g\).
\end{prop}
\begin{proof}
Use an equal-length free list \(I,J,Y\) over \(i,j,d\),
allowing repeated images. In the formal left module generated
by the entries of \(K\), write \(I,J,Y\) also for the
unit derivatives and impose the relations
\[
                        IK=A_i YK,\qquad JK=A_j YK.
\]
Every homogeneous left consequence holds in high tests by
\eqref{eq:equal}. For \(\lambda\in\R\) let
\(P_\lambda=I-\lambda Y\). The space of elements killed
by some power of \(P_\lambda\) is a submodule. Indeed
commute a large power across any fixed word, using local
nilpotence of \(\ad_{P_\lambda}\) on the enveloping algebra.

Take a left eigenrow \(z\) of \(A_i\) for \(\lambda\).
Then \(P_\lambda zK=0\), so \(JzK\) lies in this submodule.
By self-adjointness decompose \(z A_j=\sum_\nu z_\nu\)
into left eigenrows of \(A_i\). Put \(v_\nu=z_\nu YK\).
Thus \(JzK=\sum_\nu v_\nu\), with each \(v_\nu\)
killed by a power of \(P_\nu\). If \(\nu\ne\lambda\),
\(v_\nu\) is also killed by a product of positive powers
of \(P_\mu\) with \(\mu\ne\nu\). Indeed write it as
\(JzK-\sum_{\mu\ne\nu}v_\mu\) and kill the summands
successively, using the submodule property for each
remaining term.

The two homogeneous operators so obtained on \(v_\nu\)
have common character zeros only where the frequencies
of \(I,Y\) both vanish. To control the \(J\) frequency
use \eqref{eq:monic} for \(v_\nu\) from \(JK=A_j YK\)
in the pair \(J,Y\) with distinguished letter \(Y\).
This is a formal consequence and so also holds on
the triple. Its symbol is a pure power of the \(J\)
frequency when the \(Y\) frequency is zero.
Lemma~\ref{le:char} gives \(v_\nu\eqh0\), hence
\(z_\nu U\eqh0\), which by \eqref{eq:exclude} forces
\(z_\nu=0\). Thus right multiplication by \(A_j\)
preserves every left eigenspace of \(A_i\).
This is the asserted commutation.

In a simultaneous orthonormal eigenbasis of the passive
matrices, put \(g(t)=\exp(t\bar\rho_X)\). The space
of passive forms is preserved by congruence and contains
the identity. Thus \(g(t)^t g(t)\) is diagonal. Its
diagonal entries are polynomials with product one by
unipotence. All are constant and equal to one at zero.
It follows that \(g(t)\) is orthogonal and unipotent,
hence the identity. Differentiation proves the result.
\end{proof}
\section{The scalar normal form}\label{sec:hessian}

We prove \eqref{eq:targetdiag} for the one invariant
scalar measurement \(q\). In particular we need that
each diagonal square occurs separately in the passive
family. Simultaneous diagonalisation alone leaves open
linear relations among the diagonal entries.

\subsection{The missing coordinate squares}

Write \(B_r(v,w)=T(v,w,r)\) on \(\bar V=V/R\) for
every \(r\in R\), without assuming symmetry. In a
\(B\)-orthonormal basis \(e_i\) as in
Proposition~\ref{pr:commute} let \(x_i\) be the dual
coordinates. Let \(H_0\) be the span of those \(e_h\)
for which there is \(s_h\in S\) with \(B_{s_h}=x_h^2\),
and \(L=H_0^\perp\). We use \(h\) as index of an
available square. Every \(B_r\) is block diagonal for
the splitting into \(L\) and the separate available
lines, by commutation with their projections.

If \(B_r|_L\) is symmetric then \(B_r\) is symmetric.
Jacobi gives \(T(r,V,V)=0\), hence \(r\in S\).
In particular
\begin{equation}\label{eq:noone}
   \{B_r|_L:r\in R\otimes\C\}
       \quad\text{contains no symmetric matrix of rank one}.
\end{equation}
Indeed any such matrix must be diagonal with a single
non-zero entry. Subtract the available squares to clear
the other block, rescale and take real parts. This
would give a further available coordinate square.

Fix a section of \(\bar V\) in \(V\). Suppose \(L\ne0\).
Use inner letters over a basis of \(L\) in that section,
a basis of \(R\), and \(P_h,Y\) over \(s_h,d\), allowing
duplicates. Write \(r_f\) for the \(R\) component of
\(f\) and put
\[
           b=B_{r_f}|_L,\qquad b_h=B_{r_f}(e_h,e_h).
\]
These exhaust the measured radical coordinates since
\(B_r=0\) implies \(r\in C\). Denote components of
\(U\) by \(U_i\). All letters of the chosen list have
exponent one. We use auxiliary lists for two initial
power bounds.

\lead{The \(b_h\) on the list.}
For each \(I\) on the list use a reader \(J\) over
\(e_h\) with exponents \(I:1,\ J:3/4\) in \eqref{eq:k}
for \(k_{e_h}\). The row \(T(e_h,\cdot,i)\) is regular,
since \(B_r(e_h,i)=0\) for \(i\) in the section of \(L\),
and two radical inputs give zero. The marked pure
squares therefore cost at most \(1+t_0,3/2\) by the
fresh bounds. The measured areas, including incoming
terms, cost at most \(1+t_0+\) by \eqref{eq:areas}.
The two pure squares and then the first \(J\) derivative
give high estimates of \(T(e_h,f,e_h)\) above height
\(3/4\). Return on \(I\) gives
\[
                         b_h:\quad 3/4
\]
since \(T(e_h,f,e_h)=-b_h\) plus a linear form in \(U\).
If the cost of \(U\) on the list is strictly below
\(1/3\), the same proof at \(J:2/3\) gives \(b_h:2/3\).
Indeed the regular cost on this new box is below \(1/3\)
since \((2/3)t_0<1/3\).

\lead{The \(b\) on \(P_h\).}
Take \(P_h:1,\ J:1/2\) with \(J\) over \(e'\in L\)
in the equation for \(k_e,\ e\in L\). On \(P_h\)
the marking is zero in this equation since
\(B_{s_h}(e,\cdot)=0\). The other marked pure square
costs one by the raw fresh estimate. The two area
entries have costs at most \(\max(s,t_0/2)<1/3\)
and \(2/3\) by Lemma~\ref{le:equal}. The pure squares
thus cost at most \(1+\). Read \(T(e,f,e')\) on \(J\)
and return on \(P_h\). As this row is \(-b(e,e')\)
plus a linear form in \(U\), we have
\[
                      b:\quad 1/2\quad\text{on each }P_h .
\]

\subsection{An ordered system}

Put \(m_3=M/r^2,\ K_h=k_{e_h}/r\). On the chosen list
consider the relations, with letters acting as unit
derivatives,
\begin{equation}\label{eq:local}
              JI m_3=-T(i,f,j),\qquad
              I K_h=T(e_h,f,i).
\end{equation}
The right sides are linear expressions in \(b,U\).
In the first, no \(b_h\) occurs since the markings
lie over \(L+R\). In the second, no \(b\) occurs either.
These are homogeneous relations with generator degrees
\(0,1,2\) for \(m_3,K_h,(b,U)\) respectively. Use as
coordinates of \(b\) a basis of the space in
\eqref{eq:noone}.

\lead{Error estimates.}
Suppose \(\sigma\le1,\ t\le t_0,\ v\le3/4\) are
upper bounds for the power infima of \(b,U_{H_0},(b_h)_h\)
on this list. The errors in \eqref{eq:local} satisfy
high square estimates at every height strictly above
\begin{equation}\label{eq:localgain}
              \max(0,\sigma+t_0-1,v+t-1) .
\end{equation}
If \(\sigma+t_0<1,\ v+t<1\), the relations hold with
\(\eqh\) at zero.

Indeed, in \eqref{eq:hessian} each area
\(T(f,\partial_J f,i)\) contains two regular entries
or one regular entry and one entry of \(b\). For the
term with \(r_f\) in the first slot use the skew part
of \(B_{r_f}\), which is supported on \(L\). For a
radical middle slot use the block of the last marking.
In \eqref{eq:k} for \(k_{e_h}\) the areas contain
two regular entries or \(b_h\) paired with \(U_h\).
Use \eqref{eq:areas} with division by \(r\), including
incoming terms. At strict sums the replacements of
Lemma~\ref{le:replacement} apply. The remaining fixed
fields have high square estimates.

In the differentiated braces of \eqref{eq:hessian}
the conversion to a unit derivative contributes \(r^{-1}\).
All linear terms in \(f\) multiplied by stationary fields,
including those in the actual first area with \(\tau\),
pass even at zero by Lemma~\ref{le:affine} applied to
the entire \(f/r\). This uses the equal lengths.
For the cubic area at least two inputs are regular.
With \(c=\max(\sigma,v,t_0)\), \eqref{eq:areas} bounds
its integral by \(1+c+\), since \(2t_0<1\). This includes
incoming terms by expanding at the base of the interval.
With the two factors \(r^{-1}\), one from the additional
differentiation and one from the length of integration,
the result suffices at every positive height and is strict
at zero when \(c<1\). This proves the estimates.

\lead{The character test.}
Use \(P_h\) as distinguished letters in Lemma~\ref{le:monic}.
At a non-zero complex character with their frequencies
zero, \(P_h K_h=U_h\) gives \(U_{H_0}=0\).
If any frequency on a letter over \(R\) is non-zero,
the pure square of this letter kills \(m_3\) since
\(T(R,V,R)=0\). Otherwise the frequency of \(Y\)
is zero. In either case \(YI m_3=-B(i,U)\) for
\(i\in L\) gives \(U_L=0\). The \(L,L\) equations
then give \(b\) as \(m_3\) times the symmetric square
of the frequency vector there. By \eqref{eq:noone}
this forces \(m_3=b=0\) also when the frequencies
over \(R\) all vanish. The first derivatives of the
\(K_h\) now imply \(K_h=0\). This proves the required
symbol condition.

\lead{Elimination.}
Start with \(\sigma=1,\ v=3/4,\ t=t_0<1/2\).
The threshold \eqref{eq:localgain} is strictly below
\(1/2\). The fresh \(P_h\) powers for \(b\) and
Lemma~\ref{le:monic} give high estimates for each
of its entries at every height above \(1/2\), hence
\(\sigma=1/2\) is allowed by return. The threshold
is now strictly below \(1/4\). Apply the same argument
to every row of \(U\), with fresh bounds \(s\) on
the \(P_h\). This gives
\[
           U:\quad\max(s,1/4)<1/3\quad\text{on the list}.
\]
Thus we can use the second reading of the \(b_h\)
with \(v=2/3\), and \eqref{eq:local} holds with
\(\eqh\) at zero. If \(H_0=0\) there are no distinguished
letters and the character test applies directly.

For \(i\) a basis direction of \(L\) we have in the
formal system
\[
               P_h I m_3=0,\qquad Y I m_3=-B(i,U).
\]
Commute large powers of \(P_h\) across \(Y\) to see
that they kill \(B(i,U)\) by finite nilpotence.
This time Lemma~\ref{le:monic} gives
\(B(i,U)\eqh0\) at zero, contradicting
\eqref{eq:exclude} on this list. Thus \(L=0\).
Every \(B_r\) is diagonal, so \(R=S\) by Jacobi.
The passive family consists of all diagonal matrices,
with \(s_i\) giving the separate squares.

\subsection{The tensor on the section}

\begin{thm}\label{th:diag}
\index{scalar normal form}\index{ordered Hessian}
The scalar tensor satisfies \eqref{eq:targetdiag}.
\end{thm}
\begin{proof}
It remains to change section so that \(T\) on three
section vectors vanishes. Fix an index \(i\). Take
\(I\) over \(e_i\), the letters \(P_j\) over \(s_j\)
for \(j\ne i\), and \(Y\) over \(d\), at equal lengths.
Retaining the second equations with \(h\ne i\) gives
\begin{equation}\label{eq:pure}
       I K_h=\sum_{j\ne i} T(e_h,e_j,e_i)U_j,\qquad
       P_j K_h=\delta_{jh} U_h,\qquad YK_h=U_h .
\end{equation}
The first expression kills \(R\) by diagonality and
kills \(e_i\) by skewness. All these relations close
on \(K_h,U_h\) with \(h\ne i\). The first reading of
\(b_h\) at \(3/4\) remains valid for these \(h\) since
the marked rows on the list are regular. Their areas
use only regular pairs and \(b_h,U_h\). Therefore the
positive threshold for \eqref{eq:pure} is at most
\(\max(0,3/4+t_0-1)<1/4\), independently of \(b_i\).

At a character with zero \(P_j\) frequencies we have
\(U_j=0\) for \(j\ne i\), so any non-zero remaining
frequency forces \(K_h=0\). As before Lemma~\ref{le:monic}
and return give \(U_h:\max(s,1/4)<1/3\) for \(h\ne i\).
Read their \(b_h\) again at \(2/3\). On the original
letters the marked rows involve only these improved
\(U_h\)'s. On the auxiliary reader use the raw fresh
bound. Every area has either two regular entries at
cost \(t_0\) each or \(b_h,U_h\) with costs at most
one and strictly below \(1/3\), respectively, since
\((2/3)t_0<1/3\). Thus the pure squares cost at most
\(4/3+\), and this gives \(b_h:2/3\) by return. Now
\eqref{eq:pure} holds with \(\eqh\) at zero.

Take three distinct indices \(i,h,j\).
Since \(P_j K_h=0\) in the formal module, a high
power of \(P_j\) kills \(I K_h\). It also kills
\(U_l=YK_l\) for every \(l\ne i,j\). If the coefficient
\(T(e_h,e_j,e_i)\) were non-zero, a high power of
\(P_j\) would therefore kill \(U_j\) by \eqref{eq:pure}.
Every other distinguished letter already has such a
power on \(U_j=YK_j\). Hence \(U_j\eqh0\) at zero
by Lemma~\ref{le:monic}, contradicting \eqref{eq:exclude}.
This removes every term on three distinct indices.

Keep the original lifts for a moment and put
\(p_i=T(e_i,e_i,\cdot)\). Then \(p_i(s_j)=\delta_{ij}\).
On the section we have
\[
       T(e_i,e_j,e_k)=\delta_{ij}p_i(e_k)-\delta_{ik}p_i(e_j).
\]
Indeed only repeated indices remain to be checked, and
there the formula follows by skewness. For \(s\in S\),
diagonality gives \(T(e_i,v,s)=x_i(v)p_i(s)\).
Thus \(T(e_i,\cdot,\cdot)=x_i\wedge p_i\) on all of \(V\).
Since \(R=S\) kills the first slot, we obtain
\[
                 T=\sum_i x_i\otimes(x_i\wedge p_i).
\]
The \(p_i\) separate \(S/C\), since their values on \(s\)
are the diagonal entries of \(B_s\). They are therefore
dual to the basis \(s_j\bmod C\). To make them vanish on
the section take \(e'_j=e_j-\sum_i p_i(e_j)s_i\).
Finally \(\rho_X V\subset S\) by Proposition~\ref{pr:commute}.
The coordinates can depend on \(q\).
\end{proof}
\section{The class of the discrepancy ideal}\label{sec:heat}

An actual bracket of two lifts can have a third component even when its
second component vanishes. We prove that every invariant third functional
must detect such a component on the stable space, after allowing for
changes of section. This gives the bound on the class of the discrepancy
ideal. As in \S\ref{sec:trace}, a single time derivative has the
scale of the spatial trace. Here the time letter has a non-zero
first marking. A commutator of two short letters will allow us
to remove the resulting drift.

We return to the stable power residual \(E\) of
\eqref{eq:chain}. We know
\[
  E\subset C_3\subset C,\qquad
  [\h,\wt E]\subset N_2,\qquad [\wt E,N_2]\subset N_4 .
\]
Indeed \(E\subset V_1\subset V^\rho\) by
Lemma~\ref{le:conj}, \(A\) is onto
modulo \(N_2\), and \(C_3\) kills the full triple tensor.
The following assertion is about an actual second bracket
observed in the third component.

\begin{prop}\label{pr:pair}
\index{heat equation}\index{stable subspace}
Let \(N\) be the least attained ideal. For a non-zero
invariant row \(q\) on \(Z_3\), no choice
of sections makes the alternating form
\(\tau(v,w)=q\pr_3[v^\sharp,w^\sharp]\)
vanish on \(E\times E\).
\end{prop}

We prove the proposition by contradiction, assuming
\(\tau(E,E)=0\) until the last subsection.
The idea is to select one letter of length \(r^2\)
whose third equation can be combined with a sum of
second derivatives on letters of length \(r\).
There are two cases according to how this letter pairs
with the hidden coordinates \(C\). In one case a mixed
derivative already gives a stationary primitive. In
the other we remove a linear term in the second increment
and descend to a heat equation at height two.

\subsection{The alternating form on the passive space}

Use Theorem~\ref{th:diag}. Write
\[
 \begin{gathered}
 V=X_0\oplus S_0\oplus C,\quad S=S_0\oplus C,\quad
 X_0=\spanlin(e_i),\quad S_0=\spanlin(s_i),\\
 f=g+c,\quad g=\sum_i(u_i e_i+v_i s_i),\quad c\in C .
 \end{gathered}
\]
Here \(u_i=x_i f,\ v_i=p_i f\). The powers of \(u\)
on \(D,D_S\) are \(t_0<1/2,\ s<1/3\), and \(v:2/3\)
on \(D_S\). In addition
\begin{equation}\label{eq:hiddenpowers}
                 u:1/4,\qquad v:1/2\quad\text{on }D_C .
\end{equation}
Use \eqref{eq:k} for \(k_{e_i}\) on a letter over \(C\)
at one with auxiliaries over \(e_i,s_i\) at \(1/2,3/4\)
respectively. The first marking in the equation vanishes
on the original letter. The auxiliary marked pure squares
cost at most one and \((3/4)(1+s)<1\). The area uses the
pair \(u_i,v_i\) with sum at most
\(\max(s,t_0/2)+2/3<1\). Thus the pure squares have
cost \(1+\). Read the two auxiliary first derivatives
for \(-v_i,u_i\) and return on the original letter to
get \eqref{eq:hiddenpowers}.

Put \(U_0=L(S)\subset C\). We claim
\begin{equation}\label{eq:isotropic}
 \tau(U_0,U_0)=0,\qquad
 L(S\cap U_0^{\perp_\tau})\subset C\cap S^{\perp_\tau}.
\end{equation}
On letters over \(S\) of exponents at most one, the
equation \eqref{eq:M} is the alternating comparison
for \(\tau\) up to errors of integrated cost strictly
below two. Indeed \(k_i=0\) for \(i\in S\).
The marked quadratic has cost at most \(1+2s\), the
second velocity or marking against \(f\) at most \(1+s\),
and the cubic integral at most
\(\max(2s+2/3,1+2/3)+\) by \eqref{eq:areas}.
Consequently for \(A'\subset B'\subset S\) we have
\begin{equation}\label{eq:altpassive}
 \tau(L(A'),A'+L(B'))=0
       \ \Longrightarrow\
 \tau(L(A'),B')=\tau(A',L(B'))=0 .
\end{equation}
This is the proof of Lemma~\ref{le:transport} with
\(\tau\) and \(M\) replacing \(l\beta\) and \(lK_2\),
taking \(3\epsilon/2\) smaller than the fixed error gap.

Let \(A_j=L^j(S)\), decreasing to \(E\) since
\(E\subset S\) and \(L(E)=E\). First apply
\eqref{eq:altpassive} to \(E\subset A_j\) in
decreasing order of \(j\). Starting at the stable
tail, \(\tau(E,E+A_{j+1})=0\) gives \(\tau(E,A_j)=0\).
Thus \(\tau(E,S)=0\). Now use \(A_j\subset S\)
in decreasing order down to \(j=1\). Since \(A_j\subset U_0\),
the premise is \(\tau(A_{j+1},U_0)=0\), and we obtain
\(\tau(A_j,U_0)=0\). This gives the first assertion of
\eqref{eq:isotropic}. For the second take
\(A'=S\cap U_0^{\perp_\tau}\), \(B'=S\), using
\(L(A')\subset U_0\).

\subsection{Choice of letters and sections}

Write \(C=H_c\oplus C_0\) with
\(C_0=\rad(\tau|_{C\times C})\) and symplectic form
\(\omega=\tau|_{H_c\times H_c}\). Change the \(s_i\)
by elements of \(H_c\) so that \(\tau(S_0,H_c)=0\).
Next change the lifts to \(N\) by second components
to arrange \(\tau(X_0,V)=0\). Indeed
\(\im\psi=S^\perp\). Adding a second component \(w(t)\)
to each lift of \(t\) adds
\(\psi(w(t))(l)-\psi(w(l))(t)\) to \(\tau(l,t)\).
Choose \(w|_S\) to cancel the \(X_0,S\) block, and
\(w|_{X_0}\) using half the alternating discrepancy
on \(X_0^2\). This leaves \(\tau|_{S^2}\) unchanged.
The forms \(x_i,p_i\) and the normal form are unchanged.

Let \(p_c=\pr_{H_c}c,\ h_c=(\tau(c,s_i))_i\).
On letters of marking \(y\in S\cap U_0^{\perp_\tau}\)
both \(p_c,h_c\) have a strict subunit power. This follows
from \eqref{eq:isotropic} for \(\tau(f,S)\), since the
contribution of \(g\) is already subunit. The space
\(L_0=\pr_{H_c}U_0\) is isotropic for \(\omega\).
Choose any complement \(Q_c\) to \(L_0\) in \(H_c\) and split
\[
                  p_c=p_-+p_+\in L_0\oplus Q_c .
\]
Each pair in the \(\omega\) area involves a plus coordinate.
Take lists \(J_+\) and \(J_-\) over bases of
\(L_0^{\perp_\omega}\) and \(Q_c^{\perp_\omega}\), respectively.
The values \(\tau(c,j_\pm)\) measure \(p_\pm\)
respectively, up to invertible linear changes, since the
two symplectic orthogonals annihilate exactly \(L_0\)
and \(Q_c\).
On \(J_+\) both components have a strict subunit power
by the preceding argument. On \(J_-\) this holds for
\(p_+\) since \(L(S)=U_0\). Empty lists are omitted.

Choose a letter \(Y\) with marking \(y_*\) in one of
the following two ways.
\begin{enumerate}[label=\textnormal{(\roman*)}]
 \item If possible take \(0\ne y_*=y\in S_0\) with
 \(\tau(C,y)=0\).
 \item Otherwise the pairing \(C_0\to S_0^*\) is onto
 since \(\tau(S_0,H_c)=0\). Choose \(y_*=z\in C_0\)
 with \(\tau(g,z)=-\sum_i v_i\).
\end{enumerate}
Then \(\tau(C,y_*)=0\) in both cases. In particular
\(p_c,h_c\) have strict subunit powers on \(Y\).
Choose \(\gamma<1\) bounding these powers and the strict
powers just obtained on the \(J_\pm\).
Use \(X_i\) over \(e_i\) and a single short letter
\(P\) over the definite direction \(d\) of
Lemma~\ref{le:equal}. We have \(p_i(d)=1\) for all \(i\)
by the choice of orthonormal basis, unaffected by changes
in \(C\). Keep \(Y,J_\pm\) as above. We only need a
primitive on this list, which need not generate \(D\).

\subsection{Comparison on the selected list}

For this section only, use the reference sending each
free generator with first marking \(i\) to \(i^\sharp\)
with zero higher markings. We will not need \(k_e\)
to descend to \(D\) in this argument. Its rebase law
\eqref{eq:rebase} on the free group suffices, with
\(x\) the free reference first marking. The action
there factors through \(D\). Put
\[
                 M_* = M-\tau(c,g)/2
\]
for the new comparison, and denote the stationary second
and scalar third velocities in the chosen sections by
\(G_{2,I}, G_{3,I}\). In physical derivatives we have
\begin{align}
 \partial_I M_*={}&-k_i+G_{3,I}+\tau(g,i)+\tau(c,i)
       +\tau(g,\partial_I g/2+\partial_I c)
       +\omega(p_c,\partial_I p_c)/2\notag\\
       &+\psi(G_{2,I})(g)+T(g,g,i/2+\partial_I g/3),
                                                 \label{eq:heatM}\\
 \partial_I k_j={}&\psi(G_{2,I})(j)+T(j,g,i+\partial_I g/2).
                                                 \label{eq:heatk}
\end{align}
Indeed \eqref{eq:k}--\eqref{eq:M} apply on this free
group. The subtraction makes the cross area
\(+\tau(g,\partial_I c)\). In particular only the rows
\(h_c\) of \(c\) occur in this cross area. The normal form and
\eqref{eq:hessian} give the two identities
\begin{align}
 -\partial_J k_i+\tfrac12\partial_J T(g,g,i)
        &=-\psi(G_{2,J})(i)-T(i,g,j)+T(g,\partial_J g,i),
                                                   \label{eq:heatorder}\\
 u_l^2\,dv_l-u_lv_l\,du_l
        &=\tfrac32 u_l^2\,dv_l-\tfrac12 d(u_l^2v_l).
                                                   \label{eq:cubic}
\end{align}
Thus the cubic integral in \eqref{eq:heatM} can be
estimated with two undifferentiated regular factors.

\subsection{One choice of lengths}

Fix a rational \(0<\delta<1/40\) with
\((1+\delta)\gamma<1-2\delta\). For \(0\le t<2-2\delta\)
put
\begin{equation}\label{eq:upper}
 \begin{split}
 B&=2+t,\qquad b_+=1+t/2+\delta,\quad b_-=1+t/2-\delta/2,\\
 &\hspace{8mm} Y:2,\qquad J_\pm:b_\pm,\qquad X_i,P:1 .
 \end{split}
\end{equation}
For a family of first rows \(F\), let \([F]_t\) be
the maximum of the physical flow power infima times
the indicated exponents. This bounds the box cost up to
arbitrarily small losses. In (i) let \(m_*\) be the largest
cost on \(Y:2\) of the supported \(u_i\), meaning those
with \(p_i(y)\ne0\). Thus \(m_*\le2s<2/3\).
Take the \emph{smallest} \(t_*\) satisfying
\begin{equation}\label{eq:budget}
   [g]_t\le t,\qquad [p_\pm]_t\le B-b_\pm,\qquad
                   t\ge\max(1,2m_*)\quad\text{in (i) only},
\end{equation}
where the first two bounds are imposed in both cases.

Indeed the \(p_\pm\) constraints on \(J_\pm\) are
always strict. Use
\[
           b_+\gamma<B-b_+,\qquad b_-<B-b_- ,
\]
using the raw length only for \(p_-\) on \(J_-\).
On the other letters \(p_\pm\) cost at most
\(\max(1,2\gamma)\). For \(g\) use \(4/3\) on \(Y\),
one on the short letters, and \(b_\pm/2<1\) on
\(J_\pm\) by \eqref{eq:hiddenpowers}. All inequalities
therefore hold close to the upper endpoint. They
are closed and persist as \(t\) increases, since
each flow cost in \([g]_t\) has slope at most \(1/4\).
At \(t_*\) at least one bound is attained, allowing
the lower limit zero in (ii).

We use rational \(t\ge t_*\) arbitrarily close to \(t_*\).
On the whole list
\begin{equation}\label{eq:uppercost}
   u:\bar u<2/3,\quad v:t,\quad
      p_\pm:B-b_\pm,\quad h_c:\bar h<2 .
\end{equation}
For \(u\) use \(t_0<1/2\) on short letters,
\(2s<2/3\) on \(Y\) and \(b_\pm/4<1/2\) on the
auxiliaries. In (ii) we even have \(\bar u\le1/2\)
by \eqref{eq:hiddenpowers} on \(Y\). In (i) the
supported \(u_i\) cost at most \(t/2\), strictly less
if \(2m_*<t\). For \(h_c\) use the gain on \(Y\) and
raw lengths elsewhere.

\lead{How an improvement contradicts minimality of \(t_*\).}
For height \(B'\) put \(M_{B'}=r^{-B'}M_*\).
Write \(L,L'\) for the \(X_i,P\) with markings \(l,l'\).
The readings we need, with errors estimated below, are
\begin{align}
 D_{L'}D_L M_{B'} &\sim -r^{2-B'}T(l,g,l'),&&
                                                \label{eq:upspace}\\
 D_{J_\pm}M_{B'}&\sim r^{b_\pm-B'}\tau(c,j_\pm),&
             D_{J_\pm}^2 M_{B'}&\sim0 .\label{eq:upaux}
\end{align}
The \(X_i\) squares and the orders \(D_P D_{X_i}\)
read \(v_i,-u_i\). The auxiliaries read \(p_\pm\).
Suppose one of the first two bounds of \eqref{eq:budget}
is attained at \(t_*>0\). If these relations and
\(M_{B'}\eqh0\) hold in high tests at \(B'=B-\epsilon\)
for a fixed sufficiently small \(\epsilon>0\), we have
a contradiction. Indeed choose an attaining coordinate
on an attaining flow of exponent \(a(t)\), with physical
power infimum \(\sigma\). Its target cost is
\(c(t)=t\) or \(B-b_\pm\). For \(0\le t-t_*<\epsilon/2\)
we have
\[
         0<c(t)-\epsilon<c(t_*)=a(t_*)\sigma
                         \le a(t)\sigma\le a(t).
\]
The reading returns on that flow by Theorem~\ref{th:return}
and improves \(\sigma\). This only uses a uniform gap
in exponents. Constants may depend on the chosen rational \(t\).

\subsection{Common estimates including the endpoints}

The lower value \(t_{\min}\) is one in (i) and zero in
(ii). Put \(B_{\min}=2+t_{\min}\). When \(t_*=t_{\min}\)
take \(t=t_*\) exactly. We will estimate errors before
division by \(r^{B'}\). We require a strict gap at \(B\)
when \(t_*>t_{\min}\), persisting for \(t\) close to \(t_*\).
At \(t_*=t_{\min}\) we require high square estimates after
division by \(r^B\). Call an error satisfying the required
bound negligible. It remains so under unit differentiation.

Here is one rule for both endpoints. Suppose a stationary
based interval integral on a letter of exponent \(a\)
has prefactor \(r^b\) with \(a+b\le B_{\min}\), and
bounded moments on physical unit intervals. Suppose its
fresh split defects and the errors of adding incoming
values, including the prefactor, have a strict gap below
\(B\), with fresh bounds also at smaller scales. Then
the integral is negligible in the weak equations.
If \(a+b<B\), bisect down to unit intervals. For example
a physical split exponent \(s\) costs at most
\(b+\max(a,as)+\) by this procedure. In case of equality
\(a+b=B\), the fresh split exponent is strictly below
one. Lemma~\ref{le:replacement} replaces the integral
by that of a shifted fixed field with a strict error.
After normalisation the resulting density is covered
by \eqref{eq:transfer}. A shifted fixed field at height
at most \(B_{\min}\) is likewise negligible.

\lead{Areas and the cubic.}
On any letter the three alternating areas in
\eqref{eq:heatM} have the following pair sums, including
incoming times fresh products,
\[
 \begin{array}{c|c}
  \omega(p_c,dp_c)& B-\delta/2\\
  v\,dh_c& t+\bar h\\
  v\,dv& 2t
 \end{array}
\]
all strictly below \(B\). For the first area each pair
uses a plus coordinate. The mixed sum is \(B-\delta/2\)
and two plus inputs cost \(B-2\delta\). This explains
the different auxiliary lengths. Apply the rule with
\(a\le2,\ b=0\).

Take \(\bar u\le t\) in \eqref{eq:uppercost}, using
\eqref{eq:budget}. The second velocity against \(g\)
and the cubic integral together cost at most
\begin{equation}\label{eq:heatcubic}
                 \max(a+\bar u,2\bar u+t)+ .
\end{equation}
Indeed use \eqref{eq:cubic} and \eqref{eq:areas},
with two undifferentiated \(u\)'s. An incoming \(u\)
times a fresh area costs at most
\(\bar u+\max(a,\bar u+t)+\), as required.
This is strict below \(B\) for \(a<2\), and also on
\(Y\) if \(t\ge1\) since \(\bar u<2/3\).
We treat \(Y\) for \(t<1\) separately.

\lead{The auxiliary and short letters.}
On \(J_\pm\) the terms with \(k\) and the marked
quadratic vanish, and \(\tau(g,j_\pm)=0\). The extra
unit derivative on the retained term in \eqref{eq:upaux}
removes the incoming constant and leaves cost at most
\(b_+(1+\gamma)\) or \(2b_-\), both strictly below \(B\).

In the short Hessians the differentiated linear markings
and second velocity are shifted fixed fields at height two.
By \eqref{eq:heatorder} the remaining ordered areas use
\(u_i\,du_i\) or \(-u_i\,dv_i\) with an extra short
factor. The pair sums are at most
\(\bar u+t<1+t=B-1\). Apply the rule with \(a=b=1\).
Thus \eqref{eq:upspace}--\eqref{eq:upaux} hold with
negligible errors.

\subsection{The time equation in case (i)}

We have \(k_{y_*}=\tau(c,y_*)=0\) on \(Y\). Consider
\begin{align}
  D_Y M_{B'}&\sim r^{2-B'}\tau(g,y),&&\label{eq:uptime}\\
  D_L^3 M_{B'}&\sim0,&
  D_YD_{X_i}M_{B'}&\sim-r^{3-B'}p_i(y)u_i .
                                                   \label{eq:upmixed}
\end{align}
The extra derivative on the short principal term gives
a shifted field at height three. In the mixed order the
remaining area is \(-u_i\,dv_i\) on \(Y\), with one
extra short length. The pair sum has the same strict
bound as before, now with \(a=2,b=1\). Here we have
\(B_{\min}=3\) as needed. The fixed second velocity term
is again a shifted field at height three.

All errors are negligible except possibly the marked
quadratic on \(Y\). Its cost is at most
\(2+2\max(m_*,t_0,b_+/4)\) up to losses, by the supported
row bounds on the full box. The last two entries in this
maximum are strictly below \(1/2\).
Suppose \(2m_*=t_*\). At \(B'=B+\epsilon\)
all errors are strict for any small \(\epsilon>0\).
Combine the time equation and pure \(X_i\) squares to
eliminate the linear form \(\tau(g,y)\) in \(v\).
The resulting equation and the pure powers on all letters
other than \(Y\) have no common non-zero character. Give
\(Y\) formal degree two and the others degree one.
Lemma~\ref{le:char} gives \(M_{B'}\eqh0\).
For an attaining supported index the mixed reading
returns on \(Y\) at cost \(t-1+\epsilon\), positive
and strictly below \(m_*\) for small \(\epsilon\) and
\(t\) close to \(t_*\), since \(1/2\le m_*<2/3\).
This contradiction gives \(2m_*<t_*\), so the marked
quadratic is negligible too.

\subsection{The time equation in case (ii)}
\index{drift}

Here \(y_*=z\in C\). The marked quadratic vanishes,
and again \(k_{y_*}=\tau(c,y_*)=0\). We claim
\begin{equation}\label{eq:drifttime}
           D_Y M_{B'}\sim r^{2-B'}
               \Big(-\sum_i v_i+\sum_i\beta_i u_i\Big)
\end{equation}
with negligible error, where the fields \(\beta_i\)
are invariant under the list, fixed across scales and
satisfy \eqref{eq:poly}. For \(t_*\ge1\) take \(\beta_i=0\)
using \eqref{eq:heatcubic} and \(\tau(g,z)=-\sum_i v_i\).

Suppose \(t_*<1\), taking \(t<1\) as well.
We first obtain a drift, including when \(t=0\).
All pure powers in
\eqref{eq:upspace}--\eqref{eq:upaux}, using the short
squares, and \(D_Y M_*\) have weak cost at most \(B+\)
before division. Indeed the preceding bounds now allow
equality, the marked quadratic on \(Y\) is zero, and
\eqref{eq:heatcubic} there costs at most
\(\max(2+t,3t)+\). Thus the pure powers alone give
\(M_{B+\epsilon}\eqh0\) by Lemma~\ref{le:char}.
In \(D_{X_i}M_*+r k_{e_i}\) the same cost \(B+\)
applies. The marked quadratic costs at most \(1+2t\),
and \(\tau(c,e_i)=0\). Hence \(k_{e_i}\) has high
estimates above height \(1+t\).

Its old box cost is at most \(2+\) by \eqref{eq:heatk}
and \eqref{eq:areas}, since only short letters have
non-zero markings modulo \(C\). The defect in
\eqref{eq:rebase} costs at most \(1+t\) up to losses
on two boxes. Here \(Y\) has non-zero first marking,
in contrast to the derived letter in \S\ref{sec:trace}.
Apply Lemma~\ref{le:drift} with the identity projection
of this free group and its action through \(D\), at
height \(2-(1-t)/2\).
This supplies list-invariant variables \(\beta_i\)
with \eqref{eq:poly} such that
\begin{equation}\label{eq:heatslope}
 k_{e_i}(\exp(lY))
      =l\beta_i+O_p\big((1+|l|)^{1-\epsilon'}\big),
                   \qquad \epsilon'=(1-t)/4 .
\end{equation}
Here \(Y\) is the free letter with zero second marking.
The exponent gain stays positive as \(t\downarrow t_*\).
On each fixed rational list the drift is independent of
the dyadic radius. Its value and the constants in the
estimates need not be uniform over the nearby lists.

On the \(Y\) flow consider the based integral
\[
  \mathcal I=\int
  \left(\psi(G_{2,Y})(g)+T(g,g,\partial_Yg)/3
                             -\sum_i\beta_i u_i\right).
\]
Since \(z\in C\), \eqref{eq:Einc} and invariance
of the \(\beta_i\)'s give its exact concatenation
defect on two successive intervals. With \(g_0\)
the left increment, \(b\) the shifted right increment
and \(l\) the length of the right interval, it is
\begin{equation}\label{eq:heatdefect}
 \tfrac13 T(g_0,g_0,b)+\tfrac16 T(b,g_0,b)
       +\sum_i x_i(g_0)\big(k_{e_i}^{\rm right}-l\beta_i\big).
\end{equation}
Here \(k^{\rm right}\) includes the stationary shift.
In particular the drift is subtracted on the right
piece. The costs of the fresh split and incoming errors are at most
\[
                    \max(3t,t+2-2\epsilon')+< B .
\]
Indeed use the box bound \(t\) for \(g\) and
\eqref{eq:heatslope} on the right interval. The corresponding
fresh physical powers are \(3t/2\) and \(t/2+1-\epsilon'\)
up to losses, at every smaller radius. The rule with \(a=2\),
\(b=0\) applies also when \(t=0\). This proves
\eqref{eq:drifttime}.

\subsection{Closing both cases}

Use \(B'=B-\epsilon\) for sufficiently small fixed
\(\epsilon>0\) above the lower value \(t_{\min}\),
and \(B'=B\) at that value. The negligible errors give
high square estimates at this height. In case (i) use
the same character test as before, now at \(B'\).
In case (ii) combine \eqref{eq:drifttime} with the pure
\(X_i\) squares and the orders \(D_P D_{X_i},D_{X_i}D_P\).
The latter read \(-r^{2-B'}u_i\) and zero respectively.
This gives
\begin{equation}\label{eq:heat2}
  \Big(D_Y-\sum_i\beta_i[D_{X_i},D_P]
                     +\sum_i D_{X_i}^2\Big) M_{B'}\eqh0 .
\end{equation}
Apply Lemma~\ref{co:time} with spatial letters \(X_i\) and
the pure squares on \(P,J_\pm\) from
\eqref{eq:upspace}--\eqref{eq:upaux}. Indeed the \(P\) square
has leading term zero since \(d\in S\) and \(T(d,g,d)=0\).
Both letters in each bracket have weight one by
\eqref{eq:upper}. On this fixed
list the \(\beta_i\) are independent of the free variable
and of the scale, with \eqref{eq:poly}. As in \S\ref{sec:trace},
the polynomial moment bounds on \(M_*\) give temperedness
of fixed order.

We have \(M_{B'}\eqh0\) in both cases. If \(t_*>t_{\min}\),
one of the first two bounds of \eqref{eq:budget} must be
attained, since the extra equality \(2m_*=t_*\) in (i)
was excluded. The improving return already proved after
\eqref{eq:upaux} gives a contradiction. All strict margins
persist for \(t\) close to \(t_*\), including the drift
margin \(\epsilon'\) when used.

It remains to take \(t=t_*=t_{\min}\). In (i) read
\(D_YD_{X_i}\) for a supported index at height three
by \eqref{eq:upmixed}. In (ii) read \(D_P D_{X_i}\)
for any index at height two. Either gives \(u_i\eqh0\)
without division. By Theorem~\ref{th:return} the row
\(x_i f\) has a stationary primitive with \eqref{eq:poly}
on the generated subgroup. Restrict its equation to the
single flow \(P\) at exponent one. The increment is a
shifted fixed field minus its initial value, so transfer
gives \(x_i U\eqh0\) there. This contradicts
\eqref{eq:exclude} since \(x_i\ne0\) on \(V/R\).
This proves Proposition~\ref{pr:pair}.

\subsection{Spanning the third component}

\begin{thm}\label{th:class}
\index{discrepancy ideal!class}\index{centrality}
For a minimal attained ideal \(N\) one has
\[
  N_3\subset[\wt E,\wt E],\qquad
             [\h,N_3]=0,\qquad N_4=0 .
\]
\end{thm}
\begin{proof}
Let \(Z'\) be the image of
\([\wt E,\wt E]\cap N_3\) in \(Z_3\). It is fixed
pointwise by the ambient action, since
\([\h,\wt E]\subset N_2,\ [\wt E,N_2]\subset N_4\).
If \(Z'\ne Z_3\), nilpotence on \(Z_3/Z'\) gives
a non-zero invariant row \(q\) killing \(Z'\).
For this \(q\) the alternating pair on \(E^2\)
factors through \(\beta(E,E)\). Indeed a sum of
actual brackets of lifts with total second component
zero belongs to the defining intersection. Extend the
resulting scalar functional from \(\beta(E,E)\) to
\(W\). Changing the second section by this functional
times a third vector of \(q\)-value one makes
\(\tau(E,E)=0\), contrary to Proposition~\ref{pr:pair}.
Thus \(Z'=Z_3\) and \([\h,N_3]\subset N_4\).

Bracket representatives of \(Z'\) with lifts of \(V\)
and project to \(N_4/N_5\). For the selected first
lifts this gives zero by \(T_4(V,E,E)=0\) in
Theorem~\ref{th:detect}, whose extra premises follow
from \eqref{eq:fourentry} and \(E\subset C_3\).
A change by a second component in either lift over
\(E\) changes their bracket only in \(N_4\) because
\([\wt E,N_2]\subset N_4\). Bracketing once more sends
that change to \(N_5\). Thus \(N_4=N_5\), which by
nilpotence gives \(N_4=0\). The other assertions
follow from the statements modulo \(N_4\).
\end{proof}
\route{Part IV. The linear correction}
\section{A common first kernel}\label{sec:kernel}

Up to this point each scalar functional could have its own first kernel.
Centrality now lets us vary the functional. A rectangle with commuting
sides shows that a generic choice already detects the full quotient we
need. In particular the quotient on which we estimate the first
error will be the same for a whole basis of third functionals.
This is what allows us to test a single vector-valued correction
on cycles in \S\ref{sec:lift}.

Assume \(N_3\ne0\) as before. By Theorem~\ref{th:class}
we can now use
\[
           J=N_2,\qquad Z=N_3,\qquad W=J/Z,
           \qquad [J,J]=[\h,Z]=0 .
\]
Thus every non-zero \(q\in Z^*\) satisfies the invariance
hypothesis. Use subscripts \(q\) to distinguish the
resulting tensors, kernels and pairings. We refer to the
non-empty real Zariski open set \(\mathcal O\) where
\(T_q\) has maximal rank in its first slot. We shall
use only the constancy of this rank on \(\mathcal O\).

\begin{thm}\label{th:common}
\index{common kernel}
\notation{O}{\mathcal{O}}{generic functionals}
\notation{J}{J=N_2}{correction space}
All \(S_q\) for \(q\in\mathcal O\) coincide with
the joint kernel \(S=\{i\in V:[i,J]=0\}\).
In particular
\[
           [\wt S,J]=0,\qquad
                  [\dd_S,[\dd,\dd]]=0 .
\]
\end{thm}
\begin{proof}
Put \(F_0=\sum_{q\in\mathcal O}S_q\) and fix
\(q_0\in\mathcal O\). Take an equal-length list on a
basis of \(\dd_{F_0}\), adding letters \(Y,P_j\) over
the definite direction \(d\) and the \(s_j\) for \(q_0\).
Allow repeated images. Write \(P\) for the map from the
formal span of the letters onto \(F_0\) given by their markings.
Return to the reference lifting the fixed \(A_2\) on the
free generators. Use the vector third potential \(M\) from
\eqref{eq:defK} with a common choice of sections, so that
\(qM\) is the corresponding scalar potential. We claim
\begin{equation}\label{eq:commonM}
                                 M/r^2\eqh0 .
\end{equation}

Fix \(q\in\mathcal O\). Since all letters have the same
length, we may differentiate along any linear combination
\(I\) of the listed generators with \(i=PI\in S_q\).
In \(D_I(qM/r^2)\) the term with \(k_i\) in
\eqref{eq:M} vanishes. The marked quadratic uses only
regular coordinates with power \(t_0<1/2\) on \(D\),
so it costs at most \(1+2t_0<2\) before division.
Every term linear in \(f\) multiplied by a fixed
shifted field passes at zero by Lemma~\ref{le:affine}
applied to the entire \(f/r\). This includes the actual
first area with \(\tau\), in the common sections.
For the cubic use \eqref{eq:cubic} in the coordinates
of this \(q\), which are linear forms on the first
space and so do not require changing sections in
\eqref{eq:defK}. The integrated cost including incoming
terms is at most \(1+2t_0\) by raw variation of the
other coordinate. Thus \(D_I(qM/r^2)\eqh0\).

These first derivative equations span a finite dimensional
coefficient space, so choose a finite basis of them.
Suppose a non-zero complex character \(\chi\) and a non-zero
\(m\in Z\otimes\C\) solve the symbol equations
\[
        \chi(I)q(m)=0\qquad(q\in\mathcal O,\ I\in P^{-1}S_q).
\]
The spaces \(P^{-1}S_q\) span the letter space, since they
contain \(\ker P\) and their images span \(F_0\).
Thus for some \(q\) either the real or the imaginary part
of \(\chi\) is non-zero on \(P^{-1}S_q\). Adjoining this row to the map
\[
                 I\longmapsto T_q(PI,\cdot,\cdot)
\]
strictly increases its rank. The original rank is constant
on \(\mathcal O\), since \(S_q\subset F_0\) has constant
dimension. A non-zero minor therefore gives the same strict
increase for all \(q'\) near \(q\). Choose such a \(q'\)
with \(q'(m)\ne0\). The symbol equations force \(\chi\)
to vanish on \(P^{-1}S_{q'}\), a contradiction.
This proves \eqref{eq:commonM} by Lemma~\ref{le:char}.

\lead{The mixed derivative.}
Now take \(q=q_0\) and use its diagonal coordinates.
Fix \(i\in F_0\) and a lift \(I\). By \eqref{eq:hessian},
\[
 D_{P_j}D_I(qM/r^2)
      \eqh -x_j(i)u_j+T_q(f,\partial_{P_j}f,i),
                     \qquad u_j=x_j f,\quad v_j=p_j f .
\]
Indeed the differentiated braces and shifted velocities
are covered by the same estimates as above, also for
\(I\) outside \(\dd_{S_q}\). Only the ordered area
remains, explicitly
\[
          \sum_k u_k\big(p_k(i)\partial_{P_j}u_k
                              -x_k(i)\partial_{P_j}v_k\big).
\]

Suppose some \(x_k(i)\ne0\) and denote by \(h\) the
maximum power infimum of those \(u_k\) on this whole
list. In the product the two regular entries have
strict pair sum below one. For each other term the
fresh power of \(v_k\) on \(P_j\) is at most \(2/3\).
Thus the product has weak cost at most
\(\max(0,h+2/3-1)+\) by \eqref{eq:areas}, including
the incoming \(u_k\). If \(h>0\), \eqref{eq:commonM}
and return on the list improve every such \(u_j\)
strictly below \(h\). Hence \(h=0\). Now all fresh
and incoming times fresh sums are strictly below one.
By Lemma~\ref{le:replacement} and \eqref{eq:commonM},
\(u_j\eqh0\) whenever \(x_j(i)\ne0\). This contradicts
\eqref{eq:exclude} on this list. Thus \(i\in S_q\).

Since \(q_0\) was arbitrary, we have \(F_0=S_q\) throughout
\(\mathcal O\). This is the joint kernel since \(\mathcal O\)
spans \(Z^*\).
The source assertion follows by \eqref{eq:grinner}.
Both intrinsic algebras have class three, so the graded
bracket of first and second layers gives the actual
bracket of any such lifts.
\end{proof}

\subsection{One commuting rectangle}

Fix \(q\in\mathcal O\), omitting its subscript.
For \(x\) on \(V/S\) write \(t_x,s_x\) for the
power infima of \(x f\) on \(D,D_S\). As before
\(t_0,s\) denote the maxima for the regular quotient,
so \(t_0\) here is a maximum, even if a particular
row is zero. For \(Y\in[\dd,\dd]\) write
\(y_Y\in W\) for the image of \(A_2 Y\).
We need an estimate for a single row evaluated on
a single derived flow.

\begin{lem}\label{le:rectangle}
\index{commuting rectangle}
If \(x=\psi(y_Y)\) and \(w\) is the physical power
infimum of \(x f\) on \(Y\), then
\begin{equation}\label{eq:rectangle}
                           s_x\le (2-2s_x)w .
\end{equation}
Consequently
\begin{equation}\label{eq:finalinner}
        s_x\le\frac{t_x}{1+2t_x},\qquad
                      t_0\le1/3,\quad s\le1/5 .
\end{equation}
The first inequality of \eqref{eq:finalinner} holds
for every regular row.
\end{lem}
\begin{proof}
By Theorem~\ref{th:common} we now have \([\dd_S,Y]=0\).
Apply Lemma~\ref{le:loop} with \(c=2\) to this pair of
a row and a derived flow. This proves \eqref{eq:rectangle}.

For every \(x\) choose \(e\) with \(B_d(e,\cdot)=x\)
and a single \(Y=[I_e,I_d]\). The unbalanced word of
Corollary~\ref{co:strict} gives \(w\le t_xs_x/(t_x+s_x)\)
when \(s_x>0\). Combining with \eqref{eq:rectangle}
gives \(s_x\le t_x/(1+2t_x)\), also true for \(s_x=0\).
Thus \(s\le t_0/(1+2t_0)\), while
\eqref{eq:regular} gives \(s\ge t_0/(2-t_0)\).
This proves \eqref{eq:finalinner}.
\end{proof}
\section{A one-third bound on the whole group}\label{sec:exterior}

The one-third estimate inside the discrepancy ideal has to hold along
ambient directions as well. The cycles of
\S\ref{sec:lift} can involve any two directions of \(\g\).
On each dyadic scale the integration by parts there pairs a cost
\(r^s\) with a residual of size \(r^{s-1}\). The one-third bound
leaves room to choose \(1/3<s<1/2\) and sum the resulting errors. A long exterior segment introduces extra
commutators. We choose its length once for all the rows and compare the
resulting equations on a common list of generators.

Fix \(q\in\mathcal O\) and use the coordinates of
Theorem~\ref{th:diag}. In this section \(S=S_q\) is
the common first kernel, \(C=C_q\) may still depend
on \(q\), and \(\rho_X V\subset S\). The rows \(x_i\)
therefore give ordinary additive increments
\[
          U_i=x_i m \quad\text{on }G,\qquad
          \alpha_i=x_i\eta,\qquad b_i=p_i\eta .
\]
Write \(U\) for the tuple. On \(D\) it agrees with
the inner increment in these coordinates.

\begin{thm}\label{th:third}
\index{one-third estimate}\index{power!ambient directions}
For every ambient flow \(X:3\), \(U\) has the square
estimate \eqref{eq:window} at height one. In particular,
for \(2\le p<\infty\),
\[
 \left(\sum_{j\ge0}\left(
   2^{-j/3}\sup_{|g|_G\le2^j}\norm{U(g)}_p
                                 \right)^p\right)^{1/p}\le C_p
\]
with \eqref{eq:poly}. Thus the growth in each finite
moment is \(o(l^{1/3})\).
\end{thm}

We will bound the derivatives on three different lists
and transfer them to a common list. One length exponent
depends on the initial power infimum. This keeps the
quadratic error strictly below the height for the
square estimate.

Invariance of \(T_q\) gives
\(x_i\wedge(p_i\rho_X)=0\) separately for each \(i\),
since the \(x_i\) are independent. Thus
\[
         p_i\rho_X=\theta_i(X)x_i,\qquad
                             \rho_X S\subset C
\]
for a constant one-form \(\theta_i\) vanishing on
\(\dd\) and on all brackets. The bracket assertion
follows by applying the representation identity to
\(p_i\). From \(d_\rho\eta=0\) we obtain
\begin{equation}\label{eq:shear}
          d\alpha_i=0,\qquad db_i=-\theta_i\wedge\alpha_i .
\end{equation}

\subsection{The kernel of one row}

For any regular row \(x\) continue to write \(t_x,s_x\)
for its inner power infima on \(D,D_S\). Fix an index
\(i\), put \(u=x_i f,\ v=p_i f\) on \(D\), and write
\(\sigma=s_{x_i}\). A useful consequence of diagonalisation
is that the passive estimate for \(u\) holds on a larger
subgroup.
\begin{lem}\label{le:rowkernel}
\index{passive form}
The power infimum of \(u\) on \(D_{\ker x_i}\) equals
\(\sigma\). On \(D_{\ker x_i\cap\ker p_i}\) it is at
most \(\sigma/(1+\sigma)\) and that of \(v\) is at
most \(2/3\).
\end{lem}
\begin{proof}
Choose \(e_i,s_i\) dual to the regular and passive
coordinates modulo \(C\), with \(s_i\in S\).
For \(I\) lying over \(\ker x_i\cap\ker p_i\) the
marking term in the equation for \(k_{e_i}\) vanishes,
since by \eqref{eq:k} on any letter \(J'\) it is
\[
        T(e_i,f,aJ')=u\,p_i(aJ')-v\,x_i(aJ').
\]
Its area uses just \(u,v\). First use \(I:1\) with
a letter over \(e_i\) at \(2/3\). On the box \(u,v\)
cost at most \(1/3,1\) respectively by \eqref{eq:finalinner}
and the raw bound. The area thus costs \(4/3+\) including
incoming terms. In the pure second derivative on the
other arm the marking uses only the fresh \(v\) and
costs \(4/3\). Hence the two pure squares give high tests
for \(k_{e_i}\) at \(4/3+\). The first derivative over
\(e_i\) reads \(-v\), giving power infimum at most \(2/3\)
on \(I\) by positive return.

Next use \(I:1\) with a letter over \(s_i\) at
\(a_*\) tending to \(1/(1+\sigma)\) from below.
Now \(u,v\) cost \(1/3,2/3\) on the box, since the
latter bound also holds on passive letters. Thus the
area costs \(1+\), and the marked pure square costs
at most \(a_*(1+\sigma)+\). The first derivative over
\(s_i\) now reads \(u\) at cost \(1-a_*+\) on high
tests. Return on \(I\) gives the second assertion.
In both comparisons the stationary second velocities
cost at most the length and further unit derivatives
transfer to the tests.

Use a basis of the indicated preimage including
\(\ker a\). Adding a lift of \(s_i\) to this list
spans \(\dd_{\ker x_i}\). Bounded word paths give the
upper bound there, and restriction to \(D_S\) gives
equality.
\end{proof}

\subsection{Choosing the measurement}

Fix \(X\in\g\). Write \(R_X=\ad_{AX}|_N\) and
\(\rho=\rho_X\) locally.
Regard \(\psi:J\to(V/S)^*\) as killing \(Z\).
We have
\begin{equation}\label{eq:noJ}
                            \psi[\h,J]=0.
\end{equation}
Indeed, for \(n\in N,\ H\in\h,\ j\in J\),
\([n,[H,j]]=[H,[n,j]]-[[H,n],j]\).
The first term vanishes by centrality and the second
by \([\h,N]\subset\wt S\) and Theorem~\ref{th:common}.
Here again \(A\) is onto modulo \(J\).

For the chosen \(i\) use the decreasing spaces
\[
           L_k=\psi\big(R_X^k\,\wt{\ker x_i\cap\ker\rho^k}\big)
                                \qquad(k\ge1).
\]
The indicated \(k\)-th images are in \(J\). The spaces
decrease since \(\rho V\subset S\subset\ker x_i\), and eventually vanish.
By \eqref{eq:noJ} dependence on the lift disappears.
If \(x_i=\psi(R_X^k n)\) as above, choose \(I\) with
\(aI=n\bmod J\). Then
\begin{equation}\label{eq:bottom}
       Z'=(\ad_X)^k I\in[\dd,\dd],\qquad \psi(y_{Z'})=x_i .
\end{equation}
Indeed \eqref{eq:intertwine} gives zero first marking
and \(\ker a=[\dd,\dd]\). The Lie map \(A_2\) of
Corollary~\ref{co:second} agrees with \(A\) modulo
\(J\). Changing the lift of \(AX\) by \(J\) changes
its bracket with \(N\) only in \(Z\). Changing the
bottom by \(J\) is harmless by \eqref{eq:noJ}.
This proves \eqref{eq:bottom} without identifying
any higher marking.

Take \(Y\) over \(s_i\).
Let \(k\) be the largest integer at least two with
\(x_i\in L_k\), taking \(k=1\) if none exists.
Choose \(e\in V/S\) with \(x_i(e)=1\) and annihilated
by \(L_{k+1}\). Put \(c_l=x_l(e)\). On \(J\) define
\(\phi(j)=\psi(j)(e)\). Extend it to \(N\) so that,
writing
\[
           \ell=\phi R_X:V\to\R,\qquad
                  \lambda=\ell\rho^k ,
\]
the row \(\lambda\) is a multiple of \(x_i\).

Indeed \(\ell\) descends for every extension by
\eqref{eq:noJ}. On the intersection of \(J\) with
\(R_X^{k+1}\wt{\ker x_i}\) our functional is zero,
precisely by the choice of \(e\). Extend it to vanish
on this second space. Since \(\lambda\) on lifts is
\(\phi R_X^{k+1}\), this proves the assertion.

\subsection{The two-letter system}

Use \(X:b,Y:a\) with exponents specified below.
Put \(Y_j=(\ad_X)^jY\). In unit derivatives write
\(D_{Y_j}=(\ad_{D_X})^jD_Y\), so
\(\partial_{Y_j}=r^{-a-bj}D_{Y_j}\).
With \(\zeta=\phi\xi\) use the shifted stationary
fields in the following expressions. The \(U_l\)
are the based increments on this pair.
\[
 \begin{split}
 V_j&=\zeta_{Y_j}+\sum_l c_l U_l b_l(Y_j)+\delta_{j0}U_i,\\
 G_*&=\zeta_X+\sum_l c_l
                     \big(U_l b_l(X)-\theta_l(X)U_l^2/2\big),\\
 H_j^h&=\ell\rho^h\eta_{Y_j}\qquad(0\le h\le k).
 \end{split}
\]
The weak equations are
\begin{equation}\label{eq:extsystem}
 \begin{aligned}
 \partial_X V_j&=V_{j+1}-H_j^0+\partial_{Y_j}G_*
                                     +\text{constant},\\
 \partial_X H_j^h&=H_{j+1}^h-H_j^{h+1}
                   +\partial_{Y_j}(\ell\rho^h\eta_X),\qquad h<k,\\
 H_j^k&=\partial_{Y_j}(\lambda m).
 \end{aligned}
\end{equation}
For the first line the linear terms in the measured
stationary curl are
\[
       -\ell\eta_{Y_j}
                -\sum_l c_l p_l(aY_j)\alpha_l(X).
\]
Here \(aY=s_i,\ aY_j\in C\) for \(j\ge1\), so the
sum with its sign is \(-\delta_{j0}\alpha_i(X)\).
The quadratic term is
\(-\sum_l c_l(\alpha_l\wedge b_l)(X,Y_j)\).
The product rule and \eqref{eq:shear} cancel these
terms except for \(-H_j^0\), with the residual
\(-\theta_l(X)U_l\partial_{Y_j}U_l\) giving the
negative quadratic in \(G_*\). The remaining lines
are twisted closedness and \eqref{eq:reversed} on
inner letters. Pullback and the weak product rule
are as in \eqref{eq:curl}. This calculation uses the
actual \(A\) throughout. The auxiliary \(A_2\) was
needed for the marking in \eqref{eq:bottom}.
\subsection{One choice of the exterior length}\label{sec:third}

\begin{proof}[Proof of Theorem~\ref{th:third}]
Fix \(X\) and let \(t_X\le1\) be the maximum of the
power infima of the \(U_l\) on this flow. Choose
a rational \(b\) so that
\begin{equation}\label{eq:bchoice}
       1<b\le3,\qquad b t_X\le4/3,\qquad
                      b<3\ \Longrightarrow\ b t_X>1 .
\end{equation}
Use \(b=3\) if possible. Otherwise choose it strictly
between \(1/t_X\) and \(4/(3t_X)\). We will obtain the
square estimate on \(X:b\) at height one for every
row. By positive return this forces \(b=3\), giving
the asserted endpoint.

Keep \(k,\lambda,s_i,e_i\) from the preceding
calculation for each row.
Write \(u=U_i\) and take \(Y\) over \(s_i\) and \(E'\)
over \(e_i\). Choose a derived letter \(Z'\) with
\(\psi(y_{Z'})=x_i\) and a free list \(F_*\) from the table.
\[
\begin{array}{c|c|c|c|c}
   & a & d & Z' & F_*\\ \hline
 \lambda=0,\ k=1 &5&3&[E',Y]& E':3,\ Y:5\\
 \lambda=0,\ k\ge2 &bk+2&\text{unused}&(\ad_X)^k I&
                                X:b,\ Y:a,\ J':a\\
 \lambda\ne0 &bk+3&bk+1&[E',Y]& X:b,\ Y:a,\ E':d
\end{array}
\]
In the middle row use \eqref{eq:bottom} with \(I\)
over \(\ker x_i\) and write \(I=cY+J'\) with \(J'\)
over \(\ker x_i\cap\ker p_i\). In the other rows use
the normal form of \(T\). In all cases
\[
             a>4,\qquad a\ge b+2,\qquad b(k+1)-a\le1 .
\]
As a bracket on \(F_*\), \(Z'\) has degree \(2a-2\).

\lead{An estimate for the actual first area.}
Set \(h=a-1\). Take the commuting pair \(Y,Z'\) at
lengths \(l=r^a,\ t=r^{2h}\). Write \(D_1,D_2\) for the corresponding
unit derivatives and \(F=f_n\). We claim
\index{area estimate}\index{window estimate}
\begin{equation}\label{eq:criticalarea}
       D_2 F/r^h\eqh0,\qquad
       \tau(D_2 F,D_1 F)/r^{a+h}\eqh0
\end{equation}

Work in the two commuting variables \((y,z)\). This
suffices for tests on the free pair, by integrating out
the other coordinates. Set
\[
  F_0(y,z)=F(y,0),\qquad \Delta=F-F_0=S_{\exp(lyY)}f(\exp(tzZ')).
\]
We have
\[
            (\Delta/R)_n\in L^p(\ell^2(L^2(Q))),\qquad R=r^h ,
\]
on every compact box \(Q\). Indeed the doubled-letter
windows in Lemma~\ref{le:area}, taken at index \(\lfloor hn\rfloor\),
give \(P/R,R e_2\) square, where \(e_2=\eta_{Z'}-D_{Z'}P\)
on the action. These indices are distinct since \(h>1\), and replacing
the dyadic length by \(R\) changes each normalising factor by at most
two. In the last flow increment substitute
\[
        S_{\exp(tzZ')}P-P+
            tz\int_0^1 S_{\exp(stzZ')}e_2\,ds .
\]
Apply \eqref{eq:positive} on the pair for the first term
and on the single \(Y\) flow for the middle one. In the last term
fix \(s\) and use the list \(Y:a,sZ':2h\). The transfer constant
is independent of the images of the letters, even at \(s=0\).
Now apply Jensen's inequality in \(s\), recalling that \(t=R^2\).
This proves the first assertion by
\(D_2F=D_2\Delta\).

For the second use the identity
\[
  2\tau(D_2F,D_1F)
    =D_2\tau(\Delta,D_1F+D_1F_0)-D_1\tau(\Delta,D_2F).
\]
It follows from commutation and skewness, or by smoothing
on this pair before taking weak derivatives. After division
by \(lR\) the first product pairs the square bound with
the maximal bound on \(D_1 F/l,D_1 F_0/l\) in \(L^2(Q)\)
from transfer. The last product is the fresh area on a
\(Z'\) line. Its weak cost before normalisation is
\(O_p(1+t^{1+\epsilon})\) by distortion and
\eqref{eq:areas}, strictly below \(lR=r^{2h+1}\) for
small fixed \(\epsilon>0\). This proves \eqref{eq:criticalarea}.

\lead{The long letter.}
On the same commuting pair we have
\begin{equation}\label{eq:thirdY}
                  D_1u_n/r\eqh0 .
\end{equation}
Indeed, the source and the reference images commute by
Theorem~\ref{th:common}, so the two derivatives of the
third potential in \eqref{eq:M} have zero curl.
The reference second term on \(Z'\) contributes
\(tD_1u_n\). The actual \(\tau\) terms contribute,
up to signs, \(l\tau(D_2 F,s_i)\) and
\(\tau(D_2 F,D_1 F)\). These have high square tests
at height \(a+h\) by \eqref{eq:criticalarea}. Notice
\(r^{a+h}/t=r\).

All remaining terms gain strictly at height \(a+h\).
The regular coordinates on the box have cost \(h/3+\),
since \(a/5\le h/3\), and the \(p_l\) coordinates
cost \(h+\) since \(2a/3\le h\). On \(Y\) the marked
quadratic costs at most \(a+2h/3+\) and \(k_{s_i}=0\).
The unmarked second increments paired with the incoming
regular values in \eqref{eq:Einc} cost at most
\(a+h/3+\), using \(1/5+2/3<1\). On \(Z'\) use
Lemma~\ref{le:kappa} for the first-slot letters of
weight \(1/2\), with \(w\le1/6\) by distortion.
They span modulo \(S=R\) by the weight inequality,
and changing a representative by a passive vector
does not change the measured second increment.
The corresponding products cost at most
\[
              2h(3/4+1/12)+h/3=2h
\]
up to arbitrarily small losses. The endpoint cubics
cost at most \(5h/3+\). The same estimates hold on
fresh splits, so bisection and the remaining stationary
terms give the stated gain. The unit derivative on
each error transfers to the test. This proves
\eqref{eq:thirdY}.

Map the free pair into \(F_*\) by leaving \(Y\)
unchanged and sending \(Z'\) to the indicated
bracket. This map preserves the physical images
and intertwines dilations. By
Lemma~\ref{le:listchange}, for sufficiently large
\(N\) we have on \(F_*\)
\begin{equation}\label{eq:thirdYN}
                      D_Y^N u_n/r\eqh0 .
\end{equation}
Only this differentiated estimate is being transferred.
It does not require an estimate for the increments
on the entire pair.

\lead{The exterior derivative.}
Work on the pair \(X:b,Y:a\) in \eqref{eq:extsystem}.
The length choice \eqref{eq:bchoice} on \(X\) and
\eqref{eq:finalinner} on \(Y\) give box cost
\(m_1+\) for all \(U_l\), where
\[
                     m_1=\max(4/3,a/5).
\]
On a \(Y\) line the fresh powers of \(U_l\) and
the increment of \(b_l\) sum to at most
\(1/5+2/3<1\). Their integrated product therefore
costs \(a+\) for the fresh part. Including the
incoming term and dividing by length gives weak
cost \(\max(0,m_1-a/3)+\) for \(V_0-U_i\), strictly
below one.

Apply sufficiently many \(D_X\) derivatives to \(V_0\).
Each shift in \(j\) and each transition into the
next \(H\) term contributes \(r^b\). Each
\(\partial_{Y_j}\) gives \(r^{-a-bj}D_{Y_j}\),
canceling the accumulated shift factors. The sums
terminate by nilpotence and the range \(0\le h\le k\)
in \eqref{eq:extsystem}. Take enough derivatives
to kill all constants. Apart from fixed unit
derivatives the possible terms are
\[
   r^{b-a}G_*,\qquad
   r^{b(h+2)-a}(\ell\rho^h\eta_X)[y]\quad(0\le h<k),
   \qquad
   r^{b(k+1)-a}D_{Y_j}(\lambda m).
\]
The shifted velocities cost at most
\(b(k+1)-a\le1\) and give high square tests at
height one by \eqref{eq:transfer}.

The term with \(G_*\), including the square of \(U_l\),
gains strictly at height one. Indeed its cost up to
arbitrarily small losses is at most
\[
    b-a+2m_1=\max(b-a+8/3,\, b-3a/5)\le 2/3 ,
\]
using \(a\ge b+2\), \(a>4\) and \(b\le3\).

It follows that for sufficiently large \(B\)
\begin{equation}\label{eq:thirdX}
 \frac1r\left(D_X^B u_n-
          r^{b-3}\sum_j d_j D_X^{B-k-1-j}D_{Y_j}u_n\right)
                                                     \eqh0 ,
\end{equation}
where the sum is absent for \(\lambda=0\). Otherwise
\(\lambda\) is a multiple of \(x_i\) and reaching
the terminal term uses exactly \(j\) shifts and
\(k+1\) transitions. The coefficients \(d_j\)
are fixed. In the middle and last rows of the
table transfer \eqref{eq:thirdX} to \(F_*\) by
Lemma~\ref{le:listchange}, increasing \(B\)
by a further prefix power of \(D_X\).

\lead{The remaining derivatives.}
In the last row \(x_i=\ell'\rho^k\). On \(X:b,E':bk+1\)
substitute \(\rho m=\eta_X[y]-r^{-b}D_X m\)
repeatedly into \(x_i m\). All terms from velocities
have weak cost at most zero. The last term is
\((-r^{-b})^k D_X^k\ell' m\). After sufficiently
many \(D_{E'}\) derivatives on the left, each
resulting word can be written ending in \(D_{E'}\)
by nilpotence. Since \(D_{E'}m=r^{bk+1}\eta_{E'}[y]\),
the last term at height one gives only derivatives
of fixed shifted fields, with high square tests
by \eqref{eq:transfer}. Transfer with further
\(E'\) derivatives to \(F_*\). Thus for large \(N\),
\begin{equation}\label{eq:thirdE}
                        D_{E'}^N u_n/r\eqh0 .
\end{equation}

In the middle row use just the inner pair
\(J':a,Y:a\). The powers of \(u,v=p_i f\)
are at most \(1/3,2/3\), respectively, up to
losses, by \eqref{eq:finalinner} and
Lemma~\ref{le:rowkernel}. Thus the area in the
two first equations for \(k_{e_i}\) costs \(a+\)
including incoming terms. The equations give
\[
             D_{J'} k_{e_i}/r^{a+1}\eqh0,\qquad
                  D_Y k_{e_i}/r^{a+1}\eqh u_n/r .
\]
Commute sufficiently many \(D_{J'}\)'s through
\(D_Y\), retaining a terminal \(D_{J'}\). This
gives \(D_{J'}^N u_n/r\eqh0\), which transfers
to \(F_*\) with a further prefix power.

In both rows the three relations, including
\eqref{eq:thirdYN} and \eqref{eq:thirdX}, give
\(u_n/r\eqh0\) on \(F_*\) by Lemma~\ref{le:char}.
For detail in the last row, assign formal degrees
\(1,k+1,1\) to \(X,Y,E'\). The terms of
\eqref{eq:thirdX} are homogeneous of degree \(B\).
The symbols at a character with zero \(Y\) frequency
reduce that relation to the pure \(X\) power.
When \(b=3\) the coefficients are constant, so the character
criterion applies directly. When \(b<3\) put \(\delta=3-b\).
Suppose \(r^{-(t+\delta)}u_n/r\eqh0\) for some \(t\ge0\).
Multiply \eqref{eq:thirdX} by \(r^{-t}\). The mixed terms
have the extra factor \(r^{-\delta}\), so transposition
gives high square tests for them. We now have the estimate
for pure powers of all three letters on \(r^{-t}u_n/r\),
hence for \(r^{-t}u_n/r\) itself. Start at a sufficiently
large multiple of \(\delta\) using the raw box bound and
descend to zero.

In the first row work on \(F_*=(E':3,Y:5)\).
Here \(u,v\) have box costs \(1+,10/3+\),
respectively. The stationary second velocities
and area in \eqref{eq:k} cost at most \(5+\)
including incoming terms. The marked square
over \(E'\) uses the shifted velocity of \(v\)
with factor \(r^6\), giving
\[
           D_{E'}^2 k_{e_i}/r^6\eqh0,\qquad
                   D_Y k_{e_i}/r^6\eqh u_n/r .
\]
By \eqref{eq:thirdYN} the pure \(Y\) power of
order \(N+1\) on \(k_{e_i}/r^6\) also gives
high square tests. Apply the character criterion
and the first \(Y\) equation to obtain \(u_n/r\eqh0\)
on this list. Return on \(Y\) gives the window
at height one. It gives the first \(Y\) derivative
estimate also on \(X:b,Y:5\), by
\eqref{eq:affine} and transfer. On this pair
\eqref{eq:thirdX} is a pure power, so the character
criterion gives \(u_n/r\eqh0\) there as well.

Return on each full list gives the windows on \(X:b\)
at height one. Thus \(t_X\le1/b\). By \eqref{eq:bchoice}
we have \(b=3\).
Finally on any segment of \(X\) of length at most \(r^3\)
the norm of the increment is at most
\(2\norm{p_n}_p+r^3\norm{R_{X,n}}_p\). After division
by \(r\) this is in \(\ell^p\), since pointwise
\(\ell^p\) is bounded by \(\ell^2\). Use a finite
basis, stationarity and bounded word paths, grouping
the ordinary dyadic lengths in threes.
\end{proof}
\section{A single Lie correction}\label{sec:lift}

It remains to solve one finite dimensional linear equation.
The asymptotic assertion required for this step concerns
the common projections of Lemma~\ref{le:cuts}. The
estimates in its proof may use different auxiliary
smoothings for each scalar row and each cycle.

Recall why cycles occur. Once a correction has been made modulo the
central space \(N_3\), changing it by a map \(L:\g\to N_3\)
changes the left hand side of \eqref{intro:linear} by
\(-L[X,Y]\). Thus a remaining alternating error can be removed
precisely when it vanishes on the kernel of the bracket map.
We first prove the cancellation needed on this kernel and then
construct the correction.

\subsection{Cancellation on a cycle}

An ordinary two-cycle is \(c=\sum X\wedge X'\in\Lambda^2\g\)
with \(\sum[X,X']=0\). Fix \(q\in\mathcal O\) and an index
\(i\) of its normal form. Omit the index on
\(\alpha_i,b_i,\theta_i\) of \eqref{eq:shear}. Set
\[
     Y=\iota_\theta c=\sum(\theta(X)X'-\theta(X')X),
                  \qquad db(c)=-\alpha_Y .
\]
Write \(p^{(j)}\) for the \(V\)-valued cut primitives of
Lemma~\ref{le:cuts} applied to \(\eta\), so
\(d(x_i p^{(j)})=P_j\alpha\).

\begin{lem}\label{le:cycle}
\index{cycle!cancellation}\index{integration by parts}
For every such choice,
\[
               \lim_{j\to\infty}
                \E\big[(x_i p^{(j)})(\alpha\wedge b)(c)\big]=0 .
\]
\end{lem}
\begin{proof}
Fix a rational \(1/3<s<1/2\) and use
Theorem~\ref{th:third}. At \(r=2^n\) we claim
that there exist centred fields \(u_n\) with
\begin{equation}\label{eq:cyclesmooth}
 \norm{u_n}_4=O(r^s),\qquad \norm{R_n}_4=O(r^{s-1}),
 \qquad \norm{(R_n)_Y}_4=O(r^{-1}),\qquad R_n=\alpha-du_n .
\end{equation}
Use a basis of \(\g\) at exponent one and \(Y\) as
a separate letter at \(1+s\), omitted if zero.
Each short unit derivative of the unscaled increment
\(U_i\) on this list has weak cost \(s\) by freshness.
On the long letter the unit derivative is
\[
               -r^s\sum\big(D_X b(X')-D_{X'} b(X)\big),
\]
where the displayed \(D_X,D_{X'}\) are the short
unit derivatives on shifted fields, by the cycle
equation. Here each short direction is a fixed linear
combination of basis directions. Thus every mass-zero
smooth compact test of the increment costs \(s\), by
the divergence decomposition of Lemma~\ref{le:char}
and transfer of the remaining unit derivatives.

Take \(u_n\) to be the negative of its average against
a fixed smooth compact kernel of mass one. It is centred
since the based increment has centred velocities.
Consecutive differences use a mass-zero kernel.
Geometric summation from below gives the first bound of
\eqref{eq:cyclesmooth}. The physical residuals use right
kernel derivatives multiplied by the inverse length of
the corresponding letter by \eqref{eq:pn}. The same
mass-zero bound proves the other two estimates.

Put \(\mathcal B(h)=\E[h(\alpha\wedge b)(c)]\).
On every scale with \(u=u_n,\ R=R_n\),
\begin{equation}\label{eq:cycleibp}
 \mathcal B(h)
  =\E[h(R\wedge b)(c)]-\E[u(dh\wedge b)(c)]
                +\E[huR_Y]-\tfrac12\E[u^2D_Yh].
\end{equation}
Indeed use \(du=\alpha-R\), integrate by parts on
the cycle and substitute \(db(c)=-\alpha_Y\).
The remaining \(huD_Yu\) gives the last term.
This holds for \(h,dh\in L^2\) by approximation
in the first derivative graph norms in \(L^2\)
for \(h\) and \(L^4\) for \(u\). In particular
\(hu\) belongs to the \(L^{4/3}\) graph space,
sufficient for testing the weak cycle equation.

Take \(u_{-1}=0\) and \(h=P_j(u_n-u_{n-1})\).
The four terms of \eqref{eq:cycleibp} are
\(O(2^{(2s-1)n})\) uniformly in \(j\). To see this,
for \(n>0\) use \eqref{eq:cyclesmooth} and
\[
   \norm{h}_2=O(r^s),\qquad \norm{dh}_2=O(r^{s-1}),
                           \qquad\norm{D_Yh}_2=O(r^{-1}).
\]
The derivatives of differences are differences of
residuals up to sign. Use \(L^2\) contractivity and
commutation with action derivatives for the cut,
with \(L^4\) for the other two factors. The initial
term is bounded separately. For fixed \(j\) use
\(h=P_j u_n-x_i p^{(j)}\). Here \(\norm{h}_2=O_j(r^s)\)
and \(dh=-P_j R_n\), so \(\mathcal B(h)\to0\)
by the same identity.

Thus the series of the cut differences under
\(\mathcal B\) has sum \(\mathcal B(x_i p^{(j)})\).
Strong convergence of \(P_j\) on each fixed centred
difference and the summable geometric majorant give
\[
             \lim_j\mathcal B(x_i p^{(j)})
                   =\lim_n\mathcal B(u_n).
\]
For \(h=u_n\) in \eqref{eq:cycleibp} move the copy of
\(-\mathcal B(u_n)\) to the left. The last expectation
vanishes by \(\E D_Y(u_n^3)=0\), and the rest costs
\(O(r^{2s-1})\) by \eqref{eq:cyclesmooth}. This proves
the lemma. No uniform bound on the cut primitives
themselves has been used.
\end{proof}

\subsection{A sequence of corrections}

\begin{proof}[Proof of Theorem~\ref{th:main}]
The case \(N_3=0\) follows from Corollary~\ref{co:second}.
In the remaining case let \(d_A\) on forms with values
in \(N\) use \(D_X+\ad_{AX}\), and denote its restriction
to constant \(J\)-valued forms by \(d_{J,0}\).
Since \(J\) is abelian, the exact correction equation
is
\begin{equation}\label{eq:final}
  \K(A)+d_{J,0}K=0,\qquad K\in\Hom(\g,J).
\end{equation}
We will find approximate solutions with prescribed projection
to \(W=J/Z\). The error tends to zero in the full equation,
so a common linear extension of the limit will give an exact
solution, even if the approximate solutions are unbounded.

Choose one linear section \(\sigma:V\to N\). Put
\[
  w=\xi-\sigma\eta,\qquad
  a_j=\sigma p^{(j)},\quad e_j=\sigma P_j\eta,\quad
  d_Aa_j=e_j+B_j .
\]
Then \(w,B_j\) take values in \(J\), with
\(B_j(X)=[AX,\sigma p^{(j)}]-\sigma\rho_X p^{(j)}\)
a fixed linear function of \(p^{(j)}\). Define the constant
one-form
\index{correction!linear}\index{cut!common}
\notation{Kj}{K_j}{approximate correction}
\begin{equation}\label{eq:cutK}
       K_j=\E\big([a_j,\xi]-\tfrac12[a_j,d_Aa_j]\big)
                            \in\Hom(\g,J).
\end{equation}
Its projection to \(W\) is precisely
\begin{equation}\label{eq:cutK2}
  K_j\bmod Z=\tfrac12\E\beta(p^{(j)},P_j\eta),
\end{equation}
since \(P_jp^{(j)}=p^{(j)}\) and the projections are
self-adjoint. In particular \(\pi_2(A+K_j)=q_j+o(1)\)
by Lemma~\ref{le:gaugemark}.

We claim
\index{correction!central}
\notation{Omega}{\Omega_j}{central error}
\begin{equation}\label{eq:cuteq}
    d_{J,0}K_j=\E Q(\xi)-\Omega_j+o(1),\qquad
                     \Omega_j=\E[a_j,Q(\xi)]\in\Hom(\Lambda^2\g,Z).
\end{equation}
Indeed use \(d_A\xi=-\K(A)-Q(\xi)\) and
\(d_A^2a_j=[\K(A),a_j]\). In the product rule for the
first bracket in \eqref{eq:cutK}, the term with constant
curvature has zero mean by \(\E p^{(j)}=0\).
For the second bracket the nested curvature term is zero
by \([N,[J,N]]=0\). Stationarity gives
\[
    d_{J,0}K_j
      =\E\big([d_Aa_j\wedge\xi]-Q(d_Aa_j)\big)-\Omega_j .
\]
These identities hold by the graph approximation of
\S\ref{sec:hull}. Use moments \(2,4,4\) for the triple
term and \(2,2\) for the two graph factors in the second
identity. One can first smooth \(a_j\) in its \(L^2\)
first derivative graph norm, using the curvature identity
before taking the limit.

Since \(P_j B_j=B_j\) and the cut is orthogonal, in
expectation the pairing of \(B_j\) with \(\sigma\eta\)
equals its pairing with \(e_j\). Its pairing with
\(w\) vanishes by abelianity. Thus, exactly,
\[
 \E\big([d_Aa_j\wedge\xi]-Q(d_Aa_j)\big)
             =\E\big([e_j\wedge\xi]-Q(e_j)\big).
\]
Here \(e_j\to\sigma\eta\) in \(L^2\) by centring,
so the right hand side tends to
\(\E([\sigma\eta\wedge\xi]-Q(\sigma\eta))=\E Q(\xi)\)
since \(Q(w)=0\). This proves \eqref{eq:cuteq}.

\lead{The central correction.}
For a cycle \(c\) and \(q\in\mathcal O\), the scalar normal
form gives
\[
     q\Omega_j(c)=\sum_i\E\big[(x_i p^{(j)})
                                      (\alpha_i\wedge b_i)(c)\big]
                                \longrightarrow0
\]
by Lemma~\ref{le:cycle}. Changing any first lift inside the
triple by \(J\) contributes zero since \([J,J]=[N,Z]=0\).
Choose a basis of \(Z^*\) from \(\mathcal O\) and a basis
of the cycle space. Hence \(\Omega_j\) tends to zero on
that whole space, using the same cuts for all terms.

Let \(\partial:\Lambda^2\g\to[\g,\g]\) be the bracket,
and choose a linear right inverse \(s\) on its image.
Define \(L_j:\g\to Z\) by \(L_j=-\Omega_j s\) on
\([\g,\g]\) and zero on a fixed complement.
By centrality \([\h,Z]=0\),
\[
             d_{J,0}L_j=-L_j\partial=\Omega_j s\partial
                                           =\Omega_j+o(1)
\]
since \(1-s\partial\) takes values in cycles.
Combining \eqref{eq:mean} and \eqref{eq:cuteq} yields
\[
       d_{J,0}(K_j+L_j)\longrightarrow-\K(A),
                      \qquad \pi_2(A+K_j+L_j)=q_j+o(1).
\]
Extend the fixed \(\mathsf L\) of \eqref{eq:secondmark}
to these finitely many coordinate sequences. Set
\(K=\mathsf L((K_j+L_j)_j)\). By linearity this solves
\eqref{eq:final} and gives \(\pi_2(A+K)=q_*\). In fact
by \eqref{eq:cutK2} the entire \(A_2\) of
Corollary~\ref{co:second} is retained modulo \(Z\)
if chosen with this same extension.

Consequently \(B=A+K\) is a Lie map with the required first
marking since \(J\subset[\h,\h]\). It is onto by nilpotence
and invertible by equality of dimensions.
\end{proof}
\route{Part V. Markings, sharpness and ambiguity}
\section{Markings at moving basepoints}\label{sec:moving}

Here we consider a stronger prescription for the first layer.
There is no specified second layer in this section.
For a nilpotent Lie algebra \(\g\) use the \emph{ordinary}
graded triple tensor on \(V=\gr_1\g\) and its common kernel
\[
           C_\g=\{v\in V:[V,[V,v]]=0\text{ in }\gr_3\g\}.
\]
This differs from the kernel of the first slot.
We will compare a given marking with true Lie isomorphisms
even when it is obtained at a sequence of exceptional points.

Suppose \(F_n:G\to H\) are quasi-isometries with common
constants, based at arbitrary points by translating source
and target. Assume that after rescaling at \(R_n\to\infty\)
they converge locally uniformly in ordinary scaled coordinates
to a graded isomorphism \(P\). This includes any Pansu
differential of an ordinary cone map of a fixed quasi-isometry,
also at moving basepoints. Indeed first zoom by a fixed small
factor \(\epsilon\) about the given cone point, approximating
that point by actual bases. Take the original scale so large
that the errors after this zoom are small on a prescribed
compact set and the new scale \(\epsilon R\) is large. Then
take a diagonal sequence as \(\epsilon\downarrow0\).
The scaled group laws converge on compacts, so these changes
of base have the required limits.

\begin{thm}\label{th:moving}
\index{marking!moving basepoint}
\notation{Cg}{C_\g}{ordinary common kernel}
There is a Lie isomorphism \(B:\g\to\h\) whose first
component induces the given map of
\(\gr_1\g/C_\g\) onto \(\gr_1\h/C_\h\).
In particular, if \(C_\g=0\) the entire prescribed
graded marking lifts. The same full conclusion holds if
for some limiting hull probability constructed below, the first
markings of its ergodic components agree almost surely on \(C_\g\).
\end{thm}

In class at most two every graded isomorphism lifts directly,
by taking linear sections of the first layers.
In general the proof uses the geometric estimates for the
ordinary tensor and Theorem~\ref{th:main} for the ergodic
components. The additional ingredient is a factorisation
of ordered products of arbitrary length.

\subsection{Uniform first increments along the weight flag}

Use \(P\) to identify the two graded algebras. Thus the
desired first map is the identity on \(V\). Smooth the
\(F_n\) as in \S\ref{sec:hull}, with common bounds on
all velocity derivatives and a uniformly bounded change
in distance. Rebase at the identity. Write \(p_G,p_H\)
for the first projections. On \(V\) use Theorem~\ref{th:flag}
for the ordinary triple tensor \(T\), with \(C=C_\g\)
in weight one. Take an adapted basis of \(V\), including
a basis of \(C\). Choose its lifts to \(\g\) and use the
same symbols for the corresponding letters.

\begin{lem}\label{le:fixedflag}
Let \(l\) be a coordinate row of weight \(k\) modulo \(C\),
and \(X\) a basis letter of weight \(s\ge k\).
There are numbers \(a_{n,l,X}\to l(X)\) and \(\nu>0\)
such that uniformly in \(g\in G,\ n,\ L\in\R\),
\begin{equation}\label{eq:fixedflag}
 \left|l\big(p_H F_n(g\exp(LX))-p_H F_n(g)\big)
                   -L a_{n,l,X}\right|
                         \le C'(1+|L|)^{1-\nu}.
\end{equation}
\end{lem}
\begin{proof}
We first justify using Proposition~\ref{pr:boxes} here.
Use the free group on this basis and the projection
\(\lambda\) given by its lifts. In \S\ref{sec:geometry}
take \(U=V\) with the full ordinary graded group \(H_U\).
The group \(J\) of \eqref{eq:J} is its three-step
quotient, since \(\mathcal T=T\) and the component of a
second bracket in \(\Hom(U,Z_*)\) is already determined
by its ordinary second value. Thus \(\widehat J\) identifies
with \(H_U\). Ordinary limits are global bilipschitz
self-maps, uniformly in \(n\) and the base.

The equal-endpoint and cubic-relation bounds of
\eqref{eq:nets} now hold deterministically at every base.
For length at most \(R\) the horizontal lift of the first
path differs in degree \(m\le3\) from the actual output
logarithm by \(O(R^{m-1})\) for \(R\ge2\).
Indeed the length-\(m\) terms of the two logarithms agree,
as in Lemma~\ref{le:path}, and all velocities are bounded.
Equal free endpoints have identical actual outputs.
For a cubic relation of size \(l^3\) the actual source
logarithm is \(O(l^3)\) in \(\gamma_4\g\), hence its
length is \(O(1+l^{3/4})\). Apply the uniform upper
quasi-isometry bound and coordinate ball comparison.
With \(R=O(r\sqrt t)\) and \(l=O(r\sqrt t)\) these are
exactly the required gains for small \(\kappa\), first
on each bounded word family and then with the size bound
tending slowly to infinity. The first line of \eqref{eq:nets}
is vacuous. The proof of Proposition~\ref{pr:boxes} applies
unchanged with the supremum over this family of maps at all
bases. Its use of good sets was solely to obtain those
estimates and ordinary limits, including after rebasing.

Use the final choice of scales in \S\ref{sec:cones} with
\(s_0\) replaced by \(k\). Then \(d_k=R\) and \(d_s\ge R\).
Take the box to contain the unit basis segments. Compare
the increment at \(|L|\le R\) to \(L/R\) times the one
at \(R\). The block diagonal approximation cancels and the
error is \(O(R^{1-\nu})\) for some fixed \(0<\nu<1\).
Thus the slopes at \(R\) and \(2R\) differ by
\(O(R^{-\nu})\). Summing at successive doublings gives
a limiting slope with this same bound on the error.
The chord comparison for intermediate radii makes the
slope independent of the starting radius. It is also
independent of \(g\) for each fixed \(n\), since for
two fixed bases the corresponding source points are at
distance \(o(R)\) by the conjugation estimate of
Lemma~\ref{le:scaling}. This proves \eqref{eq:fixedflag}.
Testing at \(L=R_n\) and the original base gives
\(a_{n,l,X}\to l(X)\).
\end{proof}

\subsection{Ordered products of first derivatives}

Fix a non-negative smooth compact probability density
\(\chi\) in source logarithmic coordinates and write
\(\chi_R\) for its ordinary mass-preserving dilation.
On the compact closure of all the based translates of
the smoothed maps take a weak limit \(\mu\) of the laws
of the rebased maps at \(g\) with density \(\chi_{R_n}(g)\).
Such a closure is a regular family by \S\ref{sec:hull}.
The \(L^1\) norm of a horizontal derivative of \(\chi_R\)
is \(O(R^{-1})\) by the scaled polynomial laws. Thus the
probability is invariant. Use its ergodic decomposition
and write \(A\) for the random first block of a component,
identified as an operator on \(V\). It is bounded and
liftable almost surely by Theorem~\ref{th:main}.
By \eqref{eq:fixedflag} we have almost surely
\begin{equation}\label{eq:triangular}
          l(A-I)X=0
           \qquad(k\le s,\ l,X\text{ as in Lemma~\ref{le:fixedflag}}).
\end{equation}
Indeed for each fixed integer length the bound with limiting
slope holds on the support of \(\mu\). Average on each
component, use stationarity and let the lengths tend to infinity.

The agreement condition in Theorem~\ref{th:moving} is
independent of the smoothing along a common subsequence.
Fix \(\chi\) and a subsequence giving \(\mu\). For a second
smoothing, compactness gives a further subsequence on which
the averaged laws converge to \(\nu\). The first limit remains
\(\mu\). For \(X\in C_\g\) with lift \(\widetilde X\) and
\(y\in V\), consider the continuous function on rebased maps
\[
 T_j(b)=\norm{2^{-j}p_H b(\exp(2^j\widetilde X))-y}.
\]
Compare the two smoothings at the same \(n\) and \(g\).
Since \(p_H\) is additive, the projected increment is the
difference of the projected values at \(g\) and
\(g\exp(2^j\widetilde X)\). Before rebasing, each projected
value changes by \(O(1)\). Averaging against \(\chi_{R_n}\)
and taking weak limits with \(j\) fixed gives
\[
 \left|\int T_j\,d\mu-\int T_j\,d\nu\right|=O(2^{-j}).
\]
On almost every ergodic component the scaled increment tends
in \(L^1\) to \(AX\) by Lemma~\ref{le:scaling}. It is an average
of uniformly bounded unit increments. Dominated convergence
over components therefore gives the same mean of \(\norm{AX-y}\)
for the two decompositions. To test agreement with a prescribed
linear map \(U\) on \(C_\g\), take a basis of \(C_\g\) and set
\(y=UX\) on each basis vector. The resulting means vanish
exactly when the restriction is \(U\) almost surely.

\begin{lem}[Ordered moments]\label{le:ordered}
For basis letters \(X_1,\ldots,X_m\) and coordinate
rows \(l_1,\ldots,l_m\), suppose that for every \(i<j\)
the row \(l_i\) is a coordinate modulo \(C\) and its
weight is at most that of \(X_j\). Then
\index{ordered products}
\begin{equation}\label{eq:ordered}
              \E_\mu\prod_{i=1}^m l_i A X_i
                          =\prod_{i=1}^m l_i X_i ,
\end{equation}
where the expectation is over components. In particular
\(\E_\mu A=I\).
\end{lem}
\begin{proof}
For each \(i<m\) subtract from \(l_i p_H F_n\)
a source character \(a_{n,i}p_G\) having the slopes
of Lemma~\ref{le:fixedflag} on basis letters of weight
at least that of \(l_i\), and zero on the others.
For \(i=m\) subtract nothing. Denote the scalar functions
by \(f_i\), suppressing \(n\). The subtractions are
bounded in coefficients and have limits. We prove the
product identity first with the subtractions. Expanding
and using induction on the number of factors then gives
\eqref{eq:ordered}, since every subproduct satisfies the
same hypothesis.

\lead{Smoothing on the free group.}
On the free group above take a smooth compact probability
kernel \(\varphi\). With the ordinary free dilation put
\[
             f_{i,r}(g)=\int\varphi(y)
                          f_i(g\lambda\delta_r y)\,dy
                                  \qquad (r\ge1).
\]
Use \(X_i\) also for the physical left invariant derivative
on \(G\). Uniformly in the base and \(n\),
\begin{align}
  |\partial_r f_{i,r}|+|X_i f_{i,r}|&\le C',&
    |X_j X_i f_{i,r}|&\le C'/r\qquad(\text{all }i,j),\notag\\
    |X_j X_i f_{i,r}|&\le C'r^{-1-\nu'}
                                      &&(i<j)\label{eq:orderedder}
\end{align}
for some \(\nu'>0\). For the first line transfer the
derivatives to the free kernel at scale \(r\). Each
derivative contributes \(r^{-1}\), and a mass-zero
kernel tests increments of size \(O(r)\).

For the second line fix \(i<j\). On a fixed compact
set in the free group the function
\(y\mapsto f_i(g\lambda\delta_r y)\) has oscillation
\(O(r^{1-\nu'})\) on fibres of the quotient killing the
free letter \(X_j\). Indeed the relative word lies in
a compact part of its normal closure. It is a bounded
product of exponentials of Lie monomials containing
\(X_j\), with bounded coefficients. This follows by
correcting the homogeneous layers in order by BCH.
If the monomial contains \(b\ge1\) copies of this letter
and \(a\) other letters, realise its dilate by an exact
word with lengths
\[
               r^{1+a\epsilon/b}\text{ on }X_j,\qquad
                  r^{1-\epsilon}\text{ on the others}.
\]
The exponents add to \(a+b\) on this monomial. Use
\eqref{eq:fixedflag} for the first length and the raw
bound for the others. A common small \(\epsilon>0\)
gives the claimed gain by finite class.

In the differentiated kernel formula for \(X_j X_i f_{i,r}\)
replace the function on the free group by its values
at a fixed smooth section of the quotient, constant on
each fibre. This term integrates to zero. Indeed before
differentiation the smoothing on the free group of a
function factored through this quotient still factors
through it, as does its derivative in \(X_i\).
The \(X_j\) derivative is therefore zero. Only the
oscillation error remains, multiplied by \(r^{-2}\).
This proves \eqref{eq:orderedder} in the required order.

\lead{Several radii at once.}
Set \(R=R_n\) and choose \(\epsilon>0\) so small that
\((1+\epsilon)^m<1+\nu'/2\). For \(1\le r\le R\) put
\[
   q_1=r,\qquad q_{i+1}=\min(q_i^{1+\epsilon},\sqrt{q_i R}),
    \qquad J_n(r)=\int_G\chi_R(g)
                       \prod_i X_i f_{i,q_i}(g)\,dg .
\]
The radii are nondecreasing in \(i\) and
\(|dq_i/d\log r|\le C_m q_i\) almost everywhere.
When differentiating factor \(i\), move \(X_i\) by
parts. The undifferentiated scale derivative costs
\(O(q_i)\) after multiplying by \(dq_i/d\log r\).
The density therefore costs \(O(q_i/R)\).
Hitting an earlier factor \(j<i\) costs at most
\[
             O(q_i q_j^{-1-\nu'})=O(r^{-\nu'/2})
\]
by \eqref{eq:orderedder} and \(q_i\le q_j^{1+\nu'/2}\).
Hitting a later factor costs \(O(q_i/q_{i+1})\).
Since
\[
   q_i/q_{i+1}\le r^{-\epsilon}+\sqrt{q_i/R},
       \qquad q_i/R\le (r/R)^{2^{1-i}},
\]
we have for some \(\zeta>0\)
\begin{equation}\label{eq:movingtail}
 |J_n(\eta R)-J_n(r_0)|\le C_m(r_0^{-\zeta}+\eta^\zeta)
                      \qquad(1\le r_0\le\eta R,\ 0<\eta<1)
\end{equation}
by integrating in \(\log r\).

\lead{The two limits.}
At \(r=\eta R\) each \(q_i\) is a fixed positive multiple
of \(R\) for large \(n\). In the formula
\[
 X_i f_{i,q_i}(g)
   =-q_i^{-1}\int (D_{X_i}^R\varphi)(y)
            \big(f_i(g\lambda\delta_{q_i}y)-f_i(g)\big)\,dy
\]
the superscript \(R\) on the derivative means right
invariant. The blow-down convergence and convergence of the
scaled group laws give the derivative of the limiting
character uniformly for \(g\) in the support of \(\chi_R\).
This gives the product on the right of \eqref{eq:ordered},
with the limiting subtractions.

For fixed \(r_0\) the \(q_i\) eventually equal
\(r_0^{(1+\epsilon)^{i-1}}\). Each difference now tests
the rebased map on a fixed compact set. Weak convergence
of its law and convergence of the subtractions give the
corresponding smoothed product under \(\mu\). Let \(r_0\)
tend to infinity. On each ergodic component the derivative
formula tends in every finite moment to the corresponding
entry of \(A\) with the limiting subtraction, by
Lemma~\ref{le:scaling}. All derivatives are bounded
uniformly by \eqref{eq:orderedder}. Dominated convergence
over components gives the left side with the subtractions.
Letting \(\eta\downarrow0\) in \eqref{eq:movingtail}
proves the asserted equality, including the case of one
factor.
\end{proof}

\subsection{Averaging logarithms}

\begin{proof}[Proof of Theorem~\ref{th:moving}]
First work on \(D_0=V/C\), denoting induced matrices
by bars. Each \(A\) preserves \(C\) by its graded property.
By \eqref{eq:triangular}, \(\bar A-I\) strictly raises
weights. Fix one liftable block \(A_0\) with these
properties from the law. The matrix logarithm below
is a finite polynomial, and
\begin{equation}\label{eq:movinglog}
        \E_\mu\log(\bar A_0^{-1}\bar A)
                          =\log(\bar A_0^{-1}).
\end{equation}
Indeed expand each power of
\(\bar A_0^{-1}\bar A-I\) entry by entry in the adapted
basis, reading products from right to left. The successive
indices never decrease in weight, since both matrices
preserve the upper flag. In each term every random output
weight is at most every later random input weight.
Lemma~\ref{le:ordered} therefore permits replacing
each \(\bar A\) by \(I\) inside that term.
No such replacement for unrelated entries is needed.

For almost every component \(\bar A_0^{-1}\bar A\)
is induced by some automorphism \(H\) of \(\g\), by
composing two Lie lifts. Its logarithm on \(D_0\)
belongs to the image of the linear space of derivations
of \(\g\) on this quotient. Here \(C\) is characteristic
on the first layer, so the induced action is defined also
for derivations by exponentiation. To justify the logarithm
claim even if \(H\) itself is not unipotent, take the
semisimple operator \(H_s\) acting by \(\lambda\) on
the generalised \(\lambda\)-eigenspace of \(H\) over
\(\C\). The bracket of two such spaces lies in the
space for the product of their eigenvalues, by
equivariance of the bracket on the tensor product.
Thus \(H_s\) is a real automorphism. It induces the
identity on \(D_0\) since the induced \(H\) is unipotent.
Consequently \(H_u=H_s^{-1}H\) is a unipotent lift.
Its logarithm is a derivation since
\(\exp(t\log H_u)\) preserves brackets for all integers
\(t\), hence for all real \(t\) by polynomiality.

The expectation in \eqref{eq:movinglog} still lies in
that linear image. We never need a measurable choice
of Lie lifts. Exponentiate a lifting derivation and
postcompose with the chosen isomorphism for \(A_0\).
This gives the required identity on \(V/C\).

If the restrictions to \(C\) agree almost surely,
they are the identity there by \(\E_\mu A=I\).
Use \(D_0=V\) instead and place \(C\) in one last
block above all weights. Now \(A-I\) strictly raises
these blocks. In the expansion of a product, any
nonconstant entry with output in \(C\) must be the
last random entry, since all subsequent entries
acting on \(C\) are deterministic. The last row
in Lemma~\ref{le:ordered} is unrestricted. Thus
\eqref{eq:movinglog} and the proof by derivations work
on all of \(V\). The first block determines the
graded map, finishing the proof.
\end{proof}

\lead{Beyond the quotient.}
The sequel \emph{Moving markings of quasi-isometries}
removes the condition on $C$. Its starting point here is
the common triangular action on $V/C$ for each law coming
from a graded limit. The additional step treats a possibly
varying action on $C$, including its diagonal blocks. It
also uses the same law at several smoothing scales and
the law of a family of coarse inverses.
\section{Examples concerning the markings}\label{sec:examples}

Two choices enter the statement of marked rigidity. The first example
shows what can happen upon abandoning ergodicity. The second explains why
a genuine limit of the cut coefficients cannot be assumed, even on the
Heisenberg group.

\subsection{Why the ergodicity hypothesis matters}\label{sec:mix}
\index{ergodicity}\index{Engel algebra}\index{marking!non-liftable}

Even a single smooth bilipschitz map can have a nonergodic
hull probability whose first mean induces a graded
automorphism admitting no Lie lift. Take the algebra on
\(X,Y,A,B,W,Z\) with only the following non-zero brackets
up to skew symmetry given by
\[
                  [X,Y]=W,\qquad [X,W]=[A,B]=Z .
\]
Write the group in coordinates \((e,v)\) with \(e\)
in the Engel subgroup on \(X,Y,W,Z\) and \(v\) in
the \(A,B\) plane. For its standard area form \(\omega\)
the multiplication is
\[
  (e,v)(e',v')=\big(ee'\exp(\omega(v,v')Z/2),\,v+v'\big).
\]
The associated graded group is the direct product.
A first block fixing \(X,Y\) and multiplying \(A,B\)
by any non-zero \(\lambda\) induces a graded automorphism.
But a Lie lift must send \(Z=[X,[X,Y]]\) to \(Z\)
and \(Z=[A,B]\) to \(\lambda^2 Z\). Indeed the derived
algebra commutes with the plane and with itself.

Choose a smooth angle \(\theta(r)\) zero near zero and
periodic in \(\log r\) for \(r\ge2\), with intervals of
constancy at \(0\) and at \(\pi\) in each period.
With \(R_\theta\) the plane rotation put
\[
 \begin{split}
   f(v)&=R_{\theta(|v|)}v,\qquad
   k(r)=\tfrac12\int_0^r s^2\theta'(s)\,ds,\\
          F(e,v)&=\big(e\exp(k(|v|)Z),f(v)\big).
 \end{split}
\]
Since \(\omega(f,df)-\omega(v,dv)=2\,dk\), the differential
in left frames is the identity on the Engel algebra and
\(df\) on the plane, with zero mixed terms. The plane
map preserves the radius and has inverse with negative
angle. Both differentials are bounded since \(r\theta'(r)\)
is bounded, and all higher derivatives are bounded by
the choice of angle. Thus \(F\) is globally bilipschitz
for the Riemannian metric and has the required smooth bounds.

Base the map at centres of balls of radii tending to infinity
inside the constant-angle annuli. On every fixed ball about
the identity the rebased maps eventually agree with the
homomorphisms \((e,v)\mapsto(e,\pm v)\), respectively,
by the differential computation. Both are fixed points
of rebasing in the same hull. Giving them masses \(3/4,1/4\)
produces precisely \(\lambda=1/2\), impossible for a lift.

\subsection{Divergence of the standard second markings}\label{sec:cutexample}
\index{Heisenberg group}\index{marking!divergence}

Even for smooth bilipschitz maps of the three-dimensional
Heisenberg group, a regular ergodic hull can have
\[
  a_0=I,\qquad q_j(X)=-b_j Z,\quad q_j(Y)=0,\quad
          q_j(Z)=Z,\qquad c\sqrt j\le b_j\le C\sqrt j
\]
for the cuts of Lemma~\ref{le:cuts} on the flag adding
\(Z,X,Y\) in order, with \(0<c<C\).
We use \([X,Y]=Z\) and angular frequencies. Thus even a
subsequence with a finite second limit need not exist.
Every real value of the extended \(X\) coefficient is possible.

\lead{A calculation on a strip.}
Work on \((\R/2\pi\mathbb Z)\times(0,1)\) with normalised
area \(dx\,dy/(2\pi)\). Take smooth real \(A,B\) compactly
supported in \((0,1)\), with \(A\ne0\) and \(B=1\) near
its support. Write \(w\) for the displacement of the
time-\(\epsilon\) flow of the vector field
\[
            V=(H_y,-H_x),\qquad H=A(y)\cos x+B(y)\sin 2x ,
\]
using its lift on the infinite strip. This map preserves
area and is the identity near the edges. We have
\(w=\epsilon V+O(\epsilon^2)\) in each fixed smooth norm.
For \(m\ge1\) let \(\Pi_m\) denote projection on the two
\(x\)-harmonics \(\pm m\), and set
\[
        a_m=\tfrac12\int\omega(\Pi_m w,\partial_x\Pi_m w)
                        =\int(\Pi_m w_2)\det Dw ,
\]
where \(\omega\) is the standard area form.
Indeed the first expression is
\(-\int(\Pi_m w_2)\partial_x w_1\) by integration by
parts. Use \(\partial_x w_1=-\partial_y w_2-\det Dw\)
and the zero boundary term for \((\Pi_m w_2)^2\).
The full sum is zero. The expression with no projection
equals \(\int w_2\det Dw=0\) by integrating
\(d(w_1w_2\,dw_2)\), and the zero harmonic contributes
nothing to the first expression.

In contrast the tail starting at two has a fixed sign
for small \(\epsilon>0\). Specifically,
\begin{equation}\label{eq:packets}
 a_2=-\epsilon^3\int_0^1(A')^2\,dy+O(\epsilon^4),
       \qquad |a_m|\le C_M\epsilon^4 m^{-M}\quad(m\ge3).
\end{equation}
The coefficient of \(\cos 2x\) in
\(\det DV=\det D^2H\) is \(((A')^2-AA'')/2\).
Multiply by \(\Pi_2 V_2=-2B\cos 2x\) and integrate.
For \(m\ge3\) the linear displacement has no such harmonic,
so smooth Fourier decay of the quadratic remainder gives
the stated estimate.

\lead{An ergodic family.}
Choose an irrational \(0<\alpha<1\) and widths
\(R_k=2^k-\alpha\), \(k\ge1\). Tile the \(y\)-axis
by stationary strips as follows. On a two-sided independent
sequence choose each type \(k\) with probability proportional
to \(R_k^{-3/2}\) and each phase independently and uniformly
modulo \(2\pi\). Over the shift on this sequence take
the suspension of roof \(R_k\) at a symbol of type \(k\),
with normalised product measure times Lebesgue measure
along the roof. The mean roof is finite. Thus the probability
that the origin lies in a type \(k\) strip is
\(\delta_k=C_0R_k^{-1/2}\), where
\(C_0^{-1}=\sum_k R_k^{-1/2}\). Conditional on this type
the relative height and phase are independent and uniform.
Vertical translation is the suspension flow. It is ergodic,
since invariant functions are constant along each roof
and then invariant under the shift. Horizontal translation
by \(t\) adds \(t/R_k\) to each phase of type \(k\).
This preserves the probability and commutes with the
suspension flow.

In a strip of type \(k\), lower edge \(y_0\) and phase
\(\varphi\), use the plane map
\[
       f(x,y)=(x,y)+R_k w(x/R_k+\varphi,(y-y_0)/R_k).
\]
The pieces fit smoothly and preserve their strips and
area. The first differential and its inverse are uniformly
bounded. Each derivative of order \(d\ge2\) costs
\(O_d(R_k^{1-d})\). The differential is stationary with
mean \(I\) by periodicity and the boundary values.

Use Heisenberg coordinates \((v,z)\) with central product
term \(\omega(v,v')/2\), and let the action factor through
the plane. This is the area-preserving case of the lift of
Balogh, Hoefer-Isenegger and Tyson \cite{BHT}*{Theorem 1.6 in the preprint}.
We give the formula
to fix the sign and the dependence on the sample. Lift \(f\) to
\[
       F(v,z)=(f(v),z+h(v)),\qquad
                  dh=\tfrac12\big(\omega(f,df)-\omega(v,dv)\big).
\]
The form is closed by area preservation. Use the radial
primitive based at zero. In left frames the differential
is block diagonal with entries \(Df,1\), giving the
uniform smooth bounds and bilipschitz estimates.
Base each map by left translating its value at the
identity to the identity. The cocycle property follows
since rebasing gives exactly the translated differential
and the same initial value. This gives regular ergodic
data. One can equivalently push the probability to
the compact closure of the based maps. Spectral projections
of the flows preserve the closed subspace coming from
that factor, so the cuts of the velocity are unchanged.

\lead{Evaluating the cuts.}
The centre acts trivially. Off the \(X\)-invariants
the cut keeps frequencies of modulus at least \(1/j\)
on the \(X\) flow, and on the \(X\)-invariants it uses
the \(Y\) flow. The first velocity error on \(X\)
is \(\partial_x w\) in normalised coordinates. Its
non-zero harmonics on type \(k\) have frequencies
of modulus \(m/R_k\). Thus off the \(X\)-invariants
the primitive \(u_j^0\) on this strip is precisely
\[
                        R_k\sum_{m\ge R_k/j}\Pi_m w
\]
by inversion of \(D_X\). Its invariant part pairs
to zero with the first velocity error on \(X\).
The second velocity vanishes on horizontal inputs.
Consequently \eqref{eq:secondmark} gives
\[
         q_j(X)=C_0 Z\sum_{k\ge1} R_k^{1/2}
                                      \sum_{m\ge R_k/j} a_m .
\]
For each positive integer \(j\) exactly one width \(R_k\)
satisfies \(j<R_k\le2j\), since \(\lceil R_k\rceil=2^k\).
Smaller widths give zero by the full sum identity.
This one gives the tail starting at two.
For \(l\ge1\) we have
\(2^lR_k<R_{k+l}\le2^{l+1}R_k\), so the retained
harmonics at the larger widths exceed \(2^l\).
Their entire contribution has size at most
\[
        C_M\epsilon^4 R_k^{1/2}
                         \sum_{l\ge1}2^{(3/2-M)l}.
\]
Fix \(M=3\) and use \eqref{eq:packets} with small
fixed \(\epsilon>0\). This proves the claimed growth.

Reflect all phases by \(\varphi\mapsto\pi-\varphi\).
This transformation preserves the law and commutes with
both cuts since it reverses \(X\) and commutes with \(Y\).
For \(P=\operatorname{diag}(-1,1)\) the Hamiltonian changes
sign under reflection of \(x\), hence
\(w(\pi-x,y)=Pw(x,y)\). The first errors on \(X,Y\)
therefore transform by \(-P,P\), respectively.
By uniqueness the primitive transforms by \(P\).
The \(Y\) pairing changes sign and its mean vanishes.
The assertion on \(Z\) follows directly from the differential.
Thus the extended maps are precisely the central shears
\(X\mapsto X+bZ\), fixing \(Y,Z\), for arbitrary \(b\in\R\).

Even the choice of cuts matters. On the non-zero \(X\)
spectrum omit additionally the frequencies
\(\pm m/R_k\) for \(R_k>j,\ m\ge1\). These projections
still increase strongly to the full non-zero part.
Each frequency is affected by at most one type since
the ratios of distinct widths are irrational, and
the inverse of \(D_X\) still has norm at most \(j\).
Now each strip contributes either all harmonics or
none. Hence \(q_j(X)=0\) for every \(j\).

\subsection{Different convergent limits with a strict power gain}

The example has a variant with \(N=\h\) and \(E=0\)
in the intrinsic comparison, even though the two choices
of cuts give different second markings. In each strip
replace \(\epsilon\) by \(\epsilon_k=\epsilon R_k^{-a}\)
with \(0<a\le1/6\). The action and the bounds on the
maps are unchanged. In a strip of width \(R_k\) the
difference of displacements at points a distance \(l\)
apart is bounded by
\[
             C\epsilon\min(R_k^{1-a},lR_k^{-a})
                             \le C\epsilon l^{1-a}.
\]
Between strips use the respective boundary points on the
joining segment, since the displacement vanishes there.
Thus the whole first increment has a uniform strict power
on the group.

Yet no non-zero row \(x=(x_1,x_2)\) of the first error has
an \(L^2\) primitive. On type \(k\) the first harmonic of
such a primitive on the \(X\) flow would have to be that
of the scalar displacement, since their difference on
this type is \(X\)-invariant. In normalised coordinates
this harmonic equals
\[
     R_k\epsilon_k\big(x_1 A'(y)\cos t+x_2 A(y)\sin t\big)
                           +O_x(R_k\epsilon_k^2),
\]
where \(t\) is the phase. This comparison can be made
separately on each \(X\)-invariant type event, where the
displacement is bounded. Its contribution to the squared
norm is at least \(c_x\epsilon^2\delta_k R_k^{2-2a}\)
for all sufficiently large \(k\), a divergent sum.
A proper attained ideal would have proper horizontal
image by nilpotent generation. A row killing that image
would acquire a primitive by the first-layer gauge
formula. Thus \(N=\h\), and the power bound gives
\(V_1=E=0\).

For the unique \(k\) with \(j<R_k\le2j\), the same
calculation of the cuts gives
\[
 q_j(X)=\left(-C_0\epsilon^3 R_k^{1/2-3a}
         \int_0^1(A')^2\,dy+O(\epsilon^4 R_k^{1/2-4a})\right) Z.
\]
The bound on the larger widths follows as before since
\(\epsilon_{k+l}\le\epsilon_k\). At \(a=1/6\) the standard
cuts give a non-zero ordinary limit and the modified cuts
give zero. For \(a<1/6\) the standard coefficient still
diverges. Thus even a strict sublinear power and a trivial
stable subspace do not make \(q_*\) independent of the cuts.
\section{A sharp growth test for the second marking}\label{sec:threshold}

We determine exactly when a growth envelope alone forces convergence for
every choice of cuts. The upper estimate is a sum of pairings on dyadic
intervals. For sharpness we arrange that successive intervals contribute
small central shears in prescribed directions.

Only the stationary first increment and the cuts of
\S\ref{sec:hull} are needed for this section. Put
\[
             f^0(g)=\pi_1\log\coc(g)-a_0\log g .
\]
This is an additive cocycle with velocity $\eta^0$. Use
a nondecreasing function $w:[1,\infty)\to(0,\infty)$
with $w(r)/r$ nonincreasing.

\begin{thm}\label{th:threshold}
\index{growth!second marking}\index{Heisenberg group}\index{central shear}
\notation{f0}{f^0}{ordinary first error}
Suppose $\sup_{|g|\le r}\|f^0(g)\|_2\le Cw(r)$ for $r\ge1$.
If
\begin{equation}\label{eq:threshold}
               \int_1^\infty \frac{w(r)^2}{r^2}\,dr<\infty ,
\end{equation}
then $q_j$ in \eqref{eq:secondmark} converges to the same
value for every choice of common cuts. For the standard flag
cuts with angular threshold $1/j$ we always have
\begin{equation}\label{eq:markrate}
  \|q_j\|\le C'\left(1+
                \sum_{0\le n\le\log_2 j}2^{-n}w(2^n)^2\right).
\end{equation}

If \eqref{eq:threshold} fails, there is a regular ergodic
hull of smooth bilipschitz self-maps of the three-dimensional
Heisenberg group with $a_0=I$ and even
\[
              \sup_{|g|\le r}\|f^0(g)\|_\infty
                              \le C'\min(w(r),\sqrt r)
\]
for which \emph{every} central shear is an ordinary
subsequential limit of the second markings on one sequence
of standard flag cuts. The least ideal is the full algebra
and the stable space $E$ is zero.
\end{thm}

For example, even $w(r)=\sqrt{r/\log(2+r)}$ permits all
these limits. For $w(r)=\sqrt r$ the logarithmic upper bound
in \eqref{eq:markrate} is attained in another choice of
the same construction.

For a general nondecreasing positive envelope one can use
$w_*(r)=r\inf_{1\le t\le r}w(t)/t$ in the criterion.
This is nondecreasing with $w_*(r)/r$ nonincreasing.
Indeed terms with $t$ beyond a previous endpoint are
bounded below by the value of $w$ at that endpoint.
The original bound implies a bound by $2C w_*$ by splitting
a geodesic into at most $\lceil r/t\rceil$ pieces of length
at most $t$ and using stationarity. Conversely $w_*\le w$.

\subsection{Pairings along one flow}

Fix $Y\in\g$. Let $f_1,f_2$ be real centred additive
increments on this flow with velocities $\alpha_1,\alpha_2$
and bounds $\|f_i(t)\|_2\le Cw_i(\max(1,|t|))$ for
functions as above. Suppose $p_j=P_jp_j$ satisfies
$D_Yp_j=P_j\alpha_1$.

\begin{lem}\label{le:pairing}
\index{cut!convergence}
If $\sum_{n\ge0}2^{-n}w_1(2^n)w_2(2^n)<\infty$,
then $\E[p_j\alpha_2]$ converges independently of the cuts.
\end{lem}
\begin{proof}
Set $a_r=-r^{-1}\int_0^r f_1(t)\,dt$ and define $b_r$
using $f_2$. Then $\|a_r\|_2\le Cw_1(r)$ and
$\alpha_1-D_Ya_r=f_1(r)/r$ by additivity, and similarly
for $b_r$. With $h=P_j(a_{2r}-a_r)$ we get
\begin{equation}\label{eq:oneflow}
 |\E[h\alpha_2]|
   \le \|h\|_2\|\alpha_2-D_Yb_r\|_2+\|D_Yh\|_2\|b_r\|_2
   \le Cw_1(r)w_2(r)/r .
\end{equation}
For $h=P_j a_r-p_j$ the bound becomes
$C(w_1(r)+\|p_j\|_2)w_2(r)/r$. This goes to zero at
fixed $j$ along dyadic radii. Thus the series of the cut
differences with the initial term sums to $\E[p_j\alpha_2]$.
Its summable majorant and strong convergence on centred
coefficients give the common limit
$\lim_n \E[a_{2^n}\alpha_2]$.
\end{proof}

Apply the lemma on basis flows to each pair of rows in
\eqref{eq:secondmark}. The dyadic condition with $w_1=w_2=w$
is equivalent to \eqref{eq:threshold} by comparison on dyadic
intervals. For standard cuts $\|u_j^0\|_2\le Cw(j)$.
Indeed on a flag summand use its defining flow $X$ and
average $\|(S_{\exp(tX)}-1)u_j^0\|_2^2$ there over
$0\le t\le j$. This bounds the squared norm there from
below up to a constant since $2-2\sin v/v$ is bounded
below away from zero for $|v|\ge1$. The difference on
this summand is the projection of $f^0(\exp(tX))$ by
integration. The upper bound follows from the assumption
and $w(Cr)\le Cw(r)$ for $C\ge1$. Now stop the preceding
sum at the largest dyadic $r\le j$ and use
\eqref{eq:oneflow} also with $P_j a_r-p_j$. This proves
\eqref{eq:markrate} without any summability hypothesis.

\subsection{Periodic contact maps at different scales}

For the converse use coordinates with multiplication
\[
  (x,y,z)(x',y',z')=(x+x',y+y',z+z'-yx').
\]
Thus $X=\partial_x-y\partial_z,\ Y=\partial_y,\ Z=\partial_z$
are the left fields. Use the horizontal section on $X,Y$
and write $\omega$ for the standard area on that plane.
Let $\Gamma$ be the integer lattice. Choose non-zero real
$A\in C_c^\infty(0,1)$ and extend the function
$H=A(y)\sin(2\pi z)$ on $0<y<1$ by left $\Gamma$-periodicity.
Explicitly on $i<y<i+1$ replace $y,z$ by $y-i,z+ix$.
Let $F_t$ be the time-$t$ map of
\[
                        (YH)X-(XH)Y+H Z .
\]
This is a contact flow since the Lie derivative of
$dz+y\,dx$ is $(ZH)(dz+y\,dx)$. It commutes with the
lattice action. All estimates for the displacement
$g^{-1}F_t(g)$ on a fixed compact time interval can
therefore be made on a compact quotient.

The first variation $v$ of its horizontal displacement is
\[
       v=(A'(y)\sin(2\pi z),\,2\pi yA(y)\cos(2\pi z))
                                    \qquad(0<y<1).
\]
Its components have only the two central frequencies
$\pm 2\pi$ and its covariance is positive definite.
With normalised Haar probability on the quotient,
\begin{equation}\label{eq:heisstep}
 \tfrac12\E\omega(v,Xv)=-c,\qquad
 \tfrac12\E\omega(v,Yv)=0,\qquad
 c=2\pi^2\int_0^1 y A(y)^2\,dy>0 .
\end{equation}
Indeed the first integrand before halving is
$4\pi^2 y^2 A A'$ and the second averages to zero in $z$.
Conjugating $F_t$ by powers of the lattice-preserving
graded rotation $(x,y,z)\mapsto(-y,x,z+xy)$ allows the
two coefficients to be $c e$ with $e$ any signed coordinate
vector. The central frequencies and the covariance lower
bound persist.

Fix a transcendental $\lambda>2$, $R_k=\lambda^k$,
$k\ge1$. Choose $0\le a_k\le1$ and signed unit coordinate
vectors $e_k$. With a small fixed $\epsilon>0$ put
$t_k=\epsilon\sqrt{a_k/R_k}$. Let $F_k'$ denote the
corresponding rotated time-$t_k$ map dilated by $R_k$,
that is, conjugated by $\delta_{R_k}$. On
$\Omega_k=(\delta_{R_k}\Gamma)\backslash H_3$, where
$H_3$ denotes this Heisenberg group, put
\[
           c_k(\omega_k)=h^{-1}F_k'(h),
           \qquad \omega_k=(\delta_{R_k}\Gamma)h .
\]
The right translation action on the product of the $\Omega_k$
with product Haar probability is ergodic. On each finite
product the centre frequencies are $2\pi\sum m_k/R_k^2$.
Rational independence implies by Fourier expansion on the
central tori that an invariant function factors through
the horizontal tori. There rational independence of the
$1/R_k$ gives constancy. Conditional expectations on
successive finite products commute with translations, so
the assertion follows by density.

Define $b_0=1$ and on the product write
\[
  b_k(\omega)=b_{k-1}(\omega)c_k(\omega_k b_{k-1}(\omega)),
 \qquad
  \coc_k(g)=b_k(\omega)^{-1}g b_k(\omega g),
 \qquad d_k(\omega)=\pi_1\log(b_{k-1}^{-1}b_k).
\]
Put $\coc_0(g)=g$. These are stationary cocycles.
The new map $\coc_k$ is the composition of $\coc_{k-1}$
with the based map $u\mapsto F_k'(h)^{-1} F_k'(hu)$ at
a representative $h$ of $\omega_k b_{k-1}(\omega)$.
In left frames the differential of this based map is
$I+O(t_k)$ and all further derivatives of the differential
are $O_m(t_k)$, uniformly in the base. Indeed on the
normalised compact quotient these are smooth time estimates.
Under dilation the horizontal-to-vertical block stays zero
by contact, the opposite block gains $R_k^{-1}$ and every
further differentiation gains an inverse power of $R_k$.

Since $\sum t_k<\infty$, the compositions converge smoothly
on compact sets, with uniform bounds on the differentials,
their inverses and higher derivatives. For the first derivative
use the product bound, and for each higher order the chain
rule multiplies the highest derivative so far by $I+O(t_k)$
and adds $O_m(t_k)$ times products of bounded lower order
terms. Basing gives convergence of the values on compact sets
by integrating the equations there. The common bilipschitz
bounds give surjectivity of the limit by taking limits of
bounded preimages. Thus the limit $\coc$ is a regular
ergodic family of smooth contact maps. One may push its
probability to the compact closure of the based maps.
The spectral cuts below preserve the closed subspace coming
from this factor, since they are defined by the action.

\subsection{The standard cuts see individual frequencies}

In horizontal coordinates the error from the identity is
the sum of the differences $d_k(\omega g)-d_k(\omega)$.
Writing $r\ge1$ for a bound on $|g|$, we have
\begin{equation}\label{eq:heiserror}
 |d_k(\omega g)-d_k(\omega)|
       \le C t_k\min(R_k,r).
\end{equation}
Indeed the amplitude is $O(R_k t_k)$ and the derivatives
along the action are $O(t_k)$ by the composition formula.
In particular the first marking is the identity by averaging.
The centred $d_k$ lie in successive orthogonal differences
of the finite-coordinate spaces. Given the earlier variables
the argument $\omega_k b_{k-1}$ still has Haar law. These
differences of spaces are preserved by differentiation and
by every spectral cut of the flag.

For $I=X,Y$ contact gives $\pi_2\Theta_I=0$. Thus for
the standard cuts $P_j$ for $Z,X,Y$, respectively, at
angular threshold $1/j$,
\begin{equation}\label{eq:heisseries}
                   q_j(I)=\tfrac12 Z\sum_{k\ge1}
                               \E\omega(P_jd_k,D_I d_k).
\end{equation}
First take finite sums, using orthogonality for cross terms.
Their velocities converge uniformly by \eqref{eq:heiserror}
and the derivative bound. At each fixed $j$, the bounded
inverse on each flag summand gives convergence in $L^2$
of the cut primitives.

Let $v_k$ be the rotated first variation evaluated on
$\delta_{1/R_k}\omega_k$ alone, and set $d_k^0=R_k t_k v_k$.
The key uniform comparison is
\begin{equation}\label{eq:heiscompare}
 \|d_k-d_k^0\|_\infty\le C\epsilon^2,\qquad
 \|D_I d_k\|_\infty+\|D_I d_k^0\|_\infty\le C t_k .
\end{equation}
For the first inequality Taylor expansion costs
$O(R_k t_k^2)$. In the product for $b_{k-1}$ the two
horizontal coordinates are $O(\epsilon\sqrt{R_k})$ and
the central coordinate is $O(\epsilon R_k^{3/2})$.
Indeed each factor has respective bounds $C R_i t_i$
and $C R_i^2 t_i$, and the extra cross products cost
$O(\epsilon^2 R_k)$. After dilation by $1/R_k$ this
element is within $O(\epsilon/\sqrt{R_k})$ of the identity
in the Riemannian metric. Removing its right translation
in $v_k$ costs at most this times $C R_k t_k$ by smoothness
on the compact quotient. This gives the first comparison,
and the derivative estimates were noted above.

In \eqref{eq:heisseries} replacing $d_k$ in both slots
by $d_k^0$ costs at most $C\epsilon^2 t_k$, uniformly in
$j$. In the second slot move $D_I$ by parts to the first
and commute it with $P_j$. These errors are summable and
each has a limit by strong convergence. On $d_k^0$ the cut
acts by zero or identity according as $2\pi/R_k^2$ is below
the threshold or not. Write $q_j^{\rm hor}$ for the two real
coefficients of $q_j(X),q_j(Y)$ along $Z$. By
\eqref{eq:heisstep} there is a constant vector $b$ with
\begin{equation}\label{eq:heiswalk}
             q_j^{\rm hor}=b+c\epsilon^2
                 \sum_{R_k^2\le2\pi j} a_k e_k+o(1).
\end{equation}
We also have $q_j(Z)\to Z$ since the curvature error on $X,Y$
in the proof of Corollary~\ref{co:second} tends to zero
before extending the limit. Every sufficiently large partial
sum index occurs in \eqref{eq:heiswalk}. Taking all $a_k=1$
and a fixed direction already gives the logarithmic growth
claimed at $w(r)=\sqrt r$, by geometric summation in
\eqref{eq:heiserror}.

\subsection{Respecting the growth envelope}

Suppose now that \eqref{eq:threshold} fails. Put
$b_k'=\min(1,w(R_k)/\sqrt{R_k})$. Then
$\sum (b_k')^2=\infty$ by comparison on the geometric
intervals. Also $b_i'\le b_k'\lambda^{|i-k|/2}$.
Choose the set of indices
\[
  \mathcal I=\{i:b_i'\ge b_j'\lambda^{-|j-i|/4}
                                     \text{ for every }j\}.
\]
It satisfies
\begin{equation}\label{eq:heisselect}
 \sum_{i\in\mathcal I}(b_i')^2=\infty,\qquad
 \sum_{i\in\mathcal I}b_i'\lambda^{-|i-k|/2}
                                      \le C_\lambda b_k' .
\end{equation}
Indeed at each $k$ a maximum of
$b_i'\lambda^{-|i-k|/4}$ is attained at a selected index
by the triangle inequality. If the restriction to $\mathcal I$
were square summable, convolution with the summable geometric
kernel would give the same on all indices. For the other
estimate take the nearest selected $i\ge k$ if it exists.
For $j\ge i$ the selection inequality gives
\[
 b_j'\lambda^{-(j-k)/2}
       \le b_i'\lambda^{-(i-k)/2}\lambda^{-(j-i)/4}
       \le b_k'\lambda^{-(j-i)/4}.
\]
Sum on this side and apply the same argument on the other.

Use $0\le a_k\le(b_k')^2$ on $\mathcal I$, zero elsewhere.
Summing \eqref{eq:heiserror} at $r=R_k$ now gives a bound
$C\epsilon\sqrt{R_k}\,b_k'$ by \eqref{eq:heisselect}.
Monotonicity and the ratio condition interpolate to all
$r\ge1$. The available step lengths in \eqref{eq:heiswalk}
have divergent sum. Choose the directions and lengths to
visit a countable dense subset of the plane with arbitrarily
late visits to each open ball. Each move can be completed in
finitely many axis-parallel steps, shortening the last step
on a segment as needed. Adding a convergent sequence to these
partial sums still gives the whole plane as the set of finite
subsequential limits. This proves the assertion about shears.

Finally this choice has $\sum a_k=\infty$ since the partial
sums are unbounded. For any non-zero horizontal row the variance
of that row of $d_k$ is at least a positive constant times
$R_k^2t_k^2$ by the covariance of the first variations, Taylor
expansion and conditional Haar law. Thus no such row of the
increment has an $L^2$ primitive. Otherwise projection onto
the first $n$ factors would give the centred sum of the
corresponding first $n$ displacements up to a constant by
ergodicity. Its variance tends to infinity by orthogonality.
As in \S\ref{sec:cutexample}, this forces the full least ideal,
and the square-root bound gives $E=0$. This completes the proof
of Theorem~\ref{th:threshold}.
\section{Compatibility and freedom of the lift}\label{sec:choices}

We describe the choices allowed by the proof of
Theorem~\ref{th:main}. Fix the regular ergodic hull, the
least ideal $N$ of Lemma~\ref{le:least}, a realising gauge $b$
centred on ordinary abelianisation and the same scalar extension
$\mathsf L$ for every coordinate used together. It can be
extended linearly to all real sequences. Write $J=N_2$,
$Z=N_3$, allowing zero, so $[J,J]=[\h,Z]=0$.
This section is a consequence of the proof. No conclusions
about uniqueness are assumed there.

\subsection{The same lift at every attained ideal}

For an attained ideal $L$ write $L_j=\gamma_j L$.
For a gauge $b'$ attaining it, denote the Lie map of
Corollary~\ref{co:second} by $A_{2,L,b'}$.

\begin{prop}\label{pr:simultaneous}
\index{marking!simultaneous}
The isomorphism $B$ of \S\ref{sec:lift} satisfies
\[
                  B\bmod L_3=A_{2,L,b}
                         \quad\text{for every attained }L .
\]
Changing to any other gauge attaining $L$ and centred on
ordinary abelianisation conjugates this equality by a
constant from $[H,H]$. Thus one can normalise each such
gauge by a constant from this subgroup to have exact equality.
\end{prop}
\begin{proof}
As $N\subset L$, the chosen $b$ attains $L$.
The maps $N/N_2\to L/L_2$ and $N_2/N_3\to L_2/L_3$
intertwine the actions through the same mean $A$, and
respect the graded two-brackets. The cut primitives project
by uniqueness. Thus the entire sequence in
Corollary~\ref{co:second} projects, and extending the
limit commutes with projection. This proves the first assertion.

For the change of gauge use $V_L=L/L_2$, $W_L=L_2/L_3$,
with actions $\rho,\rho_2$ and bracket $\beta$ for this
ideal only. As in Lemma~\ref{le:least}, write the new gauge
as $b\exp(t)h$ with $t$ valued in $L$, $u=t\bmod L_2$
centred, and $h$ constant. Ordinary centring gives
$h\in[H,H]$. Before the final constant let $\eta,p^{(j)}$
denote the old error on $V_L$ and its cut primitive,
respectively. They change by $d_\rho u,P_j u$. The
mean changes in $W_L$ by
\[
 \rho_2\bar t-\E\beta(u,\eta)-\tfrac12\E\beta(u,d_\rho u),
        \qquad \bar t=\E t\bmod L_3\in W_L ,
\]
by the logarithmic derivative modulo $L_3$. Here
$(\rho_2\bar t)(X)=\rho_2(X)\bar t$. By the twisted product
rule and self-adjointness,
\[
 \E\beta(p^{(j)},d_\rho P_j u)=
       \rho_2\E\beta(p^{(j)},u)+\E\beta(P_j u,P_j\eta).
\]
Expanding the second correction and using $P_j u\to u$
shows that the total change is $\rho_2 z$ with
\[
 z=\bar t+\tfrac12\mathsf L\big((\E\beta(p^{(j)},u))_j\big).
\]
Taking any lift of $z$ to $L_2$, the new second map,
including the constant, is
$\Ad_{(\exp(z)h)^{-1}} A_{2,L,b}$. Here $W_L$ need
only be abelian and the action is on $\h/L_3$.
\end{proof}

\lead{The horizontal formula.}
Fix a linear section of $\gr_1\g$ in $\g$ and use its
image as the complement where $L_j$ is set to zero in
\S\ref{sec:lift}. On this section the full isomorphism is
\begin{equation}\label{eq:horlift}
       B=A+\mathsf L\left(
            \left(\E\left([a_j,\xi]-\tfrac12[a_j,d_Aa_j]\right)
                                                   \right)_j\right).
\end{equation}
Indeed the central correction vanishes there. For $Z=0$
the same formula follows from \eqref{eq:cutK2}. The cut
sequence is independent of the lift of $p^{(j)}$ to $a_j$
on the cut in the first derivative graph space. For a
change by $t_j$ in $J$ on that cut,
\[
  \E[t_j,\xi]=\E[t_j,d_Aa_j]=\E[a_j,d_A t_j].
\]
The first equality uses orthogonality and $[J,J]=0$.
For the second use the product rule on $[a_j,t_j]$
with central values. This proves the independence on
expanding \eqref{eq:horlift}. Since the section generates,
the full prescription determines one map. If only
$A_{2,N,b}$ is prescribed, all its lifts instead differ
by arbitrary elements of $\Hom(\gr_1\g,Z)$ by centrality.

\subsection{Changing the cuts and the extension}

\begin{thm}\label{th:ambiguity}
\index{derivation}\index{marking!ambiguity}
Fix a gauge $b$ attaining the least ideal. Allow different systems of common
cuts and linear extensions. If $B,B'$ lift the corresponding
maps $A_{2,N,b}$, then
\[
 B'B^{-1}=I+D_0,\qquad D_0\in\operatorname{Der}(\h),\qquad
                   D_0\h\subset J,\quad D_0J=0 .
\]
Thus any two such changes compose by addition of the
derivations. When the ordinary second marks agree,
$D_0\h\subset J\cap\gamma_3\h$.
\end{thm}
\begin{proof}
Put $\Delta=B'-B$. We have $\Delta\g\subset J$, and
$B\dd=B'\dd=N$ by projection modulo $J$. We show
$\Delta[\dd,\dd]=0$. This is immediate when $Z=0$.
Otherwise take $q\in\mathcal O$ with the normal coordinates
of Theorem~\ref{th:diag}. Use $\psi(j)(v)=q[v,j]$
on $J$, vanishing on $Z$. Put $u_i=x_i f$, $v_i=p_i f$.
On a flow $Y\in\dd$ the $i$th coefficient of the
second correction after applying $\psi$ is
\begin{equation}\label{eq:offdiag}
 \tfrac12\E\big((x_i p^{(j)})p_i\eta_Y
                    -(p_i p^{(j)})x_i\eta_Y\big)
           =\E\big((x_i p^{(j)})p_i\eta_Y\big)
\end{equation}
before extending the limit. Use $\rho_Y=0$ and integrate
by parts after projecting both factors.

We claim this pairing has a common limit whenever
$x_i(aY)=0$. Write $Y$ as the sum of a multiple of the chosen
lift of $s_i$ and a vector over $\ker x_i\cap\ker p_i$.
On the first flow the power infima for $u_i,v_i$ are at most
$1/5,2/3$ by \eqref{eq:finalinner} and the passive estimate
in \S\ref{sec:heat}. On the second they are at most $1/6,2/3$
by Lemma~\ref{le:rowkernel}, since $\sigma\le1/5$.
Both sums are strictly less than one. Apply
Lemma~\ref{le:pairing} on each flow and use linearity in $Y$.

It follows that for each $i$, the $i$th coefficient of
$\psi(\Delta Y)$ on $\dd$ is a constant multiple of
$x_i(aY)$. Thus for $X,Y\in\dd$,
\[
 q\Delta[X,Y]=\psi(\Delta Y)(aX)-\psi(\Delta X)(aY)=0 .
\]
Here the difference takes values in $Z$, and $\mathcal O$
spans $Z^*$. Hence $D_0=\Delta B^{-1}$ vanishes on
$J=B[\dd,\dd]$. Because $J$ is abelian, the automorphism
condition for $I+D_0$ is now exactly the derivation
condition for $D_0$. Equality of the ordinary second
marks gives the stated extra containment.
\end{proof}

There is also a quotient with a unique ordinary second mark.
When $Z\ne0$, every ordinary second row killing
$\pi_2\beta(S,V)$ gives the same limit for all cuts.
Indeed in \eqref{eq:gaugemark} its alternating form factors
through $V/S$. All the corresponding first rows are ordinary
additive on $G$ and have powers strictly below $1/2$ by
Theorem~\ref{th:third}. Apply Lemma~\ref{le:pairing}
on each basis flow. For $Z=0$ the statement with $S=V$
follows directly from \eqref{eq:gaugemark}.

\subsection{The complete set of values}

We finish with an exact description in terms of scalar
spectral projections. It distinguishes ordinary limits
from the extra freedom allowed by a linear extension.

Fix a finite-dimensional tuple of data in a space $\mathcal Y$.
It may include the ordinary and any finitely many intrinsic
second markings, as well as the entire Lie isomorphism
constructed in \S\ref{sec:lift}. Fix all gauges, linear
sections and the right inverse $s$ of the bracket. For
this last entry use on a common cut $P$ the cochain
\[
            A+K_P-\E[a_P,Q(\xi)]\,s\,p_{\rm der},
\]
where $p_{\rm der}$ projects onto $[\g,\g]$ along the
chosen generating section. The last term vanishes if
$Z=0$. Before extending the limit write the tuple as
$C_0+F(P)$, putting all terms independent
of $P$ in $C_0$. Thus $F(P)$ is the collection of the
expectations involving cut primitives.

Use a standard increasing sequence of flag cuts $Q_m$ of
Lemma~\ref{le:cuts}, $Q_0=0$, and put $E_m=Q_m-Q_{m-1}$.
These projections commute with any orthogonal projection
commuting with the action, by construction from invariant
subspaces of subgroups and spectral projections of flows.
For $\ell\in\mathcal Y^*$ put
\[
 v_m(\ell)=\sup_{T\le E_m}|\ell F(T)|,\qquad
 \mathcal C=\{\ell:\textstyle\sum_m v_m(\ell)<\infty\},
\]
where $T$ ranges over orthogonal projections commuting
with the action. Each such subprojection has cut primitives,
by projecting those for $E_m$. The supremum is finite by
contractivity on these fixed fields.

\begin{thm}\label{th:allchoices}
\index{cut!limit extension}\index{marking!affine space}
The set of tuples attainable by all common cuts and extensions
is the affine space
\[
  \left\{y\in\mathcal Y:
       \ell y=\ell C_0+\sum_m\ell F(E_m)
                               \quad(\ell\in\mathcal C)\right\}.
\]
One increasing sequence of cuts suffices to realise the
whole set by varying the common scalar extension. Prescribing
the ordinary second mark takes the corresponding affine slice.
\end{thm}
\begin{proof}
For each of the twisted or ordinary primitives $p_P$,
uniqueness on the intersection gives $E_m p_P=P p_{E_m}$.
Every entry of $F$ is a pairing of two projected fields,
or of one projected field with one fixed field. This includes
\eqref{eq:horlift} by the formula for $d_A a_j$ preceding
\eqref{eq:cutK}. For the central correction use that
$Q(\xi)\in L^2$ by the fourth moments of $\xi$. Thus
\[
                       F(P)=\sum_m F(P E_m)
\]
absolutely by Cauchy--Schwarz at fixed $P$. The same
orthogonality gives additivity on finite orthogonal sums.
On a fixed band $F(P E_m)$ depends continuously on $P$
for strong convergence. Dominated convergence therefore
gives the claimed common limit for every $\ell\in\mathcal C$.

Choose a Euclidean structure and put $W'=\mathcal C^\perp$
using the identification with the dual. For any non-zero
$w\in W'$ the numbers $|\ang{w,F(T)}|$ are unbounded on
projections in finitely many bands after any starting index.
Indeed the suprema have divergent sum, so one of the two
signs gives unbounded finite sums of contributions from
different bands.

Construct an orthonormal basis $u_i$ of $W'$ in succession.
In the remaining space $W_i'=W'\cap\spanlin(u_1,\ldots,
u_{i-1})^\perp$ take a sequence of finite-band projections
$T_{i,k}$ starting arbitrarily far out, for which the
projections of $F(T_{i,k})$ onto $W_i'$ tend to infinity
in norm. After passage to a subsequence their normalisations
converge to a unit vector $u_i$ there.

Visit each $i$ cyclically, appending two cuts each time,
\[
                         Q_n,\qquad Q_n+T_{i,k}.
\]
Take $n$ above all previously used bands and then $k$
successively large with the new bands after $n$. This
sequence increases strongly to the complement of the
constants. If $W'=0$ take the standard cuts alone.
Any functional bounded on the resulting tuples kills
each $u_i$. Indeed subtract the consecutive values on
visits to $i$ and divide by the norm of the projection of
$F(T_{i,k})$ onto $W_i'$. Its component in $\mathcal C$
tends to zero by tail summability, and the previous
directions are already killed by induction. This gives
$\ell u_i=0$.

Thus on this sequence the convergent linear combinations
are exactly $\mathcal C$. In the quotient of all real
sequences by the convergent ones the coordinates from
a complementary basis are linearly independent. A common
linear extension of the limit can prescribe arbitrary values
on them, proving the assertion.
\end{proof}

  \par\Needspace{.56\textheight}
%
  \par\smallskip
  {\footnotesize\noindent
   Theorem numbers refer to the linked editions.
   Bibliographic data adapted from
   \href{https://zbmath.org/}{zbMATH Open} (FIZ Karlsruhe)
   under \href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.\par}%
  
\clearpage
\makeatletter
\@nameuse{imki@set@\jobname}
\def\imki@maybeaddtotoc{}
\makeatother
\renewcommand{\indexname}{Subject index}
\begin{theindex}

  \item affine estimate, \hyperpage{23}
  \item area estimate, \hyperpage{23}, \hyperpage{64}
  \item associated graded Lie algebra, \hyperpage{2}, \hyperpage{10}
  \item asymptotic cone, \hyperpage{2}, \hyperpage{33}

  \indexspace

  \item box comparison, \hyperpage{36}

  \indexspace

  \item Carnot group
    \subitem affinity, \hyperpage{34}
    \subitem auxiliary extension, \hyperpage{30}
  \item central shear, \hyperpage{75}
  \item centrality, \hyperpage{59}
  \item character criterion, \hyperpage{15}
  \item cocycle
    \subitem rebasing, \hyperpage{8}
    \subitem reversed increment, \hyperpage{11}
  \item common kernel, \hyperpage{60}
  \item commuting rectangle, \hyperpage{61}
  \item correction
    \subitem central, \hyperpage{67}
    \subitem linear, \hyperpage{67}
  \item curvature, \hyperpage{4}, \hyperpage{11}
  \item cut
    \subitem common, \hyperpage{3}, \hyperpage{11}, \hyperpage{67}
    \subitem convergence, \hyperpage{76}
    \subitem limit extension, \hyperpage{12}, \hyperpage{81}
    \subitem spectral flag, \hyperpage{11}
  \item cycle
    \subitem cancellation, \hyperpage{66}

  \indexspace

  \item deformation problem, \hyperpage{4}
  \item derivation, \hyperpage{80}
  \item derived direction, \hyperpage{44}
  \item discrepancy ideal, \hyperpage{11}
    \subitem class, \hyperpage{59}
  \item drift, \hyperpage{19}, \hyperpage{21}, \hyperpage{58}

  \indexspace

  \item elimination, \hyperpage{16}
  \item Engel algebra, \hyperpage{2}, \hyperpage{72}
  \item ergodic theorem, \hyperpage{10}
  \item ergodicity, \hyperpage{72}

  \indexspace

  \item free nilpotent group, \hyperpage{13}

  \indexspace

  \item gauge, \hyperpage{4}, \hyperpage{9}
    \subitem centring, \hyperpage{12}
    \subitem independence, \hyperpage{25}
  \item growth
    \subitem second marking, \hyperpage{4}, \hyperpage{75}

  \indexspace

  \item heat equation, \hyperpage{16}, \hyperpage{46}, \hyperpage{55}
  \item heat kernel, \hyperpage{19}
  \item Heisenberg group, \hyperpage{73}, \hyperpage{75}
  \item hull
    \subitem regular ergodic, \hyperpage{3}, \hyperpage{8}

  \indexspace

  \item ideal
    \subitem attained, \hyperpage{11}
    \subitem least attained, \hyperpage{4}, \hyperpage{25}
  \item integration by parts, \hyperpage{66}
  \item invariant functional, \hyperpage{42}

  \indexspace

  \item list of generators, \hyperpage{13}
    \subitem change of list, \hyperpage{15}
  \item logarithmic velocity, \hyperpage{8}
  \item lower central series, \hyperpage{2}

  \indexspace

  \item marking
    \subitem affine space, \hyperpage{81}
    \subitem ambiguity, \hyperpage{80}
    \subitem divergence, \hyperpage{73}
    \subitem first, \hyperpage{3}
    \subitem intrinsic, \hyperpage{13}
    \subitem moving basepoint, \hyperpage{5}, \hyperpage{69}
    \subitem non-liftable, \hyperpage{2}, \hyperpage{72}
    \subitem second, \hyperpage{3}, \hyperpage{12}
    \subitem simultaneous, \hyperpage{79}
  \item Maurer--Cartan equation, \hyperpage{8}, \hyperpage{11}
  \item minimality, \hyperpage{49}
  \item moment bounds, \hyperpage{9}

  \indexspace

  \item obstruction class, \hyperpage{4}
  \item one-third estimate, \hyperpage{61}
  \item ordered Hessian, \hyperpage{39}, \hyperpage{54}
  \item ordered products, \hyperpage{70}

  \indexspace

  \item Pansu differential, \hyperpage{2}, \hyperpage{33}
  \item passive form, \hyperpage{42}, \hyperpage{62}
    \subitem commutation, \hyperpage{51}
  \item path comparison, \hyperpage{30}
  \item positive definite form, \hyperpage{50}
  \item power
    \subitem ambient directions, \hyperpage{61}
    \subitem infimum, \hyperpage{13}
    \subitem inner directions, \hyperpage{41}
    \subitem residual space, \hyperpage{25}
    \subitem return from tests, \hyperpage{20}
  \item primitive
    \subitem on a cut, \hyperpage{11}
    \subitem stationary, \hyperpage{20}

  \indexspace

  \item quasi-isometry, \hyperpage{2}

  \indexspace

  \item Rockland operator, \hyperpage{19}

  \indexspace

  \item scalar normal form, \hyperpage{54}
  \item scaling
    \subitem intrinsic, \hyperpage{10}
  \item square estimate, \hyperpage{14}, \hyperpage{20}
  \item stable subspace, \hyperpage{25}, \hyperpage{29}, \hyperpage{55}
  \item stationary action, \hyperpage{8}
  \item stationary replacement, \hyperpage{22}

  \indexspace

  \item test
    \subitem high, \hyperpage{14}
    \subitem strict gain, \hyperpage{14}
  \item third potential, \hyperpage{39}
  \item trace, \hyperpage{46}
  \item translation comparison, \hyperpage{34}
  \item transport, \hyperpage{26}, \hyperpage{49}
  \item triple bracket, \hyperpage{27}
    \subitem fourth component, \hyperpage{29}
  \item two lengths, \hyperpage{26}

  \indexspace

  \item universal enveloping algebra, \hyperpage{15}

  \indexspace

  \item weight
    \subitem flag, \hyperpage{27}, \hyperpage{36}
    \subitem leading tensor, \hyperpage{27}
  \item window estimate, \hyperpage{20}, \hyperpage{64}

\end{theindex}

\clearpage
\makeatletter
\@nameuse{imki@set@\jobname-symbols}
\def\imki@maybeaddtotoc{}
\makeatother
\renewcommand{\indexname}{Index of notation}
\begin{theindex}

  \item \ensuremath  {A}\enspace  mean velocity, \hyperpage{11}
  \item \ensuremath  {a_0}\enspace  first marking, \hyperpage{3}

  \indexspace

  \item \ensuremath  {B_d}\enspace  passive form, \hyperpage{42}
  \item \ensuremath  {\beta _0}\enspace  ordinary bracket, 
		\hyperpage{12}

  \indexspace

  \item \ensuremath  {C_\mathfrak  g}\enspace  ordinary common kernel, 
		\hyperpage{69}
  \item \ensuremath  {C(T)}\enspace  common kernel, \hyperpage{27}

  \indexspace

  \item \ensuremath  {D}\enspace  inner subgroup, \hyperpage{11}
  \item \ensuremath  {\mathfrak  d}\enspace  inner ideal, 
		\hyperpage{11}
  \item \ensuremath  {D_B}\enspace  subgroup over a subspace, 
		\hyperpage{25}
  \item \ensuremath  {D_i}\enspace  unit derivative, \hyperpage{13}
  \item \ensuremath  {D_X}\enspace  infinitesimal generator, 
		\hyperpage{8}

  \indexspace

  \item \ensuremath  {E}\enspace  stable subspace, \hyperpage{25}
  \item \ensuremath  {\eta }\enspace  first fluctuation, \hyperpage{11}

  \indexspace

  \item \ensuremath  {f}\enspace  inner additive error, \hyperpage{11}
  \item \ensuremath  {f^0}\enspace  ordinary first error, 
		\hyperpage{75}

  \indexspace

  \item \ensuremath  {\gamma _i\mathfrak  g}\enspace  lower central series, 
		\hyperpage{2}
  \item \ensuremath  {\operatorname  {gr}_i\mathfrak  g}\enspace  ordinary graded layer, 
		\hyperpage{2}

  \indexspace

  \item \ensuremath  {\simeq }\enspace  square estimate, \hyperpage{14}

  \indexspace

  \item \ensuremath  {J=N_2}\enspace  correction space, \hyperpage{60}

  \indexspace

  \item \ensuremath  {\mathcal  K}\enspace  curvature of a form, 
		\hyperpage{8}
  \item \ensuremath  {K_j}\enspace  approximate correction, 
		\hyperpage{67}

  \indexspace

  \item \ensuremath  {L(B)}\enspace  remaining directions, 
		\hyperpage{25}
  \item \ensuremath  {\mathsf  {L}}\enspace  extension of the limit, 
		\hyperpage{12}

  \indexspace

  \item \ensuremath  {M}\enspace  third potential, \hyperpage{39}
  \item \ensuremath  {m}\enspace  reversed increment, \hyperpage{11}

  \indexspace

  \item \ensuremath  {N}\enspace  attained ideal, \hyperpage{11}
  \item \ensuremath  {N_j}\enspace  intrinsic central series, 
		\hyperpage{11}

  \indexspace

  \item \ensuremath  {\mathcal  {O}}\enspace  generic functionals, 
		\hyperpage{60}
  \item \ensuremath  {\Omega _j}\enspace  central error, \hyperpage{67}

  \indexspace

  \item \ensuremath  {\pi _i}\enspace  layer projection, \hyperpage{12}
  \item \ensuremath  {P_j}\enspace  common cut, \hyperpage{3}
  \item \ensuremath  {\psi }\enspace  pairing with a second layer, 
		\hyperpage{39}

  \indexspace

  \item \ensuremath  {Q_D}\enspace  conditional expectation, 
		\hyperpage{10}
  \item \ensuremath  {q_*}\enspace  ordinary second marking, 
		\hyperpage{3}

  \indexspace

  \item \ensuremath  {R}\enspace  joint radical, \hyperpage{42}
  \item \ensuremath  {r=2^n}\enspace  dyadic scale, \hyperpage{13}
  \item \ensuremath  {\rho }\enspace  ambient action, \hyperpage{11}

  \indexspace

  \item \ensuremath  {S_g}\enspace  right action on functions, 
		\hyperpage{8}
  \item \ensuremath  {S(T)}\enspace  first kernel, \hyperpage{27}
  \item \ensuremath  {\DOTSB \mathrel {\mathop {\kern 0pt =}\limits ^{\textstyle .}}}\enspace  strict gain, 
		\hyperpage{14}

  \indexspace

  \item \ensuremath  {\tau }\enspace  third part of a bracket, 
		\hyperpage{39}
  \item \ensuremath  {\Theta }\enspace  logarithmic velocity, 
		\hyperpage{3}
  \item \ensuremath  {T_j}\enspace  triple component, \hyperpage{29}
  \item \ensuremath  {T_+}\enspace  weight-two part, \hyperpage{27}

  \indexspace

  \item \ensuremath  {\mathcal  U}\enspace  based cocycle, 
		\hyperpage{3}

  \indexspace

  \item \ensuremath  {V=N/N_2}\enspace  inner first layer, 
		\hyperpage{11}

  \indexspace

  \item \ensuremath  {W=N_2/N_3}\enspace  inner second layer, 
		\hyperpage{11}

  \indexspace

  \item \ensuremath  {\xi }\enspace  centred velocity, \hyperpage{11}

  \indexspace

  \item \ensuremath  {Z_j}\enspace  intrinsic layer, \hyperpage{11}

\end{theindex}


\begin{bibdiv}
\begin{biblist}

\bib{AY}{article}{
      author={Antonelli, Gioacchino},
      author={Young, Robert},
       title={Ergodic maps and the cohomology of nilpotent {Lie} groups},
        date={2025},
        ISSN={0025-5831},
     journal={Math. Ann.},
      volume={392},
      number={4},
       pages={5491\ndash 5519},
        note={\href{https://arxiv.org/abs/2405.18598v3}{arXiv:2405.18598v3}},
}

\bib{BHT}{article}{
      author={Balogh, Zolt{\'a}n~M.},
      author={Hoefer-Isenegger, Regula},
      author={Tyson, Jeremy~T.},
       title={Lifts of {Lipschitz} maps and horizontal fractals in the
  {Heisenberg} group},
        date={2006},
        ISSN={0143-3857},
     journal={Ergodic Theory Dyn. Syst.},
      volume={26},
      number={3},
       pages={621\ndash 651},
  note={\href{https://cvgmt.sns.it/media/doc/paper/867/fractal12.1.04.pdf}{Preprint}},
}

\bib{Breuillard}{article}{
      author={Breuillard, Emmanuel},
       title={Geometry of locally compact groups of polynomial growth and shape
  of large balls},
        date={2014},
        ISSN={1661-7207},
     journal={Groups Geom. Dyn.},
      volume={8},
      number={3},
       pages={669\ndash 732},
        note={\href{https://arxiv.org/abs/0704.0095v2}{arXiv:0704.0095v2}},
}

\bib{CdH}{book}{
      author={Cornulier, Yves},
      author={de~la Harpe, Pierre},
       title={Metric geometry of locally compact groups},
      series={EMS Tracts Math.},
   publisher={European Mathematical Society (EMS)},
     address={Z{\"u}rich},
        date={2016},
      volume={25},
        ISBN={978-3-03719-166-8},
  note={\href{https://www.normalesup.org/~cornulier/MetricLC.pdf}{Authors'
  edition}},
}

\bib{Coste}{incollection}{
      author={Coste, Michel},
       title={Real algebraic sets},
        date={2007},
   booktitle={Arc spaces and additive invariants in real algebraic and analytic
  geometry},
      series={Panor. Synth{\`e}ses},
      volume={24},
   publisher={Soci{\'e}t{\'e} Math{\'e}matique de France (SMF)},
     address={Paris},
       pages={1\ndash 32},
        note={Panor. Synth{\`e}ses 24, SMF, Paris.
  \href{https://indico.ictp.it/event/a04204/session/10/contribution/7/material/0/0.pdf}{ICTP
  notes, 2005}},
}

\bib{Das}{misc}{
      author={Das, Kajal},
       title={Integrable measure equivalence and {Gromov}'s conjecture on
  nilpotent groups},
        date={2026},
        note={Preprint,
  \href{https://arxiv.org/abs/2611.12009v1}{arXiv:2611.12009v1}},
}

\bib{DLT}{misc}{
      author={Delabie, Thiebout},
      author={Llosa~Isenrich, Claudio},
      author={Tessera, Romain},
       title={{$L^p$} measure equivalence of nilpotent groups},
        date={2025},
        note={Preprint,
  \href{https://arxiv.org/abs/2505.17865v1}{arXiv:2505.17865v1}},
}

\bib{FR}{article}{
      author={Fischer, Veronique},
      author={Ruzhansky, Michael},
       title={Sobolev spaces on graded {Lie} groups},
        date={2017},
        ISSN={0373-0956},
     journal={Ann. Inst. Fourier},
      volume={67},
      number={4},
       pages={1671\ndash 1723},
        note={\href{https://doi.org/10.5802/aif.3119}{doi:10.5802/aif.3119}},
}

\bib{GK}{article}{
      author={Gotfredsen, Thomas},
      author={Kyed, David},
       title={Cohomological induction and uniform measure equivalence},
        date={2021},
        ISSN={0016-2736},
     journal={Fundam. Math.},
      volume={255},
      number={1},
       pages={19\ndash 49},
        note={\href{https://arxiv.org/abs/1904.03862v4}{arXiv:1904.03862v4}},
}

\bib{Gromov}{article}{
      author={Gromov, Mikhael},
       title={Groups of polynomial growth and expanding maps},
        date={1981},
        ISSN={0073-8301},
     journal={Publ. Math., Inst. Hautes {\'E}tud. Sci.},
      volume={53},
       pages={53\ndash 78},
        note={With an appendix by Jacques Tits.
  \href{https://doi.org/10.1007/BF02698687}{doi:10.1007/BF02698687}},
}

\bib{LPT}{article}{
      author={Llosa~Isenrich, Claudio},
      author={Pallier, Gabriel},
      author={Tessera, Romain},
       title={Cone-equivalent nilpotent groups with different {Dehn}
  functions},
        date={2023},
        ISSN={0024-6115},
     journal={Proc. Lond. Math. Soc. (3)},
      volume={126},
      number={2},
       pages={704\ndash 789},
        note={\href{https://arxiv.org/abs/2008.01211v3}{arXiv:2008.01211v3}},
}

\bib{MST}{misc}{
      author={Mukherjee, Mayukh},
      author={Samanta, Soumyadeb},
      author={Thandar, Soumyadip},
       title={Cohomology and multiplicative gaps for quasi-isometries of
  nilpotent groups},
        date={2026},
        note={Preprint,
  \href{https://arxiv.org/abs/2610.13055v1}{arXiv:2610.13055v1}},
}

\bib{Pansu83}{article}{
      author={Pansu, Pierre},
       title={Croissance des boules et des g\'eod\'esiques ferm\'ees dans les
  nilvari\'et\'es},
    language={French},
        date={1983},
        ISSN={0143-3857},
     journal={Ergodic Theory Dyn. Syst.},
      volume={3},
      number={3},
       pages={415\ndash 445},
  note={\href{https://doi.org/10.1017/S0143385700002054}{doi:10.1017/S0143385700002054}},
}

\bib{Pansu}{article}{
      author={Pansu, Pierre},
       title={M\'etriques de {Carnot}--{Carath\'eodory} et quasiisom\'etries
  des espaces sym\'etriques de rang un},
    language={French},
        date={1989},
        ISSN={0003-486X},
     journal={Ann. Math. (2)},
      volume={129},
      number={1},
       pages={1\ndash 60},
        note={\href{https://doi.org/10.2307/1971484}{doi:10.2307/1971484}},
}

\bib{Sauer}{article}{
      author={Sauer, Roman},
       title={Homological invariants and quasi-isometry},
        date={2006},
        ISSN={1016-443X},
     journal={Geom. Funct. Anal.},
      volume={16},
      number={2},
       pages={476\ndash 515},
  note={\href{https://arxiv.org/abs/math/0312129v2}{arXiv:math/0312129v2}},
      review={\MR{2231471}},
}

\end{biblist}
\end{bibdiv}
\end{document}